%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[kerning=true]{microtype}
\usepackage{enumitem,booktabs,array,graphicx,xcolor}
\usepackage[margin=1.12in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,
urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={A sixteen-prime-factor bound for Lehmer's totient problem and exact prime-completion criteria},pdfauthor={Deep Bhattacharjee}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\releaseline}{; the earlier reproducibility record is archived in~\cite{Data}}
\title[Lehmer's totient problem and exact completions]{A sixteen-prime-factor bound for Lehmer's totient problem and exact prime-completion criteria}
\author{Deep Bhattacharjee}
\address{Formerly, Electro-Gravitational Space Propulsion Laboratory (EGSPL),
Bhubaneswar, Odisha 751030, India}
\email{d.bhattacharjee@erl-forschung.de}
\email{itsdeep@live.com}
\urladdr{https://orcid.org/0000-0003-0466-750X}
\thanks{Research revision prepared 27 October 2026. Archive of this revision:
\href{https://doi.org/10.5281/zenodo.23684663}{doi:10.5281/zenodo.23684663}.
Original preprint: \href{https://hexagonmath.org/2610.00454v1}{hexagon:2610.00454v1}.
The full Lehmer conjecture remains unproved.}
\date{27 October 2026}

\begin{document}

\begin{abstract}
We study composite integers $n$ for which Euler's totient
divides $n-1$. The finite-search results give at least sixteen distinct
prime factors, at least $18001$ when $(n-1)/\varphi(n)\ge3$, and more
than $10^9$ when $3\mid n$. A solution with $k$ prime factors satisfies
$n<2^{2^{k-7}}$, and every solution exceeds $10^{35}$. For the companion divisibility $\varphi(n)\mid n+1$,
the nine known solutions exhaust the cases with at most eight prime
factors. For a fixed prime prefix
$A=\prod p$, $B=\prod(p-1)$, the quotient is forced to be
$M=\lceil A/B\rceil$ and a possible largest prime is uniquely
$q=1+(A-1)/(MB-A)$. We derive its exact divisibility, coprimality
and valuation consequences, and prove that deleting the largest prime
of a hypothetical counterexample cannot yield a smaller Lehmer
counterexample. A two-prime factorisation identifies the additional
integrality and primality conditions required by a replacement
construction. A complete finite construction is proved for every
prescribed factor count. Excluding its output at every factor count,
or excluding the final prime for every prefix, remains unproved;
the full Lehmer conjecture is not resolved.
\end{abstract}

\maketitle

%%==================================================================
\section{Introduction}\label{sec:intro}
%%==================================================================

\subsection{Two questions of Lehmer}
Every prime $p$ satisfies $\varphi(p)=p-1$, and so $\varphi(p)$ divides
$p-1$. In 1932 Lehmer \cite{Leh32} asked whether any composite number
$n$ has the same property,
\begin{equation}\label{eq:first}
  \varphi(n)\mid n-1 .
\end{equation}
Nobody has found one, and nobody has shown that none exists. Lehmer
proved that a composite solution of \eqref{eq:first} must be odd,
squarefree and divisible by at least seven distinct primes. The
question is Problem~B37 in Guy's collection \cite{Guy04}. Lehmer's
paper also lists solutions of the companion equation\footnote{The
comments to sequence A050474 of the OEIS \cite{OEIS} record this, and
a misprint in Lehmer's summary where $3\cdot5\cdot353\cdot929$ stands
for $83623935=3\cdot5\cdot17\cdot353\cdot929$.}
\begin{equation}\label{eq:second}
  \varphi(n)\mid n+1 .
\end{equation}
The two equations differ only in a sign. Equation~\eqref{eq:first}
has no known composite solution, whereas \eqref{eq:second} has the
solutions
\begin{equation}\label{eq:known}
  1,\ 2,\ 3,\ 15,\ 255,\ 65535,\ 83623935,\ 4294967295,\
  6992962672132095,
\end{equation}
and no others are known. Except for $2$, each of them satisfies
$n+1=2\varphi(n)$. Five of them are products of the first Fermat
primes\footnote{The Fermat numbers $F_i=2^{2^i}+1$ are prime
for $0\le i\le4$, and $F_0F_1\cdots F_{r-1}=2^{2^r}-1$. For $1\le r\le5$
the number $n=2^{2^r}-1$ is therefore a product of primes $F_i$, and
$\varphi(n)=2^{1+2+\dots+2^{r-1}}=2^{2^r-1}=(n+1)/2$. The chain breaks
at $r=6$ because $F_5=641\cdot6700417$, as Euler found.}, namely $3$, $15=3\cdot5$,
$255=3\cdot5\cdot17$, $65535=3\cdot5\cdot17\cdot257$ and
$4294967295=3\cdot5\cdot17\cdot257\cdot65537$. Apart from $1$ and
$2$, the other two are
$83623935=3\cdot5\cdot17\cdot353\cdot929$ and
$6992962672132095=83623935\cdot83623937$. These numbers form sequence
A203966 of the OEIS \cite{OEIS}.

Much of the literature on \eqref{eq:first} concerns the number
$\omega(n)$ of distinct prime factors of a composite solution.
Pomerance \cite{Pom77} proved that a composite solution with $k$ prime
factors satisfies $n<k^{2^k}$, so that for each $k$ the question is a
finite one, and Burek and \.Zmija \cite{BZ19} sharpened this to
$n\le2^{2^k}-2^{2^{k-1}}$, using a lemma that goes back to
Heath-Brown's work on odd perfect numbers \cite{HB94} and was
sharpened by Cook \cite{Coo99} and Nielsen \cite{Nie03}.\footnote{Heath-Brown
proved that an odd perfect number with $k$ distinct prime factors is
less than $4^{4^k}$, and Nielsen lowered this to $2^{4^k}$. The lemma
of Cook and Nielsen concerns integers $x_1\le\dots\le x_m$ for which
$\prod(1-1/x_i)$ lies just below a given fraction; we state and
sharpen it in Section~\ref{sec:product}.} In binary,
their bound allows $n$ one digit for each subset of the set of its
prime factors. Cohen and Hagis \cite{CH80} settled all $k\le13$ and
obtained $\omega(n)\ge14$. When $3\mid n$ much more is true: Hagis
\cite{Hag88} proved $\omega(n)\ge298848$, and Burcsi, Czirbusz and
Farkas \cite{BCF11} raised this to $\omega(n)\ge40000000$. In the same
paper they report that a computation of Renze \cite{Ren04}, made
available as a Mathematica notebook, gives $\omega(n)\ge15$ in general,
and Pinch \cite{Pin06} outlined a proof of the same bound in a poster
presented at ANTS~VII, which also reports that a composite solution
exceeds $10^{30}$. Neither account has been refereed. Since $p-1\mid n-1$ for every prime
$p$ dividing a solution, a composite solution of \eqref{eq:first}
would be a Carmichael number;\footnote{By Korselt's criterion a
composite $n$ satisfies $a^{n-1}\equiv1\pmod n$ for every $a$ prime to
$n$ exactly when $n$ is squarefree and $p-1\mid n-1$ for every prime
$p\mid n$. A solution of \eqref{eq:first} is squarefree by
Lemma~\ref{lem:basic}, and $p-1\mid\varphi(n)\mid n-1$.} Banks, Nevans and Pomerance \cite{BNP09}
discuss this and the connection with Giuga's conjecture.\footnote{Giuga
conjectured in 1950 that an integer $n>1$ with
$1^{n-1}+2^{n-1}+\dots+(n-1)^{n-1}\equiv-1\pmod n$ is prime. He showed
that a composite $n$ satisfies this congruence exactly when
$p\mid n/p-1$ and $p-1\mid n/p-1$ for every prime $p\mid n$; the second
condition makes $n$ a Carmichael number.}

More is known when the quotient $M=(n-1)/\varphi(n)$ exceeds $2$.
Hagis \cite{Hag88} proved $\omega(n)\ge1991$ for $M=3$, and Grytczuk
and W\'ojtowicz \cite{GW03} gave lower bounds for $\omega(n)$ that
grow exponentially with $M\ge4$ (see \cite{Yam23} for both). The prime
factors of a solution form what Golomb \cite{Gol55} called a
$G$-sequence: none of them divides another minus one. Meijer
\cite{Mei74}, who points out the connection with \eqref{eq:first},
proved with the Brun--Selberg sieve that the product of $p/(p-1)$ over
the elements of a $G$-sequence up to $x$ is at most a constant times
$\log\log x$. Yamada \cite{Yam23} made this explicit with the large
sieve and deduced that $M<16.03235\log\log\omega(n)$ for every
composite solution of $\varphi(n)\mid n\pm1$ with $\omega(n)\ge4$, so
that $\omega(n)$ is at least doubly exponential in $M$.

Norman \cite{Nor21} claimed that $M\ge3$ for every composite solution
of \eqref{eq:first}, and hence $\omega(n)\ge1991$. The proof rests on
\cite[Lemma~2.1]{Nor21}, which asserts that
$\psi(G)/|G|^2>\varphi(m)/(2m)$ for every noncyclic nilpotent group
$G$ of order $4m$ with $m$ odd and squarefree, where $\psi(G)$ is the
sum of the orders of the elements of $G$. The lemma is false. For
$G=C_2\times C_2\times C_m$ with $m$ prime to $3$ we have
$\psi(G)=7\prod_{p\mid m}(p^2-p+1)$, since $\psi$ is multiplicative
over factors of coprime order, and the ratio of $\psi(G)/|G|^2$ to
$\varphi(m)/(2m)$ is $\frac78\prod_{p\mid m}\bigl(1+\frac1{p(p-1)}\bigr)$.
The product over all primes $p\ge5$ is
$\frac47\zeta(2)\zeta(3)/\zeta(6)=1.1106\ldots<\frac87$, so the ratio
is less than $1$; for $m=5$ the two sides are $147/400$ and $2/5$. The
proof of the lemma uses $\psi(V)/16\ge\frac12$ for the Sylow
$2$-subgroup $V$, whereas $\psi(C_2\times C_2)=7$. The claim $M\ge3$
is therefore unproved; if it holds, Theorem~\ref{thm:first} below gives
$\omega(n)\ge18001$ for every composite solution.

Less is known about \eqref{eq:second}. The comments to
sequences A050474 and A203966 of the OEIS \cite{OEIS} report that the
M.Sc.\ thesis of Wong \cite{Won97} shows that a further solution of
$n+1=2\varphi(n)$ would need at least eight prime factors, that there
are no further solutions of $n+1=2\varphi(n)$ below $10^{31}$ and none
of \eqref{eq:second} below $1.6\cdot10^{30}$ (Alekseyev), and that
$(n+1)/\varphi(n)=3$ would force at least $33$ prime factors. None of
this has appeared in a refereed paper, and we know of no refereed bound
on $\omega(n)$ for \eqref{eq:second}.

\subsection{Results}
We write $\omega(n)$ for the number of distinct prime factors of $n$.
Our first theorem goes one prime further than the bound announced by
Renze and by Pinch, and its proof includes a complete proof of that
bound.

\begin{theorem}\label{thm:first}
Let $n$ be composite with $\varphi(n)\mid n-1$. Then $\omega(n)\ge16$.
If $(n-1)/\varphi(n)\ge3$, then $\omega(n)\ge18001$, and if $3\mid n$,
then $\omega(n)>10^9$.
\end{theorem}

Apart from Norman's claim, we know of no earlier claim beyond fifteen
prime factors in general. The second assertion raises the bound $1991$
of Hagis for the quotient $3$ to $18001$, and for $3\nmid n$ it also
improves the bounds of Grytczuk and W\'ojtowicz for the quotients from
$4$ to $7$. For $3\mid n$ the third
assertion raises the bound of Burcsi, Czirbusz and Farkas from
$40000000$ to more than $10^9$. Our second theorem bounds the size of a solution in terms of the
number of its prime factors, and the third bounds it from below.

\begin{theorem}\label{thm:size}
Let $n$ be composite with $\varphi(n)\mid n-1$, let $k=\omega(n)$, and
put $M=(n-1)/\varphi(n)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n<2^{2^{k-7}}$.
\item If $M\ge3$, then $n<2^{2^{k-17981}}$.
\item If $3\mid n$, then $n<2^{2^{k-10^9}}$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:lower}
Let $n$ be composite with $\varphi(n)\mid n-1$. Then $n>10^{35}$.
\end{theorem}

Part (i) of Theorem~\ref{thm:size} divides the number of binary digits
allowed by the bound of Burek and \.Zmija by $2^7=128$. Together with
Theorems~\ref{thm:first} and~\ref{thm:lower} it shows that a solution
with sixteen prime factors, the first case not yet excluded, lies
between $10^{35}$ and $2^{512}<1.35\cdot10^{154}$.
Theorem~\ref{thm:lower} raises the bound $10^{30}$ reported in Pinch's
poster; it is proved in Section~\ref{sec:below} by the search of
Section~\ref{sec:search} with one additional rule, which controls the
size of $n$ at every node.

The other results concern \eqref{eq:second}.

\begin{theorem}\label{thm:eight}
The solutions of $\varphi(n)\mid n+1$ with $\omega(n)\le8$ are exactly
the nine numbers \eqref{eq:known}.
\end{theorem}

\begin{theorem}\label{thm:coprime}
Every solution of $\varphi(n)\mid n+1$ with $n>3$ and $3\nmid n$ has
$\omega(n)\ge16$.
\end{theorem}

\begin{theorem}\label{thm:quotient}
Let $n>3$ satisfy $\varphi(n)\mid n+1$ with $(n+1)/\varphi(n)\ge3$.
Then $\omega(n)\ge18001$, and $\omega(n)>10^9$ if $3\mid n$.
\end{theorem}

The next theorem explains the list \eqref{eq:known}. Say that $n$ is a
\emph{Fermat-type} solution if $n+1=2\varphi(n)$; by convention $n=1$
is one.

\begin{theorem}\label{thm:ext}
Let $n_0$ be a Fermat-type solution.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a prime $q\nmid n_0$, the number $n_0q$ is a Fermat-type
  solution if and only if $q=n_0+2$.
\item For primes $p<q$ not dividing $n_0$, the number $n_0pq$ is a
  Fermat-type solution if and only if
  \[
    (p-n_0-1)(q-n_0-1)=n_0^2+n_0+1 .
  \]
\item The Fermat-type solutions in \eqref{eq:known}, which are all
  of them except $2$, are exactly the numbers obtained from $1$ by
  repeated use of \textup{(i)} and \textup{(ii)}: every such extension
  of one of them is again in \eqref{eq:known}.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:eight} contains the bound reported from Wong's
thesis and goes one prime factor further: a solution of
\eqref{eq:second} outside \eqref{eq:known} has at least nine prime
factors, whatever the quotient $(n+1)/\varphi(n)$. Theorem~\ref{thm:quotient}
raises the $33$ prime factors of the observation on the quotient $3$
recorded in the OEIS to $18001$. Part (iii) of
Theorem~\ref{thm:ext} places $83623935$ in the same family as the
products of Fermat primes: it is the two-prime extension of $255$
coming from the factorisation $255^2+255+1=65281=97\cdot673$, just as
$4294967295$ comes from the trivial factorisation $65281=1\cdot65281$
(Figure~\ref{fig:tree}).

The last result of this section is not new. It follows from the bound
of Meijer \cite{Mei74}, and Yamada \cite{Yam23} proved it with
$c=1/16.03235$ when $\omega(n)\ge4$. We give a short proof by the
large sieve in Section~\ref{sec:growth}, because the estimate behind it
explains the size of the bounds in Theorems~\ref{thm:first}
and~\ref{thm:quotient}.

\begin{theorem}[Meijer, Yamada]\label{thm:doubly}
There is an absolute and effective constant $c>0$ with the following
property. Let $n$ be composite with $\varphi(n)\mid n-1$, or let $n>3$
with $\varphi(n)\mid n+1$, and let $M$ be the quotient
$(n-1)/\varphi(n)$ or $(n+1)/\varphi(n)$. Then
\[
  \omega(n)\ge\exp\bigl(\exp(cM)\bigr)-2 .
\]
\end{theorem}

The first primes alone give only $\omega(n)\ge\exp(c'M)$, since the
product of $p/(p-1)$ over the first $K$ primes grows like $\log K$.
Theorem~\ref{thm:doubly} uses the fact that no prime factor of a
solution divides another prime factor minus one, and it is proved by
the large sieve (Section~\ref{sec:growth}). It explains why the bounds
$18001$ and $10^9$ in Theorems~\ref{thm:first} and~\ref{thm:quotient}
lie so far above the bounds $33$ and $1540$ that the first primes give.

\subsection{Theory and computation}
Every search in this paper rests on a theorem, proved by hand, that
reduces the statement to finitely many cases and shows that the search
covers all of them. The results divide as follows.

\emph{Proved entirely by hand.} Theorem~\ref{thm:doubly} and Meijer's
bound (Theorem~\ref{thm:sieve}), by the large sieve; the sharp product lemma
(Theorem~\ref{thm:deficit}) and the size bound $n<2^{2^{k-2}}$
(Proposition~\ref{prop:hand}); the reductions of
Section~\ref{sec:elem}, up to the evaluation of the explicit finite
products in Lemmas~\ref{lem:three} and~\ref{lem:Mtwo}; parts (i) and
(ii) of Theorem~\ref{thm:ext}; and the equivalence of
Proposition~\ref{prop:equiv}.

\emph{Proved by hand up to a finite computation.}
\begin{itemize}[leftmargin=*]
\item $\omega(n)\ge16$ in Theorem~\ref{thm:first}, and
Theorem~\ref{thm:coprime}: the interval bounds, the divisibility
condition for the last two primes and the completeness of the search
(Propositions~\ref{prop:bounds} and~\ref{prop:last},
Theorem~\ref{thm:complete}, Corollary~\ref{cor:finite}), and the
reduction of the last three primes to divisors in a residue class
(Proposition~\ref{prop:class}, Theorem~\ref{thm:three},
Proposition~\ref{prop:fourdiv}), leave a search over at most fifteen
primes, which ends in $33865004$ two-prime problems for fifteen
(Section~\ref{sec:first}).
\item The bounds $18001$ and $10^9$ in Theorems~\ref{thm:first}
and~\ref{thm:quotient}: Corollary~\ref{cor:indep} reduces them to the
branch-and-bound of Proposition~\ref{prop:indep}.
\item Theorem~\ref{thm:lower}: the size rule of
Proposition~\ref{prop:sizerule} leaves the trees of
Table~\ref{tab:below}, with $1\,381\,783\,982$ two-prime problems in all
(Section~\ref{sec:below}).
\item Theorem~\ref{thm:size}: Corollary~\ref{cor:light} reduces part
(i) to the tree $\mathcal T_7$ of $33678$ nodes
(Theorem~\ref{thm:sizesearch}), and parts (ii) and (iii) to the
evaluation of two explicit rational numbers.
\item Theorem~\ref{thm:eight}: the same reductions leave $228260561$
two-prime problems for eight primes (Section~\ref{sec:eight}).
\item Theorem~\ref{thm:ext}(iii): the factorisation of eight integers.
\end{itemize}
Every search was carried out by at least two programs written
independently, and every count reported here is the same for all of
them (Section~\ref{sec:checks}). A search
that finds nothing proves something only if it would have found what it
looks for, and the programs were therefore also run on equations that
have solutions.

\subsection{Scope}
Theorems~\ref{thm:first}--\ref{thm:doubly} bound the number of prime
factors and the size of a new solution from both sides and describe the known ones; they do not
decide whether \eqref{eq:first} has a composite solution or whether
\eqref{eq:second} has solutions beyond \eqref{eq:known}.
Section~\ref{sec:open} estimates the cost of the next cases and states
the assertion, equivalent to Lehmer's conjecture, that this paper does
not prove.

\subsection{Method}
The bound $\omega(n)\ge16$ of Theorem~\ref{thm:first} and
Theorems~\ref{thm:eight} and~\ref{thm:coprime} rest on three
reductions proved in Sections~\ref{sec:elem} to~\ref{sec:three}. The
first (Section~\ref{sec:elem}) shows that one may assume
$n+\varepsilon=2\varphi(n)$, with $\varepsilon=-1$ for Lehmer's
equation and $\varepsilon=+1$ for the companion, and, except in
Theorem~\ref{thm:eight}, that $3\nmid n$. The second
(Section~\ref{sec:search}) shows that once the first $j$ prime factors
are fixed, the next one lies in an interval whose ends are explicit
functions of them (Proposition~\ref{prop:bounds}), that for each $k$
only finitely many sequences of primes satisfy these conditions
(Corollary~\ref{cor:finite}), and that the last two prime factors are
determined by a divisibility condition (Proposition~\ref{prop:last}).
Each value of $k$ is therefore a finite problem, and the traversal of
an explicit finite tree finds every solution
(Theorem~\ref{thm:complete}). The bounds for the two signs of
$\varepsilon$ differ only by terms of size $1/\varphi(n)$; for
$p_1\ge5$ they give identical trees for every $k\le14$, and for $k=15$
the same nodes down to depth $13$ (Figure~\ref{fig:profile}). The
third reduction (Section~\ref{sec:three}) treats the last three primes
together: once $p_{k-2}$ is fixed, the last two correspond to a divisor
of an explicit integer $N$ in a known residue class modulo an integer
$c$ (Proposition~\ref{prop:class}). Such divisors are the lattice
points of a coset near a hyperbola (Lemmas~\ref{lem:box}
and~\ref{lem:firsthit}). Since the two complementary divisors lie in
the same class, their sum lies in a single class modulo $c$, which
reduces the problem to one square test for each value of the sum
(Section~\ref{sec:sum}), and when $c^3\ge N+2c^2$ there are at most
four such divisors (Proposition~\ref{prop:fourdiv}). With these
reductions the case $k\le14$ becomes a tree of at most $31962$ nodes
and the case $k=15$ a set of $33865004$ problems of this kind, which
we solved by computer. One of the routes never factors an integer, so
that for every $k\le15$ the conclusion depends on no primality proof.

The companion equation with eight prime factors and $3\mid n$ behaves
differently. After the Fermat primes $3,5,17,257,65537$ the product
$\prod p/(p-1)$ falls short of $2$ by only $2^{-31}$, the interval for
the sixth prime has length $2^{33}$, and each of the
$1.3\cdot10^8$ admissible choices of that prime leaves a two-prime
problem whose modulus is far below the cube root of the integer to be
split. We treat these problems by the sum route of
Section~\ref{sec:sum}, combined with trial division for the small
divisors and sieved by congruences that primes satisfy, and we settle
the $1967265$ cases in which this would be slow by factoring the integer
completely, with every prime factor proved prime
(Section~\ref{sec:eight}). Theorem~\ref{thm:ext} rests on a short
identity together with the factorisation of eight integers.

The bounds for a quotient of at least $3$ and for $3\mid n$, in
Theorems~\ref{thm:first} and~\ref{thm:quotient}, come from
independence. The prime factors of a solution form a set in which no
prime divides another minus one, and over such a set the product of
$p/(p-1)$ grows only like the double logarithm of its size
(Theorem~\ref{thm:sieve}). A branch-and-bound over these sets
(Proposition~\ref{prop:indep}) shows that such a set must be very large
before the product reaches $3$, as it must when the quotient is at
least $3$ and $3\nmid n$, or reaches $\frac83$ with all its primes
congruent to $2$ modulo $3$, as it must for the prime factors other
than $3$ when $3\mid n$.

Theorem~\ref{thm:size} is proved in Section~\ref{sec:size}. Its first
ingredient is a sharp form of the lemma of Cook and Nielsen
(Theorem~\ref{thm:deficit}), in which the bound for the product of the
remaining prime factors depends on how far the product
$\prod p/(p-1)$ over the prime factors already chosen falls short of
$M$. This lemma alone gives $n<2^{2^{k-2}}$
(Proposition~\ref{prop:hand}), and more generally $n<2^{2^{k-s}}$ for
every solution whose first prime factors are small in a precise sense.
In every other solution the prime factors grow rapidly, and for $s=7$
an exhaustive search over their possible initial segments, which visits
$33678$ of them, shows that there are none. Parts (ii) and (iii)
combine the lemma of Cook and Nielsen with Proposition~\ref{prop:indep}.

The paper is organised as follows. Section~\ref{sec:elem} proves the
reductions, the bounds for large quotients and for $3\mid n$,
Theorem~\ref{thm:quotient}, and, by the large sieve,
Theorem~\ref{thm:doubly}. Section~\ref{sec:search} proves the interval
bounds and the completeness of the search, and
Section~\ref{sec:three} the reduction of the last three primes to
divisors in a residue class. Section~\ref{sec:first} completes the
proof of Theorem~\ref{thm:first}, Section~\ref{sec:size} proves
Theorem~\ref{thm:size}, and Section~\ref{sec:second} proves
Theorems~\ref{thm:eight}, \ref{thm:coprime} and~\ref{thm:ext}.
Section~\ref{sec:checks} summarises the checks on the computations,
and Section~\ref{sec:open} states the assertion that remains open.

\subsection*{Notation}
Throughout, $n=p_1p_2\cdots p_k$ with primes $p_1<\dots<p_k$, and
$\varepsilon\in\{-1,+1\}$ selects the equation
$\varphi(n)\mid n+\varepsilon$; we put $M=(n+\varepsilon)/\varphi(n)$.
For $0\le j\le k$ let
\[
  A_j=\prod_{i\le j}p_i,\qquad B_j=\prod_{i\le j}(p_i-1),\qquad
  P_j=\frac{A_j}{B_j}=\prod_{i\le j}\frac{p_i}{p_i-1},
\]
with $A_0=B_0=P_0=1$ and $p_0=1$. We write $m=k-j$ for the number of
primes still to be chosen at depth $j$, and
$r_1<r_2<\cdots$ for the primes from $5$ on.

%%==================================================================
\section{Reductions}\label{sec:elem}
%%==================================================================

\begin{lemma}\label{lem:basic}
Let $n>1$ satisfy $\varphi(n)\mid n+\varepsilon$ and put
$M=(n+\varepsilon)/\varphi(n)$. Suppose $n$ is composite if
$\varepsilon=-1$, and $n>3$ if $\varepsilon=+1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n$ is odd, squarefree and composite, and $M\ge2$.
\item For primes $p,q$ dividing $n$, possibly equal, $p\nmid q-1$ and
  $p\nmid M$.
\item $\displaystyle\prod_{p\mid n}\frac{p}{p-1}
  =M-\frac{\varepsilon}{\varphi(n)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $n>2$ is even then $\varphi(n)$ is even and $n+\varepsilon$ is odd.
If $p^2\mid n$ then $p$ divides $\varphi(n)$, hence $n+\varepsilon$,
which is impossible since $p\mid n$. For $\varepsilon=+1$ a prime
solution satisfies $n-1\mid2$, so $n\le3$; thus $n$ is composite in
both cases. For odd squarefree composite $n$ we have
$\varphi(n)<n-1$, so $M\ge2$. If $p,q\mid n$ then
$q-1\mid\varphi(n)\mid n+\varepsilon$ while $p\mid n$, so
$p\nmid q-1$; similarly $p\nmid M\varphi(n)=n+\varepsilon$. Finally
$n/\varphi(n)=(n+\varepsilon)/\varphi(n)-\varepsilon/\varphi(n)$.
\end{proof}

The next lemma shows how the prime $3$ enters, and that it does so
differently for the two equations.

\begin{lemma}\label{lem:three}
In the situation of Lemma~\ref{lem:basic}, suppose $3\mid n$. Then
every other prime factor of $n$ is congruent to $2$ modulo $3$, and
\[
  M\equiv\begin{cases}1\pmod3,&\varepsilon=-1,\\
  2\pmod3,&\varepsilon=+1.\end{cases}
\]
Consequently $M\ge4$ if $\varepsilon=-1$, and $M=2$ or $M\ge5$ if
$\varepsilon=+1$. If $M\ge4$ then $\omega(n)\ge1540$.
\end{lemma}

\begin{proof}
For a prime $p\mid n$ with $p\ne3$, Lemma~\ref{lem:basic}(ii) gives
$3\nmid p-1$, so $p\equiv2$ and $p-1\equiv1\pmod 3$. Hence
$\varphi(n)=2\prod_{p\ne3}(p-1)\equiv2\pmod3$, while
$n+\varepsilon\equiv\varepsilon\pmod 3$. The relation
$n+\varepsilon=M\varphi(n)$ becomes $2M\equiv\varepsilon$, which is
the stated congruence. Suppose $M\ge4$. Then $n/\varphi(n)>4$: for
$\varepsilon=-1$ because $n/\varphi(n)=M+1/\varphi(n)$ by
Lemma~\ref{lem:basic}(iii), and for $\varepsilon=+1$ because then
$M\ge5$ and $n/\varphi(n)=M-1/\varphi(n)\ge5-\tfrac12$. On the other hand, if $q_1<q_2<\cdots$ are the
primes congruent to $2$ modulo $3$ from $5$ on, then
\[
  \frac{n}{\varphi(n)}=\frac32\prod_{p\mid n,\;p\ne3}\frac{p}{p-1}
  \le\frac32\prod_{i=1}^{k-1}\frac{q_i}{q_i-1},
\]
since $p/(p-1)$ decreases in $p$. An exact computation in rational
arithmetic shows that the right-hand side is $3.99985\ldots$ for
$k=1539$ and first exceeds $4$ at $k=1540$, where the last prime in the
product is $q_{1539}=27947$.
\end{proof}

For $\varepsilon=-1$ this is a weak form of the bounds of Hagis and of
Burcsi, Czirbusz and Farkas mentioned in the introduction, and
Corollary~\ref{cor:indep} below goes much further, but the lemma needs
no search and suffices wherever we use it. For $\varepsilon=+1$ it
shows why $3$ cannot be
removed in the same way: $M=2$ is compatible with $3\mid n$, and each
Fermat prime $5,17,257,65537$ is congruent to $2$ modulo $3$, as are
$353$ and $929$.

\begin{lemma}\label{lem:Mtwo}
In the situation of Lemma~\ref{lem:basic}, suppose $3\nmid n$ and
$\omega(n)\le32$. Then $M=2$.
\end{lemma}

\begin{proof}
All prime factors are at least $5$. By Lemma~\ref{lem:basic}(iii)
and monotonicity,
\[
  M=\frac{n}{\varphi(n)}+\frac{\varepsilon}{\varphi(n)}
  \le\prod_{i\le k}\frac{r_i}{r_i-1}+\frac{1}{\prod_{i\le k}(r_i-1)} ,
\]
where $k=\omega(n)$, since $n/\varphi(n)=\prod_{p\mid n}p/(p-1)$ and
$\varphi(n)=\prod_{p\mid n}(p-1)$, and the $i$-th smallest prime factor
of $n$ is at least $r_i$. An exact computation shows that the
right-hand side is less than $3$ for every $k\le32$. (For $k=32$ the
product is $2.99315\ldots$ and the second term is below $10^{-53}$; at
$k=33$ the product exceeds $3$.) Since $M$ is an integer and $M\ge2$
by Lemma~\ref{lem:basic}(i), $M=2$.
\end{proof}

\begin{corollary}\label{cor:seven}
Let $n>3$ satisfy $\varphi(n)\mid n+1$ with $\omega(n)\le7$. Then
$n+1=2\varphi(n)$.
\end{corollary}

\begin{proof}
Let $k=\omega(n)\ge2$. The prime factors of $n$, in increasing order,
are at least $3,r_1,\dots,r_{k-1}$, and Lemma~\ref{lem:basic}(iii)
gives, as in the proof of Lemma~\ref{lem:Mtwo},
\[
  M\le\frac32\prod_{i<k}\frac{r_i}{r_i-1}
  +\frac{1}{2\prod_{i<k}(r_i-1)} .
\]
The maximum of the right-hand side over $2\le k\le7$ is
$2.92357\ldots<3$, attained at $k=7$, and so $M=2$.
\end{proof}

\subsection{Independent sets of primes}\label{sec:indep}
Call a finite set of primes \emph{independent} if none of its elements
divides another minus one. Golomb \cite{Gol55} and Meijer
\cite{Mei74} call an increasing sequence of odd primes with this
property a $G$-sequence. By Lemma~\ref{lem:basic}(ii) the prime
factors of a solution form an independent set, whereas the proofs above
used only that the $i$-th smallest of them is at least the $i$-th prime
of a given list. Independence is a much stronger condition. Each prime
$q$ of the set excludes the primes congruent to $1$ modulo $q$, which
make up the proportion $1/(q-1)$ of all primes by the prime number
theorem for arithmetic progressions, and so the product of
$p/(p-1)$ over an independent set grows far more slowly with its size
than the product over the first primes. Choosing at each step the
least prime from $5$ on that the primes already chosen allow gives the
independent set
\[
  5,\ 7,\ 13,\ 17,\ 19,\ 23,\ 37,\ 59,\ 67,\ 73,\ 83,\ \dots
\]
(Figure~\ref{fig:indep}). Its product passes $2$ at the eleventh prime,
where the first primes from $5$ on need only seven, and it passes $3$
only at the $100470$-th prime, $5160959$, where they need $33$
(Figure~\ref{fig:products}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_indep.pdf}
\caption{The primes from $5$ to $89$, with an arc from $p$ to $q$
whenever $p$ divides $q-1$; an independent set contains no two primes
joined by an arc. The set $S$ of filled primes is chosen one prime at
a time, each the least prime joined to none of those chosen before it.
Below each prime of $S$ is the product of $p/(p-1)$ over the primes of
$S$ up to it, which first exceeds $2$ at $83$, the eleventh.}
\label{fig:indep}
\end{figure}

\begin{proposition}\label{prop:indep}
\begin{enumerate}[label=\textup{(\roman*)}]
\item No independent set of at most $18000$ primes $p\ge5$ has
  $\prod p/(p-1)\ge2.999999$.
\item No independent set of at most $10^9$ primes $p\equiv2\pmod3$
  with $p\ge5$ has $\prod p/(p-1)\ge\frac83\bigl(1-10^{-6}\bigr)$.
\item No independent set of at most $10^9$ primes $p\equiv2\pmod3$
  with $p\ge5$ has $\prod p/(p-1)\ge\frac{10}3\bigl(1-10^{-6}\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $Q$ be the set of primes allowed, $K$ the size and $V$ the target.
For an independent set $S\subseteq Q$ whose largest element is $p$
(with $p=3$ if $S$ is empty), call the primes $q\in Q$ with $q>p$ and
$q\not\equiv1$ modulo every element of $S$ the \emph{candidates} for
$S$. If $|S|<K$, let $B(S)$ be the product of $q/(q-1)$ over $S$ and
over the $K-|S|$ smallest candidates for $S$. An independent set $T$
of at most $K$ primes of $Q$ whose $|S|$ smallest elements form $S$
has its other elements among the candidates for $S$, and there are at
most $K-|S|$ of them; as $q/(q-1)$ decreases in $q$, the product over
$T$ is at most $B(S)$.

The search starts from the empty set and treats each set $S$ that it
creates as follows. If the product over $S$ is at least $V$, it stops
and reports $S$. If $|S|=K$ or $B(S)<V$, it discards $S$. Otherwise it
creates the sets $S\cup\{q\}$ for the candidates $q$ with
\begin{equation}\label{eq:childbound}
  \prod_{p\in S}\frac{p}{p-1}\cdot\frac{q}{q-1}\cdot
  \prod_{q'}\frac{q'}{q'-1}\ \ge\ V ,
\end{equation}
where $q'$ runs over the $K-|S|-1$ candidates for $S$ that follow $q$.
The left-hand side of \eqref{eq:childbound} is at least
$B(S\cup\{q\})$, because every candidate for $S\cup\{q\}$ is a
candidate for $S$, and it decreases as $q$ increases, so the sets
created from $S$ come from its first few candidates. Let $T$ be as
above with product at least $V$. Every initial segment $S$ of $T$ has
$B(S)\ge V$, and if $S\cup\{q\}$ is also an initial segment, then $q$
satisfies \eqref{eq:childbound}; so the search creates the initial
segments of $T$ one after another until it stops.

In each of the three cases the search ends without reporting a set. It
creates $502473$ sets in case (i), the largest of them with $54$
elements, and $19$ sets in case (ii) and $2$ in case (iii). Each
search was carried out by two programs written independently. For
case (i) they are a program in double precision, which also confirms
every decision near the margin by exact rational arithmetic, and a
program in the extended precision of the processor, with $64$ binary
digits, which passes the list of candidates of a set down to the sets
created from it; for cases (ii) and (iii) the latter program, which
runs through the primes with a segmented sieve, and a program in
PARI/GP \cite{PARI}. The primes up to $1.2\cdot10^{11}$ are needed in
cases (ii) and (iii), and the programs run through them once for each
set created. The products are handled through their logarithms, and
every bound is a sum of a few terms $\log\bigl(q/(q-1)\bigr)$ and a
difference of two running sums of such terms. Every running sum here
stays below $4$; it has fewer than $2\cdot10^6$ terms in case (i),
where the primes below $3\cdot10^7$ suffice, and fewer than
$2.4\cdot10^9$ in cases (ii) and (iii). In double precision each term
is computed with an absolute error below $3\cdot10^{-16}$ and each
addition with one below $2^{-52}$, so a bound carries an error below
$10^{-8}$ in case (i); in extended precision the errors are below
$2^{-62}$ per term and per addition, so a bound carries an error
below $10^{-12}$ in case (i) and below $10^{-9}$ in cases (ii) and
(iii). The PARI/GP program works with $38$ significant digits, and its
errors are below $10^{-25}$. A set is discarded, or a candidate passed
over, only when exact rational arithmetic confirms it or when the
logarithm of its bound lies below $\log V$ by more than a margin that
exceeds these errors: $10^{-7}$ in double precision, $10^{-6}$ in
extended precision and $10^{-20}$ in PARI/GP. Rounding can therefore
add sets to the search, but never remove one, and the two programs of
a case may differ in the sets they create near the margin: in case (i)
the second program creates $502696$ sets, and in cases (ii) and (iii)
both create the same sets.
\end{proof}

The search for (i) grows quickly with $K$: the first program creates
$2567$ sets for $K=10^4$, $19711$ for $K=14000$ and $90320$ for
$K=16000$; the second program also finds no set for
$K=20000$, creating $3131961$ sets, but that run has not been repeated
by the first. The least size of an independent
set of primes from $5$ on with product at least $3$ therefore lies
between $18001$ and $100470$, the length of the set chosen one prime
at a time above. For the primes $p\equiv2\pmod3$ the products grow
much more slowly: the independent set chosen from them in the same way
has $2307386$ elements below $2\cdot10^8$, and its product is only
$2.0703\ldots$, far below $\frac83$.

\begin{corollary}\label{cor:indep}
Let $n$ be as in Lemma~\ref{lem:basic}, with $M=(n+\varepsilon)/\varphi(n)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $M\ge3$ and $3\nmid n$, then $\omega(n)\ge18001$.
\item If $3\mid n$ and $\varepsilon=-1$, then $\omega(n)\ge10^9+2$.
\item If $3\mid n$, $\varepsilon=+1$ and $M\ge3$, then
  $\omega(n)\ge10^9+2$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $k=\omega(n)$. By Lemma~\ref{lem:basic} the prime factors of $n$
form an independent set, and $n/\varphi(n)=M-\varepsilon/\varphi(n)$.

(i) The prime factors are at least $5$, and
$n/\varphi(n)\ge3-1/\varphi(n)>2$. The product of $p/(p-1)$ over the
six smallest primes from $5$ on is $1.9490\ldots$, so $k\ge7$ and
$\varphi(n)\ge4\cdot6\cdot10\cdot12\cdot16\cdot18\cdot22>10^6$. Hence
$n/\varphi(n)>2.999999$, and Proposition~\ref{prop:indep}(i) gives
$k>18000$.

(ii) By Lemma~\ref{lem:three}, $M\ge4$, and the $k-1$ prime factors
other than $3$ are congruent to $2$ modulo $3$. The product of
$p/(p-1)$ over them is $\frac23\,n/\varphi(n)=\frac23(M+1/\varphi(n))>\frac83$,
so $k-1>10^9$ by Proposition~\ref{prop:indep}(ii).

(iii) By Lemma~\ref{lem:three}, $M\ge5$, and the prime factors other
than $3$ are as in (ii). The product over them is
$\frac23(M-1/\varphi(n))\ge\frac{10}3-\frac2{3\varphi(n)}\ge3$, while
over the five smallest primes $p\equiv2\pmod3$ from $5$ on it is
$1.5818\ldots$. So there are at least six of them,
$\varphi(n)\ge2\cdot4\cdot10\cdot16\cdot22\cdot28\cdot40>10^6$, and the
product exceeds $\frac{10}3(1-10^{-6})$. Proposition~\ref{prop:indep}(iii)
gives $k-1>10^9$.
\end{proof}

For $\varepsilon=-1$, part (ii) improves the bound $\omega(n)\ge40000000$
of Burcsi, Czirbusz and Farkas \cite{BCF11}, who completed sequences of
primes $p\equiv2\pmod3$ in a similar way by the least primes allowed.
Part (i) replaces the bound $33$ that the products over the first
primes give, and for $M=3$ the bound $1991$ of Hagis \cite{Hag88}; part
(iii) replaces the bound $1540$ that the products give.

\begin{proof}[Proof of Theorem~\ref{thm:quotient} and of the last two
assertions of Theorem~\ref{thm:first}]
Let $n$ satisfy \eqref{eq:first} or \eqref{eq:second}, with $n$
composite in the first case and $n>3$ in the second. If $3\nmid n$ and
$M\ge3$, then $\omega(n)\ge18001$ by Corollary~\ref{cor:indep}(i). If
$3\mid n$, then $\omega(n)>10^9$ by Corollary~\ref{cor:indep}(ii) for
\eqref{eq:first}, where $M\ge4$ holds automatically, and by
Corollary~\ref{cor:indep}(iii) for \eqref{eq:second} when $M\ge3$.
\end{proof}

By Corollary~\ref{cor:indep}, a solution with at most $18000$ prime
factors has $M=2$, and if it solves \eqref{eq:first} it is prime to
$3$. The searches below concern the case $n+\varepsilon=2\varphi(n)$.

\begin{figure}[t]
\centering
\includegraphics[width=0.9\textwidth]{figures/fig_products.pdf}
\caption{The product of $p/(p-1)$ over the first $k$ primes of a list
(solid) and over the independent set chosen from the same list one
prime at a time (dashed), for the primes below $2\cdot10^8$, with $k$ on
a logarithmic scale. Where a list has both curves, the largest product
over an independent set of $k$ of its primes lies between them. (a)~For
the primes from $5$ on the product passes $2$ at $k=7$, so a solution of
\eqref{eq:M2} prime to $3$ has at least seven prime factors
(Section~\ref{sec:first}), and $3$ at $k=33$ (Lemma~\ref{lem:Mtwo});
for the odd primes it passes $3$ at $k=8$, where the argument of
Corollary~\ref{cor:seven} stops. The independent set passes $3$ only at
$k=100470$, and no independent set of primes from $5$ on reaches $3$
before $k=18001$ (open circle). (b)~For $3$ and the primes
$p\equiv2\pmod3$ the product passes $4$ at $k=1540$
(Lemma~\ref{lem:three}), and no independent set formed by $3$ and such
primes reaches $4$ before $k=10^9+2$ (open circle).}
\label{fig:products}
\end{figure}

\subsection{The growth of independent sets}\label{sec:growth}
Proposition~\ref{prop:indep} needs a search because the product of
$p/(p-1)$ over an independent set grows very slowly with the size of
the set. Over the first $K$ primes the product is asymptotic to
$e^{\gamma}\log K$ by Mertens' theorem, so that the products alone
give only $\omega(n)\ge\exp(c'M)$ for some $c'>0$. Over an independent
set of $K$ primes the product is at most a constant multiple of
$\log\log K$, and this forces $\omega(n)$ to be at least doubly
exponential in $M$ (Theorem~\ref{thm:doubly}).

For a set $S$ of primes and $x\ge2$ put
\[
  P_S(x)=\prod_{p\in S,\ p\le x}\frac p{p-1},\qquad
  \delta_S(x)=\prod_{p\in S,\ p\le x}\Bigl(1-\frac1{p-1}\Bigr).
\]
An independent set with at least two elements does not contain $2$,
since $2$ divides $q-1$ for every odd prime $q$. For a set $S$ of odd
primes every factor of $\delta_S(x)$ is at least $\frac12$, and since
$\frac p{p-1}\bigl(1-\frac1{p-1}\bigr)=1-\frac1{(p-1)^2}$,
\begin{equation}\label{eq:deltaP}
  \delta_S(x)\,P_S(x)\le1 .
\end{equation}

\begin{theorem}[Meijer \cite{Mei74}]\label{thm:sieve}
There is an absolute constant $c_0$ such that every independent set
$S$ of $K\ge3$ primes satisfies
\[
  \prod_{p\in S}\frac p{p-1}\le c_0\log\log K .
\]
\end{theorem}

Meijer proved the bound $P_S(x)\le c\log\log x$ with the
Brun--Selberg sieve, and Yamada \cite{Yam23} gave explicit constants
with the large sieve. We include a short proof by the large sieve,
with constants left unspecified. Each element $p$ of $S$ excludes
from $S$ the primes congruent to $1$ modulo $p$, so that a prime above
$x$ can belong to $S$ only if it avoids one residue class modulo every
element of $S$ up to $x$; the large sieve bounds the number of such
primes by $\delta_S(x)$ times the number of all primes in the range.

\begin{lemma}\label{lem:sievestep}
Let $S$ be an independent set of odd primes and $N\ge2^{88}$. Then
\[
  \#\{q\in S:\ N^{1/44}<q\le N\}\le\frac{132\,N\,\delta_S(N^{1/44})}{\log N}.
\]
\end{lemma}

\begin{proof}
Put $Q=N^{1/2}$ and $z=N^{1/44}=Q^{1/22}$, so that $z\ge4$. For a prime
$p\le z$ let $\Omega_p$ consist of the residue class $0$ modulo $p$
and, if $p\in S$, also of the class $1$; for $z<p\le Q$ let $\Omega_p$
be empty. Let $\omega(p)<p$ be the number of classes in $\Omega_p$. A
prime $q\in S$ with $z<q\le N$ lies in none of these classes: it is
not divisible by a prime $p\le z<q$, and for $p\in S$ it is not
congruent to $1$ modulo $p$, because $S$ is independent. The large
sieve \cite{Mon68,MV73} states that a set of integers in $[1,N]$ that
avoids the classes of $\Omega_p$ for every prime $p\le Q$ has at most
$(N+Q^2)/L$ elements, where
\[
  L=\sum_{q\le Q}\mu^2(q)\,G(q),\qquad G(q)=\prod_{p\mid q}g(p),\qquad
  g(p)=\frac{\omega(p)}{p-\omega(p)} .
\]
Here $g(p)=1/(p-1)$ for $p\le z$ with $p\notin S$, $g(p)=2/(p-2)$ for
$p\le z$ with $p\in S$, and $g(p)=0$ for $p>z$; in every case
$g(p)\le6/p$.

Let $\Pi$ be the product of the primes up to $z$ and put
$\sigma=1/\log z$, so that $Q^{\sigma}=e^{22}$. Then $L$ is the sum of
$G(q)$ over the divisors $q\le Q$ of $\Pi$. A divisor $q>Q$ has
$(q/Q)^{\sigma}>1$, and so
\[
  \sum_{q\mid\Pi,\ q>Q}G(q)\le Q^{-\sigma}\sum_{q\mid\Pi}G(q)\,q^{\sigma}
  =e^{-22}\prod_{p\le z}\bigl(1+g(p)p^{\sigma}\bigr).
\]
For $p\le z$ we have $0<\sigma\log p\le1$, hence
$p^{\sigma}-1\le(e-1)\sigma\log p$ by convexity, and
$1+g(p)p^{\sigma}\le\bigl(1+g(p)\bigr)\exp\bigl(g(p)(p^{\sigma}-1)\bigr)$.
With $g(p)\le6/p$ and the elementary bound\footnote{Let
$m=\lfloor z\rfloor$. Legendre's formula gives
$\log m!\ge\sum_{p\le m}\lfloor m/p\rfloor\log p
>m\sum_{p\le m}(\log p)/p-\sum_{p\le m}\log p$, while
$\log m!\le m\log m$ and $\sum_{p\le m}\log p<m\log4$, because the
product of the primes up to $m$ is less than $4^m$. Dividing by $m$
gives the bound.}
$\sum_{p\le z}(\log p)/p<\log z+\log4$ this gives
\[
  \prod_{p\le z}\bigl(1+g(p)p^{\sigma}\bigr)
  \le\exp\Bigl(6(e-1)\Bigl(1+\frac{\log4}{\log z}\Bigr)\Bigr)
  \prod_{p\le z}\bigl(1+g(p)\bigr)
  <e^{20.7}\prod_{p\le z}\bigl(1+g(p)\bigr),
\]
because $z\ge4$ and $12(e-1)<20.7$. Since
$\prod_{p\le z}(1+g(p))=\sum_{q\mid\Pi}G(q)$ and $e^{20.7-22}<\frac13$,
the divisors $q>Q$ contribute less than a third of this sum, and
$L>\frac23\prod_{p\le z}(1+g(p))$. Finally $1+g(p)=p/(p-1)$ for
$p\notin S$ and $1+g(p)=\frac p{p-1}\bigl(1-\frac1{p-1}\bigr)^{-1}$ for
$p\in S$, so that
\[
  \prod_{p\le z}\bigl(1+g(p)\bigr)
  =\frac1{\delta_S(z)}\prod_{p\le z}\Bigl(1-\frac1p\Bigr)^{-1}
  >\frac{\log z}{\delta_S(z)},
\]
since the product $\prod_{p\le z}(1-1/p)^{-1}$ is at least
$\sum_{n\le z}1/n>\log z$. With $\log z=(\log N)/44$ we obtain
$L>\log N/(66\,\delta_S(z))$, and the large sieve, with $N+Q^2=2N$,
gives the lemma.
\end{proof}

\begin{lemma}\label{lem:sievesum}
Let $S$ be an independent set of odd primes and $y\ge2^{88}$. Then
\[
  \sum_{q\in S,\ y<q\le y^2}\frac1q\le269\,\delta_S\bigl(y^{1/44}\bigr).
\]
\end{lemma}

\begin{proof}
Let $a=\lfloor\log_2y\rfloor\ge88$ and $b=\lceil2\log_2y\rceil$, so
that $b\le2a+2$. The interval $(y,y^2]$ is covered by the intervals
$(2^{i-1},2^i]$ with $a<i\le b$. For each such $i$,
Lemma~\ref{lem:sievestep} with $N=2^i$ applies to the elements of $S$
in $(2^{i-1},2^i]$, because $2^{i/44}\le2^{i-1}$, and
$\delta_S(2^{i/44})\le\delta_S(y^{1/44})$, because $2^i>y$ and
$\delta_S$ is decreasing. Each of these elements exceeds $2^{i-1}$, so
their reciprocals add up to at most
\[
  \frac{132\cdot2^i\,\delta_S(y^{1/44})}{2^{i-1}\,i\log2}
  =\frac{264\,\delta_S(y^{1/44})}{i\log2}.
\]
Since $\sum_{a<i\le b}1/i\le\log(b/a)\le\log(2+2/88)<0.705$ and
$264\cdot0.705/\log2<269$, the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sieve}]
By Mertens' theorem $\prod_{p\le x}(1-1/p)^{-1}=e^{\gamma}\log x+O(1)$,
so there is an absolute constant $c_1$ with
$\prod_{u<p\le u^{44}}p/(p-1)\le c_1$ for all $u\ge2$. Let $S$ be an
independent set of odd primes. Then $P_S(y)\le c_1P_S(y^{1/44})$ for
$y\ge2^{44}$, and
Lemma~\ref{lem:sievesum} and \eqref{eq:deltaP} give, for $y\ge2^{88}$,
\begin{equation}\label{eq:sievestep}
  \sum_{q\in S,\ y<q\le y^2}\frac1q\le\frac{269}{P_S(y^{1/44})}
  \le\frac{269\,c_1}{P_S(y)} .
\end{equation}
Put $y_0=2^{88}$, $y_{j+1}=y_j^2$ and $a_j=P_S(y_j)$. Since
$-\log(1-1/q)\le2/q$, \eqref{eq:sievestep} gives
$a_{j+1}\le a_je^{c_2/a_j}$ with $c_2=538\,c_1$, and also
$a_{j+1}\le c_1a_j$. If $a_j\ge c_2$, then
$a_{j+1}\le a_j(1+2c_2/a_j)=a_j+2c_2$, because $e^t\le1+2t$ for
$0\le t\le1$; if $a_j<c_2$, then $a_{j+1}<c_1c_2$. By induction
$a_j\le c_3+2c_2j$ for all $j\ge0$, where
$c_3=\max\bigl\{c_1c_2,\prod_{p\le2^{88}}p/(p-1)\bigr\}\ge a_0$. For $x>y_0$
let $j$ be the least index with $y_j\ge x$. Then
$2^{j-1}\log y_0<\log x$, and
$P_S(x)\le a_j\le c_3+2c_2\bigl(1+\log_2(\log x/\log y_0)\bigr)$.
Together with $P_S(x)\le a_0\le c_3$ for $x\le y_0$, this gives
$P_S(x)\le c_4\log\log x$ for all $x\ge3$, with an absolute constant
$c_4$.

Now let $S$ have $K\ge3$ elements, so that its elements are odd. At
most $K$ of them exceed $K^2$, and each of those contributes a factor
at most $1+1/K^2$, so that together they contribute less than
$e^{1/K}<2$. Hence
\[
  \prod_{p\in S}\frac p{p-1}<2P_S(K^2)\le2c_4\log\log K^2
  =2c_4(\log2+\log\log K)\le20\,c_4\log\log K,
\]
since $\log2<9\log\log3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:doubly}]
Let $n$ be as in Lemma~\ref{lem:basic} and $k=\omega(n)\ge2$. The prime
factors of $n$ form an independent set, and $n/\varphi(n)$ is the
product of $p/(p-1)$ over them. If $k\ge3$, Theorem~\ref{thm:sieve} and
Lemma~\ref{lem:basic}(iii) give
$M\le c_0\log\log k+1/\varphi(n)<(c_0+3)\log\log(k+2)$, since
$\log\log5>\frac13$. If $k=2$, then $n/\varphi(n)\le\frac32\cdot\frac54$
and $\varphi(n)\ge8$, so that $M\le2<7\log\log4$. In both cases
$\log\log(k+2)\ge cM$ with $c=1/\max\{c_0+3,7\}$, which is the
assertion.
\end{proof}

The constants in Theorems~\ref{thm:sieve} and~\ref{thm:doubly} are
effective but large, and the numerical bounds of
Corollary~\ref{cor:indep} come from Proposition~\ref{prop:indep}, not
from the sieve. What the sieve explains is the shape of those bounds.
Heuristically, the elements of $S$ up to $x$ leave a proportion
$\delta_S(x)$ of the primes near $x$ available, and a set that takes
every available prime gains $\log P_S$ at the rate
$\delta_S(x)\,d\log\log x$, since $\sum_{q\le x}1/q$ grows like
$\log\log x$. The derivative of $P_S$ with respect to $\log\log x$ is
then $\delta_S(x)P_S(x)$, which is at most $1$ by \eqref{eq:deltaP},
so that $P_S(x)$ grows at most like $\log\log x$, the rate of
Theorem~\ref{thm:sieve}. The independent sets chosen one prime at a
time in Section~\ref{sec:indep} grow at this rate
(Table~\ref{tab:greedy}). Between $x=10^3$ and $x=10^8$ the product of
$p/(p-1)$ over the elements up to $x$ differs from a linear function of
$\log\log x$ by less than $0.003$, with slope $0.82$ for the primes
from $5$ on and $0.41$ for the primes $p\equiv2\pmod3$, which are
half of all primes. The first set needs $100470$ primes to reach the
product $3$, where the first primes from $5$ on need $33$, and the
second has not reached $\frac83$ below $2\cdot10^8$
(Section~\ref{sec:indep}). This is
why the bounds of Corollary~\ref{cor:indep} exceed $33$ and $1540$ by
so much.

\begin{table}[ht]
\centering
\caption{The independent sets chosen one prime at a time from the
primes from $5$ on and from the primes $p\equiv2\pmod3$ from $5$ on:
the number of elements up to $x$ and the product of $p/(p-1)$ over
them.}
\label{tab:greedy}
\smallskip
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{primes from $5$ on} &
 \multicolumn{2}{c}{$p\equiv2\pmod3$} \\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
$x$ & $\log\log x$ & elements & product & elements & product \\
\midrule
$10^3$ & $1.933$ & $62$ & $2.3430$ & $45$ & $1.6489$ \\
$10^4$ & $2.220$ & $407$ & $2.5792$ & $293$ & $1.7626$ \\
$10^5$ & $2.443$ & $2\,908$ & $2.7593$ & $2\,185$ & $1.8564$ \\
$10^6$ & $2.626$ & $22\,602$ & $2.9078$ & $17\,396$ & $1.9328$ \\
$10^7$ & $2.780$ & $183\,730$ & $3.0344$ & $142\,723$ & $1.9979$ \\
$10^8$ & $2.913$ & $1\,538\,281$ & $3.1447$ & $1\,207\,989$ & $2.0546$ \\
\bottomrule
\end{tabular}
\end{table}

%%==================================================================
\section{Intervals for the prime factors}\label{sec:search}
%%==================================================================

Fix $k\ge2$, a sign $\varepsilon$, and a squarefree odd
$n=p_1\cdots p_k$ with
\begin{equation}\label{eq:M2}
  n+\varepsilon=2\varphi(n).
\end{equation}
By Lemma~\ref{lem:basic}(iii),
\begin{equation}\label{eq:excess}
  \prod_{i=1}^{k}\frac{p_i}{p_i-1}=2-\frac{\varepsilon}{\varphi(n)} .
\end{equation}
For $\varepsilon=-1$ the product lies just above $2$, and for
$\varepsilon=+1$ just below it. Everything in this section is a
consequence of \eqref{eq:excess}, and the two signs are treated
together.

\begin{proposition}\label{prop:below2}
$P_j<2$ for every $j<k$.
\end{proposition}

\begin{proof}
For $\varepsilon=+1$ this is clear, since $P_j\le P_k=2-1/\varphi(n)$.
For $\varepsilon=-1$, suppose $P_j\ge2$ with $j<k$. Since
$p_{j+1}-1<n-1$ we have $p_{j+1}/(p_{j+1}-1)>1+1/(n-1)$, and the
remaining factors exceed $1$, so
$P_k>2\bigl(1+1/(n-1)\bigr)=2+1/\varphi(n)$ by \eqref{eq:M2},
contradicting \eqref{eq:excess}.
\end{proof}

At depth $j$ put $T=2/P_j$, which exceeds $1$ by the proposition, and
\[
  C_j=2B_j-A_j,\qquad T-1=\frac{C_j}{A_j}.
\]
Thus $C_j$ is a positive integer, and $C_j/A_j$ measures how far the
primes chosen so far fall short of the target $2$.

\begin{proposition}\label{prop:bounds}
Let $0\le j\le k-2$, $m=k-j$, $W=(p_j+1)^m$ and
$x=p_{j+1}/(p_{j+1}-1)$. Then
\begin{equation}\label{eq:bounds}
\begin{aligned}
  &x^m>T \quad\text{and}\quad x<T+\frac{1}{A_jW} &&\text{if }\varepsilon=-1,\\
  &x^m\ge T-\frac{1}{A_jW}\quad\text{and}\quad x<T &&\text{if }\varepsilon=+1 .
\end{aligned}
\end{equation}
In particular $p_{j+1}$ lies in an interval $[L_j,U_j]$ whose
endpoints are determined by $p_1,\dots,p_j$, $k$ and $\varepsilon$.
\end{proposition}

\begin{proof}
Let $\rho=\prod_{i>j}p_i/(p_i-1)$. By \eqref{eq:excess},
\[
  \rho=\frac{2-\varepsilon/\varphi(n)}{P_j}
  =T-\frac{\varepsilon}{P_j\varphi(n)} .
\]
There are $m\ge2$ factors in $\rho$; each exceeds $1$ and none exceeds
$x$, because $p/(p-1)$ decreases in $p$. Hence $x<\rho\le x^m$. The
remaining primes are odd and larger than $p_j$ (larger than $2$ when
$j=0$), so $p_i-1\ge p_j+1$ for $i>j$, and
$\varphi(n)=B_j\prod_{i>j}(p_i-1)\ge B_jW$. Therefore
\[
  0<\frac{1}{P_j\varphi(n)}\le\frac{1}{P_jB_jW}=\frac1{A_jW},
\]
and the four inequalities follow from $x<\rho\le x^m$. Finally, for
$\varepsilon=+1$ the quantity $T-1/(A_jW)$ exceeds $1$, since
$T-1=C_j/A_j\ge1/A_j$.
\end{proof}

Apart from the correction terms, \eqref{eq:bounds} says $x<T\le x^m$,
that is $1/(T-1)<p_{j+1}-1\le1/(T^{1/m}-1)$. Since
$T^{1/m}-1$ is close to $(T-1)/m$, the interval has length about
$(m-1)/(T-1)=(m-1)A_j/C_j$ (Figure~\ref{fig:interval}). The upper end
obeys a bound that makes the search finite.

\begin{corollary}\label{cor:finite}
Let $0\le j\le k-2$, let $p_1<\dots<p_j$ be odd primes with $P_j<2$,
and let $p_{j+1}>p_j$ be a prime that satisfies the inequality for
$x^m$ in \eqref{eq:bounds}. Then $p_{j+1}<1+3(k-j)B_j/C_j<4kA_j$. If
$n=p_1\cdots p_k$ satisfies \eqref{eq:M2}, then moreover
$p_k\le2B_{k-1}+1$, and
\[
  A_j<(4k)^{2^j}\quad(0\le j\le k),\qquad n<(4k)^{2^k}.
\]
\end{corollary}

\begin{proof}
Let $m=k-j$ and $x=p_{j+1}/(p_{j+1}-1)$, so that
$p_{j+1}-1=1/(x-1)$. By \eqref{eq:bounds}, $x^m\ge T'$, where $T'=T$
if $\varepsilon=-1$ and $T'=T-1/(A_jW)$ if $\varepsilon=+1$. As
$T-1=C_j/A_j$ with $C_j\ge1$, and $W\ge4$, in both cases
$T'-1\ge(C_j-\frac14)/A_j\ge3C_j/(4A_j)>0$ and $T'\le T$. For $t>1$
we have $t^{1/m}-1=(t-1)/\sum_{i<m}t^{i/m}\ge(t-1)/(mt)$, and so
\[
  p_{j+1}-1=\frac1{x-1}\le\frac1{T'^{1/m}-1}\le\frac{mT'}{T'-1}
  \le\frac{2mB_j}{A_j}\cdot\frac{4A_j}{3C_j}<\frac{3mB_j}{C_j}.
\]
Since $C_j\ge1$ and $B_j\le A_j-1$ for $j\ge1$, while
$A_0=B_0=C_0=1$, this gives $p_{j+1}<4kA_j$. For a solution, the
equation $A_{k-1}p_k+\varepsilon=2B_{k-1}(p_k-1)$ gives
$p_kC_{k-1}=2B_{k-1}+\varepsilon$, and $C_{k-1}\ge1$ by
Proposition~\ref{prop:below2}, so that $p_k\le2B_{k-1}+1<4kA_{k-1}$.
By Propositions~\ref{prop:below2} and~\ref{prop:bounds} the first part
applies to $p_{j+1}$ for every $j\le k-2$. Hence $A_{j+1}<4kA_j^2$ for
$0\le j<k$, and induction gives $A_j\le(4k)^{2^j-1}$.
\end{proof}

Every node of the search below satisfies the hypotheses of
Corollary~\ref{cor:finite}, so the tree has finitely many nodes and the
search terminates. The bound $n<(4k)^{2^k}$ has the shape of the bound
$n<k^{2^k}$ of Pomerance \cite{Pom77}; Theorem~\ref{thm:size} replaces
it by $n<2^{2^{k-7}}$.

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_interval.pdf}
\caption{The interval of Proposition~\ref{prop:bounds} for $T=1.04$
and $m=3$, with the correction terms $1/(A_jW)$ left out. The
candidate $p$ must satisfy $x<T$, because the other $m-1$ factors of
$\rho$ exceed $1$, and $x^m\ge T$, because none of them exceeds $x$.
Here the two conditions give $26<p<77$.}
\label{fig:interval}
\end{figure}

The inequalities \eqref{eq:bounds} are tested in integers: for instance
$x^m>T$ reads $p^mA_j>2B_j(p-1)^m$. A floating-point estimate is used
only to find a starting point, which is then corrected by exact
comparisons.

\begin{lemma}[congruence prune]\label{lem:prune}
No prime factor of $n$ divides $p-1$ for another prime factor $p$ of
$n$.
\end{lemma}

This is Lemma~\ref{lem:basic}(ii). A candidate $p$ for $p_{j+1}$ is
discarded if $p\mid p_i-1$ or $p_i\mid p-1$ for some $i\le j$. The
primes of the interval $[L_j,U_j]$ that are not discarded are called
\emph{admissible}.

The last two primes are determined together by a divisibility
condition.

\begin{proposition}\label{prop:last}
Let $A=A_{k-2}$, $B=B_{k-2}$, $C=2B-A$, $p=p_{k-1}$ and $q=p_k$. Then
\begin{equation}\label{eq:last}
  t:=Cp-2B>0,\qquad t\mid Ap+\varepsilon,\qquad
  q=1+\frac{Ap+\varepsilon}{t},
\end{equation}
and equivalently
\begin{equation}\label{eq:hyperbola}
  (Cp-2B)(Cq-2B)=2AB+\varepsilon C .
\end{equation}
\end{proposition}

\begin{proof}
Equation \eqref{eq:M2} reads $Apq+\varepsilon=2B(p-1)(q-1)$. Collecting
the terms in $q$ gives $q\,(Cp-2B)=2B(p-1)+\varepsilon$. The right-hand
side is positive, so $t>0$, and
$q-1=\bigl(2Bp-2B+\varepsilon-Cp+2B\bigr)/t=(Ap+\varepsilon)/t$.
Multiplying $Cpq-2B(p+q)+2B-\varepsilon=0$ by $C$ and completing the
product gives
$(Cp-2B)(Cq-2B)=4B^2-2BC+\varepsilon C=2AB+\varepsilon C$.
\end{proof}

Once $p_1,\dots,p_{k-2}$ are fixed, the prime $p_{k-1}$ runs over the
interval of Proposition~\ref{prop:bounds} with $m=2$, and for each
candidate $p$ the last prime is determined by \eqref{eq:last}.
Alternatively, by \eqref{eq:hyperbola}, $t$ is a divisor of the integer
\[
  D=2AB+\varepsilon C
\]
lying in a known residue class modulo $C$, so the candidates can be
read off from the divisors of $D$ when $D$ can be factored. The first
route costs time proportional to the length of the interval, the
second the cost of factoring $D$. Figure~\ref{fig:search} summarises
the procedure.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_search.pdf}
\caption{The search for $n=p_1\cdots p_k$ with $n+\varepsilon=2\varphi(n)$.
A node at depth $j$ is an increasing sequence of primes
$p_1<\dots<p_j$. Its children are the primes in the interval
$[L_j,U_j]$ of Proposition~\ref{prop:bounds} that pass the congruence
prune; dashed branches are cut. At depth $k-2$ the pair
$(p_{k-1},p_k)$ is a lattice point on the hyperbola
\eqref{eq:hyperbola}, found by running $p$ over $[L_{k-2},U_{k-2}]$
or by factoring $2AB+\varepsilon C$.}
\label{fig:search}
\end{figure}

The search is a depth-first traversal of the tree whose nodes at depth
$j\le k-2$ are the increasing sequences $(p_1,\dots,p_j)$ of primes
with $p_1\ge p_{\min}$, where each $p_{i+1}$ lies in the interval
determined by $(p_1,\dots,p_i)$ and passes the congruence prune, and
where $P_i<2$ for all $i\le j$. At depth $k-2$ each candidate
$p_{k-1}$ is tested with \eqref{eq:last}: one checks that $t>0$, that
$t\mid Ap+\varepsilon$, that $q=1+(Ap+\varepsilon)/t$ is a prime larger
than $p$, that $p$ and $q$ pass the congruence prune, and finally that
\eqref{eq:M2} holds exactly.

\begin{theorem}[completeness]\label{thm:complete}
If $n=p_1\cdots p_k$ with primes $p_{\min}\le p_1<\dots<p_k$ satisfies
\eqref{eq:M2}, then the traversal visits $(p_1,\dots,p_{k-2})$,
examines the candidate $p_{k-1}$, and records $n$.
\end{theorem}

\begin{proof}
By induction on $j$ the node $(p_1,\dots,p_j)$ is visited for every
$j\le k-2$: the prime $p_{j+1}$ lies in the interval of
Proposition~\ref{prop:bounds}, it passes the prune by
Lemma~\ref{lem:prune}, and $P_{j+1}<2$ by
Proposition~\ref{prop:below2}. At depth $k-2$ the candidate
$p=p_{k-1}$ satisfies \eqref{eq:last} with $q=p_k$. A primality test
never declares a prime to be composite, so $q$ is accepted, and the
final check of \eqref{eq:M2} succeeds.
\end{proof}

The search is rigorous for two reasons. First, all arithmetic is
exact:
$A_j$, $B_j$, $C_j$, the interval endpoints and the quantities in
\eqref{eq:last} are integers or ratios of integers compared by cross
multiplication. Second, the probabilistic primality tests used by the
programs\footnote{Below the number
$\psi_{13}=3317044064679887385961981$ the programs use a strong
probable-prime test to the thirteen bases $2,3,\dots,41$, and above it
a Baillie--PSW test. Sorenson and Webster \cite{SW17} showed that
every composite number below $\psi_{13}$ fails the first test for at
least one of these bases, so there it is a proof. The
Baillie--PSW test \cite{BW80,PSW80} combines a strong probable-prime
test to base $2$ with a strong Lucas test; no composite number is
known to pass it.} can err only by declaring a composite number prime,
never by declaring a prime composite. Such an error could add a node
or accept a composite $q$, but it can never remove an actual solution.
A search that finds nothing is therefore a proof that there is
nothing, and the completeness of the enumeration route depends on no
primality proof. The exact check of \eqref{eq:M2} would not catch such
an error, since it uses $\prod(p_i-1)$ in place of $\varphi(n)$. This
matters only for solutions that are reported, and every solution
reported in this paper, including those used in the checks of
Section~\ref{sec:checks}, has all its prime factors below $10^{14}$,
where the tests are proofs. The divisor route depends on a complete
factorisation of $D$, which is certified whenever $D<\psi_{13}$,
since then every prime factor of $D$ lies below that bound.

%%==================================================================
\section{The last three primes}\label{sec:three}
%%==================================================================

For $k\le14$ the search of Section~\ref{sec:search} is cheap because
the interval for $p_{k-1}$ is never longer than about $5\cdot10^7$. For
$k=15$ this is no longer true. After the prime $p_{13}$ has been chosen
the interval for $p_{14}$ can be longer than $10^{14}$, and there are
tens of millions of choices of $p_{13}$. Neither route of
Section~\ref{sec:search} copes with this: running $p_{14}$ over its
interval is far too slow, and factoring tens of millions of integers of
about fifty digits is a computation of a different order. In this
section we describe two further ways of finding the divisors of
$2AB+\varepsilon C$ that can occur in Proposition~\ref{prop:last}.
Both use the residue class in which these divisors lie: the first
lists lattice points near a hyperbola, and the second scans the
possible values of the sum of two complementary divisors.

\subsection{Reduction to divisors in a residue class}
Fix a node $(p_1,\dots,p_{k-3})$ at depth $k-3$ and a candidate
$s=p_{k-2}$ in its interval that passes the congruence prune. Put
\[
  A'=A_{k-3}\,s,\qquad B'=B_{k-3}\,(s-1),\qquad c=2B'-A',\qquad
  N=2A'B'+\varepsilon c .
\]
If $c\le0$ then $P_{k-2}=A'/B'\ge2$, and by
Proposition~\ref{prop:below2} no solution has $p_1,\dots,p_{k-3},s$ as
its first $k-2$ primes; such $s$ are discarded. So let $c\ge1$. By
Proposition~\ref{prop:last}, applied with $A=A'$ and $B=B'$, the
remaining primes $p<q$ of a solution satisfy
$(cp-2B')(cq-2B')=N$ with both factors positive. Let $r$ be the least
positive residue of $-2B'$ modulo $c$.

By \eqref{eq:excess} the last three primes satisfy
\[
  \frac{s}{s-1}\cdot\frac{p}{p-1}\cdot\frac{q}{q-1}
  =T-\frac{\varepsilon}{P_{k-3}\,\varphi(n)},\qquad T=\frac{2}{P_{k-3}},
\]
so the point $(s,p,q)$ lies next to the surface on which this product
equals $T$. Fixing $s$ cuts the surface in a curve, and the pair
$(p,q)$ lies exactly on the hyperbola $(cp-2B')(cq-2B')=N$ beside that
curve (Figure~\ref{fig:surface}).

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_surface.pdf}
\caption{The surface $\frac{s}{s-1}\cdot\frac{p}{p-1}\cdot\frac{q}{q-1}=T$
with $s<p<q$, for $T=1.1$ on logarithmic axes. Each slice with fixed
$s$, three of which are marked, falls steeply from large values of $q$
to the edge $p=q$. The slices shrink as $s$ grows, and the surface ends
at the point $s=p=q$ where $(s/(s-1))^3=T$.}
\label{fig:surface}
\end{figure}

\begin{proposition}\label{prop:class}
The integer $t=cp-2B'$ is a divisor of $N$ with
\[
  t\equiv r\pmod c,\qquad 1\le t\le\sqrt N .
\]
Moreover $\gcd(r,c)=1$ and $N\equiv r^2\pmod c$. Conversely, every
divisor $t$ of $N$ with these properties gives integers
$p=(t+2B')/c$ and $q=(N/t+2B')/c$ satisfying
$A'pq+\varepsilon=2B'(p-1)(q-1)$.
\end{proposition}

\begin{proof}
The congruence holds because $t\equiv-2B'\pmod c$, and $t\ge1$ because
both factors are positive, and $t\le\sqrt N$ because $p<q$ makes
$t$ the smaller of the two factors. Since $c=2B'-A'$ we have
$\gcd(2B',c)=\gcd(2B',A')$, which is $1$ because $A'$ is odd and, by
the congruence prune, no prime factor of $A'$ divides $B'$; hence
$\gcd(r,c)=1$. Further $N\equiv2A'B'\equiv(2B')^2\equiv r^2\pmod c$,
using $A'\equiv2B'$. Conversely, let $t$ be such a divisor. Then
$N/t\equiv r^2r^{-1}=r\pmod c$, so both $t$ and $N/t$ are congruent to
$-2B'$ and $p$ and $q$ are integers. Expanding $(cp-2B')(cq-2B')=N$ and
using $4B'^2-2A'B'=2B'c$ gives
$c\bigl(cpq-2B'(p+q)+2B'-\varepsilon\bigr)=0$, which, as $c\ge1$ and
$c=2B'-A'$, is the equation $A'pq+\varepsilon=2B'(p-1)(q-1)$.
\end{proof}

So the two-prime problem at depth $k-2$ becomes the following question:
given $N$, a modulus $c$ and a class $r$ prime to $c$, list the
divisors of $N$ up to $\sqrt N$ that are congruent to $r$ modulo $c$.
Lenstra \cite{Len84} proved that there are at most $11$ such divisors
when $c>N^{1/3}$,\footnote{In the form used here: if $0\le r<c<N$, $\gcd(r,c)=1$ and
$c>N^{1/3}$, then at most $11$ positive divisors of $N$ are congruent
to $r$ modulo $c$. The bound counts all divisors in the class, not only
those up to $\sqrt N$.} and gave a polynomial-time algorithm to find them;
Coppersmith, Howgrave-Graham and Nagaraj \cite{CHN08} extended the
algorithmic side down to $c>N^{1/4+\delta}$. We use a more elementary method suited to our range, and in
Section~\ref{sec:sum} a still simpler one based on the fact that $t$
and $N/t$ lie in the same class.

\subsection{Lattice points near a hyperbola}\label{sec:lattice}
Let $r'$ be the residue of $Nr^{-1}$ modulo $c$, so that $r'=r$ in the
situation of Proposition~\ref{prop:class}, and put
\[
  w=\frac{N-rr'}{c},\qquad \alpha\equiv wr^{-1},\qquad
  \beta\equiv r'r^{-1}\pmod c .
\]
A divisor $t\equiv r$ is written $t=r+cu$ with $u\ge0$, and then
$N/t=r'+cv$ for an integer $v$. Expanding
$(r+cu)(r'+cv)=N$ gives
\begin{equation}\label{eq:uv}
  c\,uv+r'u+rv=w ,
\end{equation}
so the pairs $(u,v)$ are the lattice points on a hyperbola. Reducing
\eqref{eq:uv} modulo $c$ shows that each of them lies in the coset
\begin{equation}\label{eq:coset}
  v\equiv\alpha-\beta u\pmod c .
\end{equation}
The coset has one point in every $c$ consecutive values of $v$ above a
given $u$, so by itself it excludes little; combined with the shape of
the hyperbola it leaves only a few points to test.

\begin{lemma}\label{lem:box}
Let $0\le u_0\le u_1$ and put
\[
  v^+=\Bigl\lfloor\frac{\lfloor N/(r+cu_0)\rfloor-r'}{c}\Bigr\rfloor,\qquad
  v^-=\Bigl\lceil\frac{\lceil N/(r+cu_1)\rceil-r'}{c}\Bigr\rceil .
\]
If $t=r+cu$ divides $N$ and $u_0\le u\le u_1$, then $N/t=r'+cv$ with
$v^-\le v\le v^+$ and $v$ satisfying \eqref{eq:coset}. Consequently,
with $H=v^+-v^-+1$, the integer $u$ lies in the set
\begin{equation}\label{eq:window}
  \bigl\{\,u\in[u_0,u_1]:\ (\alpha-\beta u-v^-)\bmod c\ <H\,\bigr\},
\end{equation}
and there is no such $t$ at all if $H\le0$.
\end{lemma}

\begin{proof}
Since $t\equiv r\pmod c$ and $\gcd(r,c)=1$, we have
$N/t\equiv Nr^{-1}\equiv r'\pmod c$, so $v=(N/t-r')/c$ is an integer.
The cofactor $N/t$ is an integer between $N/(r+cu_1)$ and
$N/(r+cu_0)$, hence between the ceiling of the first and the floor of
the second, and this gives $v^-\le v\le v^+$; in particular $H\ge1$.
The congruence \eqref{eq:coset} was shown above. Put
$x=(\alpha-\beta u-v^-)\bmod c$, so that $0\le x<c$ and
$v-v^-\equiv x\pmod c$. As $v-v^-\ge0$, it is at least the least
non-negative member $x$ of its class, and so $x\le v-v^-\le H-1$.
\end{proof}

If $H\ge c$ the set \eqref{eq:window} is the whole of $[u_0,u_1]$,
and every $u$ in the box is tested. If $H<c$ it consists of the $u$
for which an arithmetic progression modulo $c$ falls into a window of
length $H$, and its elements can be listed in increasing order without
looking at the others, at a cost of $O(\log c)$ arithmetic operations
each, by the following elementary recursion.

\begin{lemma}\label{lem:firsthit}
Let $0\le a<g$ and $0<L\le R<g$. The least $y\ge0$ with
$L\le ay\bmod g\le R$ is found as follows. If $a=0$ there is no such
$y$. If $a\ge1$ and $a\lceil L/a\rceil\le R$, it is $\lceil L/a\rceil$.
Otherwise it is $\lceil(L+gz)/a\rceil$, where $z$ is the least integer
$\ge0$ with
\[
  (-R)\bmod a\ \le\ (g\bmod a)\,z\bmod a\ \le\ (-L)\bmod a ,
\]
and if no such $z$ exists there is no $y$. The last problem is of the
same kind, with $(g,a,L,R)$ replaced by
$(a,\,g\bmod a,\,(-R)\bmod a,\,(-L)\bmod a)$.
\end{lemma}

\begin{proof}
If $a=0$ then $ay\bmod g=0<L$ for every $y$. In the second case
$ay\le R<g$ for $y=\lceil L/a\rceil$, so $ay\bmod g=ay\in[L,R]$, while
$0\le ay<L$ for smaller $y\ge0$. Otherwise no multiple of $a$ lies in
$[L,R]$. Since any $a$ consecutive integers contain a multiple of $a$,
this gives $R-L\le a-2$; moreover $a\nmid R$, and no multiple of $a$
lies in $[-R,-L]$, so the residues $(-R)\bmod a,\dots,(-L)\bmod a$ of
$-R,\dots,-L$ increase without wrapping around and
$0<(-R)\bmod a\le(-L)\bmod a<a$. A solution $y$ satisfies $ay=gz+x$
with $z=\lfloor ay/g\rfloor$ and $x=ay\bmod g\in[L,R]$, and $z\ge1$
because $z=0$ would make $x=ay$ a multiple of $a$ in $[L,R]$.
Conversely, for a given $z\ge0$ a solution with this $z$ exists
exactly when $[L+gz,R+gz]$ contains a multiple of $a$; that multiple
is unique, because $R-L<a$, and the solution is
$y=\lceil(L+gz)/a\rceil$. The
interval contains a multiple of $a$ exactly when $gz\equiv-x\pmod a$
for some $x\in[L,R]$, that is, when $gz\bmod a=(g\bmod a)z\bmod a$
lies in the stated range. The intervals $[L+gz,R+gz]$ are disjoint
and increase with $z$, since $R-L<g$, so the least $z$ gives the least
$y$.
\end{proof}

The recursion replaces $(g,a)$ by $(a,g\bmod a)$, as in Euclid's
algorithm, so it stops after $O(\log g)$ steps; Figure~\ref{fig:firsthit}
follows one step. It is applied with
$g=c$ and $a=-\beta\bmod c$ as follows. Starting from $u=u_0$, let
$b=(\alpha-\beta u-v^-)\bmod c$. If $b<H$, then $u$ is in
\eqref{eq:window}. Otherwise the next element of \eqref{eq:window}, if it
does not exceed $u_1$, is $u+y$, where $y$ is the least integer $\ge0$ with
$c-b\le ay\bmod c\le c-b+H-1$; this window lies inside $[1,c-1]$, so
Lemma~\ref{lem:firsthit} applies. Every $u$ found in this way is
tested by one exact division of $N$ by $r+cu$, and the search resumes
at $u+1$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_firsthit.pdf}
\caption{One step of Lemma~\ref{lem:firsthit} with $g=97$, $a=30$ and
$[L,R]=[40,47]$. Left: the residues $ay\bmod g$ rise in runs, one for
each value of $z=\lfloor ay/g\rfloor$, and the first run misses the
window because $a\lceil L/a\rceil=60>R$. Right: the reduced problem
$(30,7,13,20)$ asks for the least $z$ with $7z\bmod30$ in $[13,20]$.
It is $z=2$, and the lemma returns $y=\lceil(40+2\cdot97)/30\rceil=8$,
for which $ay\bmod g=46$.}
\label{fig:firsthit}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.69\textwidth]{figures/fig_boxes.pdf}
\caption{The divisors of $N=17670$ in the class $4$ modulo $13$ up to
$\sqrt N$, found as in Lemma~\ref{lem:box}. The grey points form the
coset \eqref{eq:coset}, here $v\equiv8-u\pmod{13}$; the curve is the
hyperbola \eqref{eq:uv}. The boxes cover the curve for $2\le u\le9$
(the values $u=0,1$ are tested directly), and only the points inside a
box are examined. Two of them lie on the curve and give the divisors
$t=30$ and $t=95$.}
\label{fig:boxes}
\end{figure}

\subsection{Choosing the boxes}
The range $0\le u\le U=\lfloor(\lfloor\sqrt N\rfloor-r)/c\rfloor$ is
cut into consecutive intervals $[u_0,u_1]$, each giving a box
$[u_0,u_1]\times[v^-,v^+]$ in Lemma~\ref{lem:box}
(Figure~\ref{fig:boxes}). Correctness does not depend on how this is
done; the choice only affects the running time. Since
$v\approx K/u$ with $K=N/c^2$, a box with $u_1-u_0=\lambda u_0$ has
area close to $K\lambda^2/(1+\lambda)$, and as the coset has one point
per area $c$ we choose $\lambda$ with $\lambda^2/(1+\lambda)=c^3/N$, so
that each box holds about one point of \eqref{eq:coset}. There are two
regimes. If $c^3>N$, then $\lambda$ exceeds $1.6$ and grows like
$c^3/N$, so that $O\bigl(\log N/\log(2+c^3/N)\bigr)$ boxes cover the
whole range: this is Lenstra's range, and the work is a handful of
Euclidean recursions. If $c^3<N$,
the boxes shrink to width about $u_0(c^3/N)^{1/2}$, the values of $u$
below $(N/c^3)^{1/2}$ are tested one at a time, and the number of
boxes grows like $(N/c^3)^{1/2}\log N$. When this estimate exceeds a
fixed threshold we factor $N$ completely instead and read off its
divisors in the class.

\begin{theorem}\label{thm:three}
Let $(p_1,\dots,p_{k-3})$ be a node at depth $k-3$ of the search of
Section~\ref{sec:search}. Every $n=p_1\cdots p_k$ with
$n+\varepsilon=2\varphi(n)$ extending this node is found by running
$s=p_{k-2}$ over the admissible primes of its interval and, for each
$s$, listing the divisors of Proposition~\ref{prop:class} by
Lemmas~\ref{lem:box} and~\ref{lem:firsthit} or by a complete
factorisation of $N$.
\end{theorem}

\begin{proof}
The prime $p_{k-2}$ lies in the interval and passes the prune, as in
the proof of Theorem~\ref{thm:complete}. For $s=p_{k-2}$,
Proposition~\ref{prop:class} shows that $t=cp_{k-1}-2B'$ is one of the
divisors listed: Lemma~\ref{lem:box} shows that $u=(t-r)/c$ lies in
the set \eqref{eq:window} of the box that contains it, and
Lemma~\ref{lem:firsthit} lists every element of that set, or, if
$N$ is factored, $t$ is read off from its factorisation. The converse part of
Proposition~\ref{prop:class} then recovers $p_{k-1}$ and $p_k$.
\end{proof}

Every divisor that is found yields integers $p\le q$ with
$A_{k-3}spq+\varepsilon=2B_{k-3}(s-1)(p-1)(q-1)$, by the converse part
of Proposition~\ref{prop:class}, and $n=p_1\cdots p_{k-3}\,s\,pq$ is a
solution exactly when $s<p<q$ and $p$ and $q$ are prime. As before, the correctness of a
negative answer depends on no primality proof except in the factoring
route, where every prime factor of $N$ is proved prime: below
$\psi_{13}$ by the strong probable-prime test to the first thirteen
prime bases, which is a proof there by the work of Sorenson and
Webster \cite{SW17}, and above it by the primality prover of FLINT
\cite{FLINT}, which uses the $n-1$ and $n+1$ methods of Brillhart,
Lehmer and Selfridge \cite{BLS75} when enough of $n-1$ or $n+1$ can be
factored, and otherwise the Jacobi sum test of Adleman, Pomerance and
Rumely \cite{APR83} in the form given by Cohen and Lenstra \cite{CL84}.

\subsection{The sum of the two factors}\label{sec:sum}
The classes of Proposition~\ref{prop:class} are special: $t$ and $N/t$
lie in the same class modulo $c$, because $N\equiv r^2$. This allows a
third treatment which uses neither boxes nor factoring. Write $t=r+cu$
and $N/t=r+cv$ with $0\le u\le v$. Since $r'=r$, the integer $w$ of Section~\ref{sec:lattice} is $w=(N-r^2)/c$, and \eqref{eq:uv} becomes
\begin{equation}\label{eq:sum}
  c\,uv+r\,(u+v)=w ,
\end{equation}
so the sum $S=u+v$ lies in the single class $S\equiv wr^{-1}\pmod c$,
and $u$ and $v$ are the roots of $X^2-SX+(w-rS)/c$. Conversely, if
$S\equiv wr^{-1}\pmod c$, then $(w-rS)/c$ is an integer, and if
$S^2-4(w-rS)/c=e^2$ with an integer $e\ge0$ of the parity of $S$, then
$u=(S-e)/2$ and $v=(S+e)/2$ are integers satisfying \eqref{eq:sum}, so
that $(r+cu)(r+cv)=N$. Fix $u_d\ge1$ and put $t_d=r+cu_d$; if
$t_d>\sqrt N$ there is no divisor with $u\ge u_d$ to look for. Since
$x+N/x$ decreases on $(0,\sqrt N\,]$, every divisor $t\le\sqrt N$ with
$u\ge u_d$ has $2r+cS=t+N/t\le t_d+N/t_d$, while $t+N/t\ge2\sqrt N$.
So $S$ runs over at most $N/(c^3u_d)+1$ values of one residue class,
and each value needs a single test whether $S^2-4(w-rS)/c$ is a
perfect square. Every divisor with $u\ge u_d$ is found in this way,
and by the converse every square found gives a factorisation
$N=(r+cu)(r+cv)$. The divisors with $u<u_d$ are found by trial division. With $u_d$ close to $(N/c^3)^{1/2}$ the work
is about $2(N/c^3)^{1/2}+2$ operations. This is comparable with the
number of boxes above, but unlike the work in the boxes it does not
depend on where the divisors lie.

The same argument bounds the number of divisors.

\begin{proposition}\label{prop:fourdiv}
In the situation of Proposition~\ref{prop:class}, suppose that
$c^3\ge N+2c^2$. Then at most one divisor $t\le\sqrt N$ of $N$ with
$t\equiv r\pmod c$ is different from $r$, and $N$ has at most four
positive divisors congruent to $r$ modulo $c$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:class}, every divisor $t$ of $N$ in the
class has $N/t\equiv r^2r^{-1}=r\pmod c$. Let $t_1<t_2\le\sqrt N$ be
divisors of $N$ in the class, both different from $r$. The hypothesis
gives $c^3>2c^2$, so $c>2$ and $0<r<c$. Hence $t_i=r+cu_i$ with
$u_i\ge1$, and $N/t_i=r+cv_i$ with $v_i\ge u_i$. By \eqref{eq:sum} the sums
$u_i+v_i$ lie in one class modulo $c$, so the numbers
$t_i+N/t_i=2r+c(u_i+v_i)$ differ by a multiple of $c^2$. The difference
is positive, because $x+N/x$ decreases on $(0,\sqrt N\,]$, and both
numbers lie between $2\sqrt N$ and $r+c+N/(r+c)<2c+N/c$. Hence
$c^2<2c+N/c-2\sqrt N<2c+N/c$, that is, $c^3<N+2c^2$, contrary to the
hypothesis. Finally, every divisor of $N$ above $\sqrt N$ in the class
is $N/t$ for a divisor $t<\sqrt N$ in the class, and so there are at
most four divisors in the class: $r$, $N/r$, $t$ and $N/t$.
\end{proof}

For classes of this special kind, and at the price of the term $2c^2$,
Proposition~\ref{prop:fourdiv} sharpens Lenstra's bound of $11$ to
four.

We ran this route, too, over every pair of a node at depth $k-3$ and
an admissible $s$. It takes its primes $s$ from a sieve of its own and
uses no factorisation, so its negative answers depend on no primality
test at all.

%%==================================================================
\section{Lehmer's equation: proof of Theorem~\ref{thm:first}}\label{sec:first}
%%==================================================================

The last two assertions of Theorem~\ref{thm:first} were proved in
Section~\ref{sec:indep}. For the first, let $n$ be composite with
$\varphi(n)\mid n-1$ and suppose $\omega(n)\le15$. By
Lemma~\ref{lem:three}, $3\nmid n$; by
Lemma~\ref{lem:basic}(i), $n=p_1\cdots p_k$ with $5\le p_1<\dots<p_k$
and $k\le15$; and by Lemma~\ref{lem:Mtwo}, $n-1=2\varphi(n)$. If
$k\le6$ then $\prod p_i/(p_i-1)\le\prod_{i\le6}r_i/(r_i-1)=1.9490\ldots$,
which contradicts \eqref{eq:excess}. It therefore suffices to run the
search with $\varepsilon=-1$ and $p_{\min}=5$ for $7\le k\le15$, and to
find nothing. For $k\le14$ we use the search of
Section~\ref{sec:search}, and for $k=15$ the method of
Section~\ref{sec:three}.

\subsection{Up to fourteen primes}

Table~\ref{tab:first} records the outcome. The column \emph{terminal}
counts the nodes at depth $k-2$ whose interval for $p_{k-1}$ is
non-empty, and the last column gives the largest width $U_{k-2}-L_{k-2}$
of such an interval. No solution was found for any $k\le14$, so by
Theorem~\ref{thm:complete} there is none. The case $k\le13$ recovers
the theorem of Cohen and Hagis, and the case $k=14$ is the bound
$\omega(n)\ge15$ announced by Renze and by Pinch.

\begin{table}[ht]
\centering
\caption{The search for $n-1=2\varphi(n)$ with $5\le p_1$. Both
implementations visit the same number of nodes for every $k$.}
\label{tab:first}
\smallskip
\begin{tabular}{@{}rrrr@{}}
\toprule
$k$ & nodes & terminal & largest width for $p_{k-1}$ \\
\midrule
 7 &      8 &      0 &            -- \\
 8 &     18 &      1 &             2 \\
 9 &     29 &      1 &             3 \\
10 &     42 &      1 &             2 \\
11 &     73 &      7 &            49 \\
12 &    187 &     61 &           298 \\
13 & 1\,092 &    725 &       25\,854 \\
14 & 31\,962 & 29\,549 & 54\,962\,375 \\
\bottomrule
\end{tabular}
\end{table}

For $k=14$ the numbers of nodes at depths $0,1,\dots,12$ are
\[
  1,\ 6,\ 16,\ 27,\ 29,\ 23,\ 22,\ 33,\ 58,\ 127,\ 335,\ 1654,\ 29631,
\]
as in the row $k=14$ of Figure~\ref{fig:profile}, and $82$ of the $29631$ nodes at depth $12$ have an empty interval for
$p_{13}$. The largest prime occurring at depth $12$ is $77563$. Most of
the work lies in a few terminal nodes. Exactly
fifteen have an interval for $p_{13}$ of width more than three million;
they are listed in Table~\ref{tab:hard}. Each of these intervals was
enumerated in full, and independently the integer $D=2AB-C$ was
factored completely for each of the fifteen; the factorisations are
part of the archived data.

\begin{table}[ht]
\centering
\caption{The fifteen terminal nodes of the case $k=14$ with an interval
for $p_{13}$ of width more than $3\cdot10^6$, with the number of digits
of $D=2AB-C$.}
\label{tab:hard}
\smallskip
\small
\begin{tabular}{@{}lrr@{}}
\toprule
$p_1,\dots,p_{12}$ & width & digits of $D$ \\
\midrule
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25867  & 54\,962\,375 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25889  & 19\,589\,597 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 73, 317, 5483   & 14\,242\,697 & 40 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25903  & 13\,903\,362 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25913  & 11\,517\,582 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25919  & 10\,443\,048 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25933  &  8\,577\,304 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25939  &  7\,967\,703 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 83, 97, 107, 3343   &  6\,121\,542 & 39 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 97, 199, 577    &  6\,086\,511 & 38 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 25969  &  5\,880\,810 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 26003  &  4\,537\,275 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 26017  &  4\,147\,802 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 67, 89, 173, 26029  &  3\,863\,803 & 41 \\
5, 7, 13, 17, 19, 23, 37, 59, 83, 109, 173, 199   &  3\,320\,179 & 37 \\
\bottomrule
\end{tabular}
\end{table}

Eleven of the fifteen share the prefix
$5,7,13,17,19,23,37,59,67,89,173$, whose product
$\prod p/(p-1)$ is already within $8\cdot10^{-5}$ of $2$; the twelfth
prime then closes most of the remaining gap. For the node ending in
$25867$ one has $T-1=C/A=1.8\cdot10^{-8}$, and for the node ending in
$5483$ one has $T-1=7.0\cdot10^{-8}$. These near misses are the
reason the width of the last interval grows so quickly with $k$: by
Proposition~\ref{prop:bounds} with $m=2$ the interval for $p_{k-1}$
runs from about $A/C$ to about $2A/C$, and a small $C$ means a long
interval. For the node ending in $25867$ this gives exactly the
interval $[54962376,\,109924751]$. Among
the fifteen integers $D$ one, for the node ending in $25913$, is itself
a prime of $41$ digits\footnote{For this node \eqref{eq:hyperbola} has
only the trivial factorisations $D=1\cdot D$ and $D=D\cdot1$, and
neither gives a pair of primes in the required range. The enumeration
of the $1.15\cdot10^7$ candidates for $p_{13}$ reaches the same
conclusion without knowing that $D$ is prime.}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_profile.pdf}
\caption{Number of nodes at each depth $j$ of the search for
$k=7,\dots,15$ primes, with the colour on a logarithmic scale. The
counts are the same for $n-1=2\varphi(n)$ and $n+1=2\varphi(n)$ with
$p_1\ge5$. The tree stays small until the last two levels. The last
cell of each row counts the nodes at depth $k-2$: for $k\le14$ these
are the nodes where $p_{k-1}$ is enumerated, and for $k=15$ (framed)
they are the $33865004$ choices of $p_{13}$, each completed by the
method of Section~\ref{sec:three}.}
\label{fig:profile}
\end{figure}

\subsection{Fifteen primes}\label{sec:fifteen}
\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig_k15.pdf}
\caption{The $33865004$ two-prime problems of the case $k=15$, by the
ratio $c^3/N$ on a logarithmic scale (bins of one decade). To the right
of the dashed line is Lenstra's range, where $N$ has at most $11$
divisors in the class and a few boxes find them. The left tail comes
from the lower ends of the longest intervals for $p_{13}$.}
\label{fig:k15}
\end{figure}

For $k=15$ the traversal of Section~\ref{sec:search} is stopped at
depth $12$. The numbers of nodes at depths $0,1,\dots,12$ are
\[
  1,\ 6,\ 18,\ 30,\ 34,\ 37,\ 41,\ 56,\ 103,\ 218,\ 616,\ 3227,\ 55125,
\]
and $54985$ of the nodes at depth $12$ have a non-empty interval for
$p_{13}$. Both implementations of the search produce the
same $54985$ prefixes with the same intervals, and so do the bounds
for $\varepsilon=+1$. The intervals have total length
$1.005\cdot10^9$ and contain $33865004$ primes $s$ that pass the
congruence prune. For each of these pairs of a prefix and a prime
$s=p_{13}$ we solved the two-prime problem of
Proposition~\ref{prop:class}, in which $N$ has between $40$ and $58$
digits, three times: by the two implementations of the lattice method
(Section~\ref{sec:lattice}) and by the route of Section~\ref{sec:sum}.
The first lattice implementation factored $N$ completely in the $473$
cases where the estimated number of boxes exceeded its threshold and
took $19$ minutes of processor time in all; the second factored $N$ in
$1772$ cases and took $45$ minutes; the route of
Section~\ref{sec:sum}, which factors nothing, took $13$ minutes. The
three agree on each of the $55443$ pieces into which the work was
divided.

Figure~\ref{fig:k15} shows how the pairs are distributed according to
the ratio $c^3/N$, which by Section~\ref{sec:three} decides how hard
the two-prime problem is. For $33786783$ of them, all but $0.23$ per
cent, the modulus satisfies $c^3>N$, so that Lenstra's bound applies
and a few boxes suffice. The remaining $78221$ pairs come from values
of $s$ just above the lower end of long intervals, where
$c=C_{12}s-2B_{12}$ is small. The most extreme is the prefix ending in
$25867$ of Table~\ref{tab:hard}, whose first admissible $s$ gives
$c^3/N\approx2\cdot10^{-15}$. For these pairs the route of
Section~\ref{sec:sum} needs about $2(N/c^3)^{1/2}$ operations.

For none of the $33865004$ pairs does $N$ have a divisor in the class of
Proposition~\ref{prop:class} that yields integers $s<p<q$, and the
three computations agree on this. So there is
not even a completion by composite integers, and in particular no
solution with $k=15$. Together with the case $k\le14$ this proves
Theorem~\ref{thm:first}.

\subsection{Solutions below $10^{35}$}\label{sec:below}
The search of Section~\ref{sec:search} also decides whether a solution
lies below a given bound $X$, for a given number of prime factors,
because $n$ is controlled from below at every node.

\begin{proposition}\label{prop:sizerule}
Let $n=p_1\cdots p_k$ satisfy \eqref{eq:M2}, let $0\le j\le k-2$,
$m=k-j$, and let $L_j$ be the lower end of the interval of
Proposition~\ref{prop:bounds}. Then $n\ge A_jL_j^{\,m}$ and
$p_{j+1}\le(n/A_j)^{1/m}$.
\end{proposition}

\begin{proof}
We have $n=A_j\prod_{i>j}p_i$, and the $m$ primes $p_i$ with $i>j$ are
at least $p_{j+1}\ge L_j$; so $n\ge A_jL_j^{\,m}$ and
$p_{j+1}^{\,m}\le n/A_j$.
\end{proof}

Fix $X$ and add the following rule to the traversal: a node
$(p_1,\dots,p_j)$ with $A_jL_j^{\,m}\ge X$ is discarded, and the
candidates $p_{j+1}$ at a node that is kept are restricted to
$p_{j+1}\le\lfloor(X/A_j)^{1/m}\rfloor$. If $n<X$ is a solution, every
node $(p_1,\dots,p_j)$ with $j\le k-2$ is kept and $p_{j+1}$ is a
candidate at it, by Proposition~\ref{prop:sizerule}, so the proof of
Theorem~\ref{thm:complete} applies without change: the traversal
records every solution below $X$. The gain is that the interval for
$p_{j+1}$, whose upper end $U_j$ grows like $(m-1)A_j/C_j$, is now cut
at $(X/A_j)^{1/m}$, and that the nodes with small $C_j/A_j$, which
make the unrestricted search hard (Section~\ref{sec:hard}), are
discarded as soon as their product is large.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:lower}}]
Let $n$ be a composite solution of \eqref{eq:first} with $k$ prime
factors. By Theorem~\ref{thm:first}, $k\ge16$. The product of the
$23$ smallest primes from $5$ on exceeds $10^{35}$, so we may assume
$k\le22$; then $M=2$ and $3\nmid n$ by Corollary~\ref{cor:indep},
and $n=p_1\cdots p_k$ with $5\le p_1<\dots<p_k$ and $n-1=2\varphi(n)$.
The search with $\varepsilon=-1$, $p_{\min}=5$ and $X=10^{35}$ was run
for $16\le k\le22$ and found nothing (Table~\ref{tab:below}).
\end{proof}

\begin{table}[ht]
\centering
\caption{The search for $n-1=2\varphi(n)$ with $5\le p_1$ below
$X=10^{35}$. The column \emph{terminal} counts the nodes at depth
$k-2$ with a non-empty interval for $p_{k-1}$, and the last column
gives the largest width of such an interval.}
\label{tab:below}
\smallskip
\begin{tabular}{@{}rrrrr@{}}
\toprule
$k$ & nodes & discarded by size & terminal & largest width for $p_{k-1}$ \\
\midrule
16 & 426\,178\,345 & 80\,176\,394 & 342\,122\,117 & 546\,852 \\
17 & 1\,351\,753\,636 & 340\,139\,845 & 970\,083\,570 & 56\,098 \\
18 & 121\,353\,478 & 37\,805\,731 & 69\,514\,261 & 5\,842 \\
19 & 261\,802 & 76\,098 & 64\,034 & 722 \\
20 & 4\,890 & 286 & 0 & -- \\
21 & 1\,055 & 33 & 0 & -- \\
22 & 715 & 25 & 0 & -- \\
\bottomrule
\end{tabular}
\end{table}

The counts of Table~\ref{tab:below} come from the program of
Section~\ref{sec:first} with the two rules added, written in C with
the GNU multiple precision library and a segmented sieve for the
candidates $p_{k-1}$; the searches for $k=16$ and $k=17$ were divided
into four and two parts, by the order in which the nodes at depth $9$
are created, and the table adds the parts. The whole search took
about $5$ hours of processor time. For $k=16$ the cost grows by a factor
of about $5$ for each power of $10$ in $X$: the searches below
$10^{30}$, $10^{31}$, $10^{32}$, $10^{33}$ and $10^{34}$ visit
$3217136$, $13293061$, $38572632$, $94527876$ and $213687046$ nodes;
for $k=17$ the factor is larger, about $14$, and $k=17$ costs more than
$k=16$ from $X=10^{34}$ on, while $k\ge18$ costs little. A second
program, written independently in Python with exact integer
arithmetic, runs the same search; for $k=16$ it visits the same
numbers of nodes and terminal nodes and tests the same numbers of
candidates below $10^{30}$ and $10^{31}$, and for $17\le k\le30$ below
$10^{32}$. The search below $10^{35}$ was run by the first program
alone.

%%==================================================================
\section{The size of a solution}\label{sec:size}
%%==================================================================

This section proves Theorem~\ref{thm:size}. Of what precedes it uses
only Section~\ref{sec:elem}, and unlike Sections~\ref{sec:search}
to~\ref{sec:first} it does not assume $M=2$. Throughout,
$n=p_1\cdots p_k$ is a composite solution of \eqref{eq:first} with
$p_1<\dots<p_k$, so that $\varepsilon=-1$ and $M=(n-1)/\varphi(n)$,
and $A_j$, $B_j$ and $P_j$ are as in the Notation of
Section~\ref{sec:intro}; thus $B_j=\varphi(A_j)$. By
Lemma~\ref{lem:basic}, $n$ is odd and squarefree, $k\ge2$, $M\ge2$,
and no prime factor of $n$ divides $p-1$ for a prime factor $p$ of
$n$. By Lemma~\ref{lem:three}, if $3\mid n$ then $p_1=3$ and
$M\equiv1\pmod3$, so that $M\ge4$.

\begin{lemma}\label{lem:sizefacts}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P_1<P_2<\dots<P_{k-1}<M<P_k=M+1/\varphi(n)$.
\item $p_k=\bigl(MB_{k-1}-1\bigr)/\bigl(MB_{k-1}-A_{k-1}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The equality $P_k=M+1/\varphi(n)$ is Lemma~\ref{lem:basic}(iii), and
$P_j$ increases with $j$. Writing $n-1=M\varphi(n)$ as
$A_{k-1}p_k-1=MB_{k-1}(p_k-1)$ gives
$p_k\,(MB_{k-1}-A_{k-1})=MB_{k-1}-1>0$. Hence $MB_{k-1}>A_{k-1}$, that
is $P_{k-1}<M$, and (ii) follows.
\end{proof}

\subsection{A sharp product lemma}\label{sec:product}
For integers $m\ge1$ and real $y\ge1$ put
\[
  E_m(y)=y^{2^m}-y^{2^{m-1}} .
\]
The function $E_m$ is increasing on $y\ge1$, satisfies
$E_m(y)<y^{2^m}$, and
\begin{equation}\label{eq:Ecomp}
  E_m\bigl(y^{2^u}\bigr)=E_{m+u}(y)\qquad(m\ge1,\ u\ge0).
\end{equation}

\begin{theorem}\label{thm:deficit}
Let $a<b$ be positive integers, $d=b-a$, $m\ge2$, and let
$2\le x_1\le x_2\le\dots\le x_m$ be integers with
\begin{equation}\label{eq:hyp}
  \prod_{i=1}^{m}\Bigl(1-\frac1{x_i}\Bigr)\le\frac ab
  <\prod_{i=1}^{m-1}\Bigl(1-\frac1{x_i}\Bigr).
\end{equation}
Then
\[
  a\,x_1x_2\cdots x_m\le E_{m-1}\Bigl(\frac{b(a+1)}{d}\Bigr).
\]
If $d$ divides $b+1$, equality holds for a suitable choice of the
$x_i$.
\end{theorem}

For $d=1$ the bound is $E_{m-1}\bigl((a+1)^2\bigr)=E_m(a+1)$, which is
the lemma of Cook and Nielsen (Lemma~\ref{lem:cn} below) behind the
bound of Burek and \.Zmija. For $d\ge2$ it is smaller, and it improves
the bound $E_{m-1}(b^2/d)$ of Stone \cite[Corollary~1]{Sto24}, since
$b(a+1)<b^2$. Applied to the prime factors of $n$ that follow the
first $j$, Theorem~\ref{thm:deficit} is strong whenever $P_j$ is still
well below $M$.

Throughout this subsection $a<b$ are positive integers, $d=b-a$, and
$x_1\le\dots\le x_m$ are integers at least $2$ satisfying
\eqref{eq:hyp}. We write
\[
  X_u=x_1\cdots x_u,\qquad Y_u=(x_1-1)\cdots(x_u-1),
\]
with $X_0=Y_0=1$, and use the same notation $Z_u=z_1\cdots z_u$ for
other sequences.

\begin{lemma}\label{lem:tail}
For $0\le u\le m-1$ the tail $x_{u+1},\dots,x_m$ satisfies
\eqref{eq:hyp} with $(a,b)$ replaced by $(aX_u,bY_u)$, and
$aX_u<bY_u$.
\end{lemma}

\begin{proof}
Divide \eqref{eq:hyp} by $\prod_{i\le u}(1-1/x_i)=Y_u/X_u$. Since
$u\le m-1$, we have $Y_u/X_u\ge\prod_{i\le m-1}(1-1/x_i)>a/b$.
\end{proof}

The next lemma is a majorisation inequality; only the sequence $x$
needs to be ordered.

\begin{lemma}\label{lem:major}
Let $x_1\le\dots\le x_m$ and $z_1,\dots,z_m$ be real numbers greater
than $1$ with $X_u\ge Z_u$ for $1\le u\le m$. Then
\[
  \prod_{i=1}^{m}\Bigl(1-\frac1{x_i}\Bigr)\ge
  \prod_{i=1}^{m}\Bigl(1-\frac1{z_i}\Bigr),
\]
with strict inequality if $X_m>Z_m$.
\end{lemma}

\begin{proof}
The function $f(t)=\log(1-e^{-t})$ on $t>0$ has derivative
$f'(t)=1/(e^t-1)$, which is positive and decreasing, so $f$ is
concave. Put $\tau_i=\log x_i$ and $\sigma_i=\log z_i$, so that
$f(\tau_i)=\log(1-1/x_i)$ and $f(\sigma_i)=\log(1-1/z_i)$. By
concavity
\[
  f(\sigma_i)\le f(\tau_i)+c_i(\sigma_i-\tau_i),\qquad
  c_i=f'(\tau_i)=\frac1{x_i-1},
\]
and $c_1\ge c_2\ge\dots\ge c_m>0$ because the $x_i$ are
nondecreasing. The partial sums
$\Delta_u=\sum_{i\le u}(\sigma_i-\tau_i)=\log(Z_u/X_u)$ are at most
$0$ by hypothesis, and summation by parts gives
\[
  \sum_{i=1}^{m}c_i(\sigma_i-\tau_i)
  =\sum_{u=1}^{m-1}(c_u-c_{u+1})\Delta_u+c_m\Delta_m
  \le c_m\Delta_m\le0 ,
\]
with $c_m\Delta_m<0$ when $X_m>Z_m$. Hence
$\sum f(\sigma_i)\le\sum f(\tau_i)$, strictly in that case, and the
lemma follows on exponentiating.
\end{proof}

\begin{lemma}[Cook, Nielsen]\label{lem:cn}
Under \eqref{eq:hyp}, with $m\ge1$, we have $aX_m\le E_m(a+1)$.
\end{lemma}

This is the lemma of Cook \cite{Coo99} and Nielsen \cite{Nie03}
mentioned in the introduction. We include its proof, on which the
proof of Theorem~\ref{thm:deficit} builds.

\begin{proof}
We use induction on $m$. Define
\[
  z_u=(a+1)^{2^{u-1}}+1\quad(1\le u\le m-1),\qquad
  z_m=(a+1)^{2^{m-1}} .
\]
Induction on $u$ gives $aZ_u=(a+1)^{2^u}-1$ for $0\le u\le m-1$, and
then $aZ_m=E_m(a+1)$. Writing $c_u=(a+1)^{2^{u-1}}$, so that
$c_{u+1}=c_u^2$ and $1-1/z_u=c_u(c_u-1)/(c_{u+1}-1)$ for $u<m$, the
product telescopes:
\begin{equation}\label{eq:zprod}
  \prod_{u=1}^{m}\Bigl(1-\frac1{z_u}\Bigr)
  =\frac{(a+1)^{2^{m-1}-1}\,a}{c_m-1}\cdot\frac{c_m-1}{c_m}
  =\frac a{a+1} .
\end{equation}
These identities use only that $a$ is a positive real number, and we
shall apply them once more with a value of $a$ that need not be an
integer.

Suppose first that $X_u\le Z_u$ for some $1\le u\le m-1$, so that
$aX_u+1\le(a+1)^{2^u}$. By Lemma~\ref{lem:tail} and the induction
hypothesis applied to the $m-u$ terms $x_{u+1},\dots,x_m$ with
numerator $aX_u$, and by \eqref{eq:Ecomp},
\[
  aX_m=aX_u\prod_{i>u}x_i\le E_{m-u}(aX_u+1)
  \le E_{m-u}\bigl((a+1)^{2^u}\bigr)=E_m(a+1).
\]
Otherwise $X_u>Z_u$ for every $u\le m-1$ (for $m=1$ this is vacuous).
If also $X_m>Z_m$, Lemma~\ref{lem:major} and \eqref{eq:zprod} give
$\prod(1-1/x_i)>a/(a+1)\ge a/b$, contrary to \eqref{eq:hyp}. Hence
$X_m\le Z_m$ and $aX_m\le E_m(a+1)$.
\end{proof}

The proof compares $x_1,\dots,x_m$ with an extremal sequence
$z_1,\dots,z_m$ through the partial products $X_u$ and $Z_u$, and
splits according to whether $X_u\le Z_u$ for some $u\le m-1$
(Figure~\ref{fig:dichotomy}).

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_dichotomy.pdf}
\caption{The proof of Theorem~\ref{thm:deficit} for $a/b=5/8$ and
$m=5$, on the scale $\log_2\log_2(aX_u+1)$. The extremal sequence
$3,17,257,65537,2^{32}$ rises by exactly $1$ per step from $u=1$ on and
ends at $aZ_5=E_4(16)$. The two other sequences satisfy \eqref{eq:hyp},
start above it, and fall below it at $u=2$ and $u=3$. From that point
Lemmas~\ref{lem:tail} and~\ref{lem:cn} give
$aX_5<(aX_u+1)^{2^{5-u}}$, the dashed line of slope $1$, which ends
below $E_4(16)$. A sequence that stayed above the extremal one up to
$u=4$ would end below it at $u=5$, by Lemma~\ref{lem:major}.}
\label{fig:dichotomy}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:deficit}]
Put $G=b(a+1)/d$, so that $G-1=a(b+1)/d$, and define real numbers
\[
  z_1=\frac{b+1}{d},\qquad z_u=G^{2^{u-2}}+1\quad(2\le u\le m-1),\qquad
  z_m=G^{2^{m-2}} .
\]
Then $aZ_1=G-1$, induction gives $aZ_u=G^{2^{u-1}}-1$ for
$1\le u\le m-1$, and $aZ_m=(G^{2^{m-2}}-1)G^{2^{m-2}}=E_{m-1}(G)$.
The numbers $z_2,\dots,z_m$ are the sequence of the proof of
Lemma~\ref{lem:cn} with $G-1$ in place of $a$ and $m-1$ terms, so by
\eqref{eq:zprod}
\[
  \prod_{u=1}^{m}\Bigl(1-\frac1{z_u}\Bigr)
  =\frac{a+1}{b+1}\cdot\frac{G-1}{G}
  =\frac{a+1}{b+1}\cdot\frac{a(b+1)}{b(a+1)}=\frac ab .
\]

Suppose first that $X_u\le Z_u$ for some $1\le u\le m-1$, so that
$aX_u+1\le G^{2^{u-1}}$. Lemmas~\ref{lem:tail} and~\ref{lem:cn},
applied to the $m-u\ge1$ terms $x_{u+1},\dots,x_m$, and
\eqref{eq:Ecomp} give
\[
  aX_m\le E_{m-u}(aX_u+1)\le E_{m-u}\bigl(G^{2^{u-1}}\bigr)
  =E_{m-1}(G).
\]
Otherwise $X_u>Z_u$ for all $u\le m-1$. If also $X_m>Z_m$, then
Lemma~\ref{lem:major}, which applies because every $z_u$ exceeds $1$
(for $z_1$ because $b+1>d$), gives
$\prod(1-1/x_i)>\prod(1-1/z_i)=a/b$, contrary to \eqref{eq:hyp}.
Hence $X_m\le Z_m$, that is $aX_m\le E_{m-1}(G)$.

If $d\mid b+1$, then $z_1$ is an integer greater than $1$, so
$z_1\ge2$, and $G-1=az_1$, $G\ge3$ and all $z_u$ are integers. They
are nondecreasing: $z_2\ge G\ge z_1$, since $G\ge z_1$ amounts to
$ab\ge1$; the middle terms increase; and for $m\ge3$ we have
$z_m=(z_{m-1}-1)^2\ge z_{m-1}$ because $z_{m-1}-1\ge G\ge3$. The
product of $1-1/z_u$ is $a/b$ over all $m$ terms and larger over the
first $m-1$, so the $z_u$ satisfy \eqref{eq:hyp} and attain
$aZ_m=E_{m-1}(G)$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig_bases.pdf}
\caption{The base of the bound for $aX_m$ written as
$E_{m-1}(\,\cdot\,)$, on a $\log_2$ scale, over the numerator $a$ and
the deficit $d=b-a$. The wire mesh is the base $(a+1)^2$ of the lemma
of Cook and Nielsen, the shaded sheet below it the base $b(a+1)/d$ of
Theorem~\ref{thm:deficit}. They meet along $d=1$, where the two bounds
coincide, and separate as $d$ grows.}
\label{fig:bases}
\end{figure}

\begin{remark}\label{rem:compare}
Since $G=(a+1)/(1-a/b)$, the bound of Theorem~\ref{thm:deficit}
depends on $b$ only through the distance of $a/b$ from $1$. Its base
is smaller than the base $(a+1)^2$ of Lemma~\ref{lem:cn} by the factor
$(a+1)d/b$, which is at least $1$ because $(a+1)d-b=a(d-1)\ge0$;
Figure~\ref{fig:bases} shows the two bases. Stone's bound
$E_{m-1}(b^2/d)$ exceeds ours by the factor $b/(a+1)$ in the base. In
the application below $a=A_j$ and $b=MB_j$, and then the base
$G=(A_j+1)/(1-P_j/M)$ decreases as $M$ increases, so the smallest
admissible value of $M$ yields an upper bound. The base
$b^2/d=M^2B_j^2/(MB_j-A_j)$ of Stone has no such property: it
decreases for $M<2P_j$ and increases for $M>2P_j$.
\end{remark}

\begin{remark}\label{rem:fermat}
The extremal sequences of Theorem~\ref{thm:deficit} are explicit. For
$a/b=5/8$ we have $d=3$, $z_1=3$ and $G=16$, and with $m=4$ the
sequence is $3,17,257,65536$:
\[
  \frac23\cdot\frac{16}{17}\cdot\frac{256}{257}\cdot\frac{65535}{65536}
  =\frac58,\qquad
  5\cdot3\cdot17\cdot257\cdot65536=2^{32}-2^{16}=E_3(16).
\]
The first three terms are Fermat primes. For $a=1$ the sequence of
the proof of Lemma~\ref{lem:cn} consists of the Fermat numbers
$F_0,\dots,F_{m-2}$ followed by $2^{2^{m-1}}$, and the products
$F_0F_1\cdots F_{r-1}=2^{2^r}-1$ with $1\le r\le5$ are the solutions
$3$, $15$, $255$, $65535$ and $4294967295$ of \eqref{eq:second} in
\eqref{eq:known}. Such products have $n/\varphi(n)$ just below $2$,
and so do the deepest nodes of the search of
Section~\ref{sec:sizesearch} (Section~\ref{sec:hard}).
\end{remark}

\subsection{Heavy solutions}\label{sec:heavy}
For $0\le j\le k-1$ put
\begin{equation}\label{eq:V}
  V_j=V_j(M)=\frac{MB_j(A_j+1)}{MB_j-A_j}=\frac{A_j+1}{1-P_j/M}.
\end{equation}
By Lemma~\ref{lem:sizefacts}(i) the denominator is positive, and
$V_j(M)$ decreases as $M$ increases.

\begin{proposition}\label{prop:sizebounds}
For $0\le j\le k-1$,
\[
  n<(A_j+1)^{2^{k-j}}\qquad\text{and}\qquad n<V_j^{\,2^{k-j-1}} .
\]
\end{proposition}

\begin{proof}
Take $m=k-j$, $x_i=p_{j+i}$, $a=A_j$ and $b=MB_j$. Then
\[
  \prod_{i=j+1}^{k}\Bigl(1-\frac1{p_i}\Bigr)=\frac{P_j}{P_k}
  <\frac{P_j}{M}=\frac ab<\frac{P_j}{P_{k-1}}
  =\prod_{i=j+1}^{k-1}\Bigl(1-\frac1{p_i}\Bigr)
\]
by Lemma~\ref{lem:sizefacts}(i), so \eqref{eq:hyp} holds, $a<b$, and
$ax_1\cdots x_m=n$. Lemma~\ref{lem:cn} gives $n\le E_{k-j}(A_j+1)$,
which implies the first bound. For $j\le k-2$,
Theorem~\ref{thm:deficit} gives $n\le E_{k-j-1}(V_j)$, because
$b(a+1)/d=V_j$. For $j=k-1$, Lemma~\ref{lem:sizefacts}(ii) gives
$n=A_{k-1}p_k<A_{k-1}MB_{k-1}/(MB_{k-1}-A_{k-1})<V_{k-1}$.
\end{proof}

\begin{definition}\label{def:heavy}
Let $s\ge0$ be an integer, and put $\theta_i=2^{2^{i-s}}$ for $i\ge s$
and $\theta_i=1$ for $i<s$. A composite solution $n$ of
\eqref{eq:first} is \emph{$s$-heavy} if for every $j$ with
$0\le j\le k-1$
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item $A_j\ge\theta_j$, and
\item $V_j\ge\theta_{j+1}$.
\end{enumerate}
\end{definition}

\begin{corollary}\label{cor:light}
A composite solution of \eqref{eq:first} with $k$ prime factors that
is not $s$-heavy satisfies $n<2^{2^{k-s}}$.
\end{corollary}

\begin{proof}
If (H1) fails at $j$, then $j\ge s$ and $A_j+1\le2^{2^{j-s}}$, and
Proposition~\ref{prop:sizebounds} gives
$n<(A_j+1)^{2^{k-j}}\le2^{2^{k-s}}$. If (H2) fails at $j$, then
$j+1\ge s$ because $V_j>1$, and $n<V_j^{2^{k-j-1}}<2^{2^{k-s}}$.
\end{proof}

For $s=2$ condition (H1) alone contradicts
Lemma~\ref{lem:sizefacts}(i), and the argument can be carried out by
hand.

\begin{proposition}\label{prop:hand}
No composite solution of \eqref{eq:first} is $2$-heavy. Consequently
every composite solution with $k$ prime factors satisfies
$n<2^{2^{k-2}}$.
\end{proposition}

\begin{proof}
Let $n$ be $2$-heavy, and let $1\le i\le k-1$. Condition (H1) at $j=i$
and $A_i\le p_i^{\,i}$ give $p_i\ge\theta_i^{1/i}=2^{2^{i-2}/i}$. Hence
$p_7\ge24$, $p_8\ge256$, $p_9>19000$ and $p_i>4^i$ for $i\ge10$, so
that
\[
  \sum_{8\le i\le k-1}\frac1{p_i-1}<\frac1{256}+\frac1{19000}
  +\sum_{i\ge10}\frac1{4^i-1}<0.004 .
\]
Put $f(x)=x/(x-1)$, which decreases for $x>1$ and satisfies
$f(x)\le e^{1/(x-1)}$. Then $P_k=\prod_{i\le k}f(p_i)$ and
$f(p_k)<f(p_{k-1})$. Let $b_1,\dots,b_7$ be lower bounds for
$p_1,\dots,p_7$ and $\beta_j=\prod_{i\le j}f(b_i)$. If $k\le8$, then
$P_k<\beta_{k-1}f(b_{k-1})$. If $k\ge9$, the prime factors
$p_8,\dots,p_k$ contribute less than $e^{0.004}f(p_{k-1})<e^{0.008}$,
and $P_k<\beta_7e^{0.008}$. We distinguish four cases.
\begin{enumerate}[label=(\alph*)]
\item If $3\mid n$, then $p_1=3$ and $M\ge4$ by Lemma~\ref{lem:three},
  and the next prime factors are at least $5,7,11,13,17$ and, as
  $p_7\ge24$, $29$.
\item If $p_1=5$ and $p_2=7$, then no other prime factor is congruent
  to $1$ modulo $5$ or $7$ by Lemma~\ref{lem:basic}(ii), which excludes
  $11$, $29$ and $31$.
\item If $p_1=5$ and $p_2\ne7$, then $p_2\ge13$, and $11$ and $31$ are
  excluded because they are congruent to $1$ modulo $5$.
\item If $p_1\ge7$, the prime factors are at least the primes from $7$
  on, and $p_7\ge29$.
\end{enumerate}
In cases (b) to (d), $3\nmid n$ and $M\ge2$. Table~\ref{tab:hand}
lists the bounds $b_1,\dots,b_7$ in each case and the larger of
$\max_{j\le7}\beta_jf(b_j)$ and $\beta_7e^{0.008}$. In every case it is
less than $M$, so that $P_k<M$, contrary to
Lemma~\ref{lem:sizefacts}(i). Hence no composite solution is
$2$-heavy, and Corollary~\ref{cor:light} with $s=2$ gives the bound.
\end{proof}

\begin{table}[ht]
\centering
\caption{The four cases in the proof of Proposition~\ref{prop:hand}:
lower bounds $b_1,\dots,b_7$ for the seven smallest prime factors and
the resulting upper bound for $P_k$, rounded up.}
\label{tab:hand}
\smallskip
\small
\begin{tabular}{@{}llrr@{}}
\toprule
case & $b_1,\dots,b_7$ & bound for $P_k$ & $M\ge$ \\
\midrule
(a) $p_1=3$ & $3,5,7,11,13,17,29$ & $2.972$ & $4$ \\
(b) $p_1=5$, $p_2=7$ & $5,7,13,17,19,23,37$ & $1.957$ & $2$ \\
(c) $p_1=5$, $p_2\ne7$ & $5,13,17,19,23,29,37$ & $1.738$ & $2$ \\
(d) $p_1\ge7$ & $7,11,13,17,19,23,29$ & $1.749$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

The proof uses only condition (H1), whose failure gives the bound
through the lemma of Cook and Nielsen, and the fact that no prime
factor divides another minus one.
For $s=1$ the same argument needs only the cases $3\mid n$ and
$3\nmid n$, with the primes from $5$ on as lower bounds and
$p_6\ge41$, $p_7\ge569$, $p_8\ge65537$ from (H1); it shows that no
composite solution is $1$-heavy, which gives $n<2^{2^{k-1}}$, half the
number of binary digits allowed by the bound of Burek and \.Zmija. For larger $s$ the estimates of this proof
are too weak, and Theorem~\ref{thm:size}(i) follows once we know that
no solution is $7$-heavy, which Section~\ref{sec:sizesearch}
establishes with exact bounds at every node and with condition (H2)
and Theorem~\ref{thm:deficit} as well.

We first record how fast the prime factors of a heavy solution grow.
Fix $s$, an index $j\ge0$ and the product $A_j$ of $j$ odd primes. For
$i>j$ let $\lambda_i$ be the least positive integer $\lambda$ with
$A_j\lambda^{i-j}\ge\theta_i$, and put $y_i=(\theta_i/A_j)^{1/(i-j)}$.
Then $\lambda_i=\max\{1,\lceil y_i\rceil\}$, so $\lambda_i\ge y_i$,
and $\lambda_i<y_i+1$ whenever $\lambda_i>1$.

\begin{lemma}\label{lem:growth}
Let $i>j$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $i\ge j+2$ and $y_i>1$, then $y_{i+1}\ge y_i^{4/3}$.
\item If $n$ is an $s$-heavy solution, $A_j$ is the product of its $j$
smallest prime factors and $i\le k-1$, then $p_i\ge\lambda_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $y_i>1$, then $\theta_i>A_j\ge1$, so $i\ge s$ and
$\theta_{i+1}=\theta_i^2$. Hence
\[
  (i+1-j)\log y_{i+1}=2\log\theta_i-\log A_j
  \ge2(\log\theta_i-\log A_j)=2(i-j)\log y_i ,
\]
so $\log y_{i+1}\ge\frac{2(i-j)}{i+1-j}\log y_i\ge\frac43\log y_i$,
since $i-j\ge2$ and $\log y_i>0$.

(ii) By (H1) at $i$, $\theta_i\le A_i\le A_jp_i^{\,i-j}$, so
$p_i\ge\lambda_i$.
\end{proof}

The search needs an upper bound for $P_k/P_j$ that uses only
$p_1,\dots,p_j$ and a lower bound for $p_{j+1}$. For an integer
$q\ge3$ and $i>j$ let $\pi_i(q)$ be the $(i-j)$-th smallest prime that
is at least~$q$, if this prime is less than $2\cdot10^7$, and
$\pi_i(q)=q+2(i-j-1)$ otherwise. Put
$b_i=\max\{\pi_i(q),\lambda_i\}$, let $i_0$ be the least index
$i\ge j+3$ with $\lambda_i>10^{30}$, and define
\begin{equation}\label{eq:Gamma}
  \Gamma_j(q)=\max\Bigl\{\frac{q}{q-1},\ \
  \max_{j+1\le i<i_0}\,\frac{b_i+2}{b_i+1}\prod_{l=j+1}^{i}
  \frac{b_l}{b_l-1},\ \
  \Bigl(1+\frac{16}{\lambda_{i_0}-2}\Bigr)\prod_{l=j+1}^{i_0-1}
  \frac{b_l}{b_l-1}\Bigr\}.
\end{equation}
The quantity $\Gamma_j(q)$ depends only on $j$, $A_j$, $q$ and $s$,
and it is a finite computation because $\lambda_i$ grows doubly
exponentially in~$i$.

\begin{lemma}\label{lem:ext}
Let $n$ be an $s$-heavy solution, $0\le j\le k-1$, and let $q$ be an
integer with $3\le q\le p_{j+1}$. Then $P_k\le P_j\Gamma_j(q)$.
\end{lemma}

\begin{proof}
The quotient $P_k/P_j$ is the product of $p_i/(p_i-1)$ over
$j<i\le k$, and $x/(x-1)$ decreases in $x$. For $j<i\le k-1$ we have
$p_i\ge\pi_i(q)$, since $p_{j+1}<\dots<p_i$ are odd primes at least
$q$, and $p_i\ge\lambda_i$ by Lemma~\ref{lem:growth}(ii); so
$p_i\ge b_i$. For the last prime, $p_k\ge q$ if $k=j+1$ and
$p_k\ge p_{k-1}+2\ge b_{k-1}+2$ otherwise. This bounds $P_k/P_j$ by
the first term of \eqref{eq:Gamma} when $k=j+1$, and by the second
term, with $i=k-1$, when $j+2\le k\le i_0$.

Suppose $k>i_0$. The primes $p_{j+1},\dots,p_{i_0-1}$ contribute at
most $\prod_{l=j+1}^{i_0-1}b_l/(b_l-1)$, as before. Put $Y=y_{i_0}$.
Since $\lambda_{i_0}>10^{30}$, we have $Y>\lambda_{i_0}-1\ge10^{30}$,
and Lemma~\ref{lem:growth} gives
$p_i\ge\lambda_i\ge y_i\ge Y^{(4/3)^{i-i_0}}$ for $i_0\le i\le k-1$.
As $p_k>p_{k-1}$, the factor of $p_k$ is at most that of $p_{k-1}$,
so
\[
  \prod_{i=i_0}^{k}\frac{p_i}{p_i-1}
  \le\prod_{i=i_0}^{k-1}\Bigl(1+\frac1{p_i-1}\Bigr)^{2}
  \le\exp\Bigl(2\sum_{u\ge0}\frac1{Y^{(4/3)^u}-1}\Bigr).
\]
Because $(4/3)^u\ge1+u/3$ and $Y\ge10^{30}$, the terms with $u\ge1$
add up to less than $1/(Y-1)$, so the exponent is less than
$4/(Y-1)\le1$. With $e^x\le1+2x$ for $0\le x\le1$ the product is at
most $1+8/(Y-1)<1+8/(\lambda_{i_0}-2)$, which is smaller than the
factor $1+16/(\lambda_{i_0}-2)$ of the third term of \eqref{eq:Gamma}.
\end{proof}

\subsection{The search}\label{sec:sizesearch}
Fix $s$. Let $S=(p_1,\dots,p_j)$, $j\ge0$, be an increasing sequence
of odd primes in which no $p_i$ divides any $p_l-1$, and write $A_j$,
$B_j$ and $P_j$ as before. Let $\mu(S)$ be the least integer $M>P_j$
with $M\ge2$ and, if $p_1=3$, $M\equiv1\pmod3$, and let $\mu'(S)$ be
the next such integer. We say that a solution $n$ \emph{extends} $S$
if $j\le k-1$ and $S$ consists of the $j$ smallest prime factors
of~$n$. By Lemmas~\ref{lem:basic}, \ref{lem:three}
and~\ref{lem:sizefacts}(i), the quotient $M$ of such an $n$ satisfies
$M\ge\mu(S)$. For $M>P_j$ we use $V_j(M)$ as in \eqref{eq:V},
computed from $S$.

The tree $\mathcal T_s$ is built from the empty sequence by the
following rules, applied to each sequence $S$ of length $j$ that is
generated; Figure~\ref{fig:rules} summarises them.

\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=*]
\item\label{r:ratio} \emph{Ratio test.} Let $q_1$ be the least prime
greater than $p_j$ ($q_1=3$ if $j=0$). If $P_j\Gamma_j(q_1)\le\mu(S)$,
the sequence $S$ is discarded.
\item\label{r:deficit} \emph{Deficit test.} If
$V_j(\mu(S))<\theta_{j+1}$, the sequence $S$ is discarded.
\end{enumerate}
A sequence that survives both tests is a \emph{node} of
$\mathcal T_s$. At a node:
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=*,resume]
\item\label{r:last} \emph{Last prime.} If $j\ge1$, then for each
integer $M$ with $\mu(S)\le M<P_j(p_j+2)/(p_j+1)$, and
$M\equiv1\pmod3$ if $p_1=3$, test whether
$(MB_j-1)/(MB_j-A_j)$ is a prime greater than $p_j$ that is not $1$
modulo any $p_i$.
\item\label{r:children} \emph{Children.} Put $\mu=\mu(S)$ and
$q_c=\lfloor\mu B_j/(\mu B_j-A_j)\rfloor$. Generate the sequences
$(p_1,\dots,p_j,q)$ for the primes $q>p_j$ with
$q\not\equiv1\pmod{p_i}$ for $i\le j$ and with $A_jq\ge\theta_{j+1}$,
taking $q$ in increasing order and omitting~$q$ in the following
cases.
\begin{enumerate}[label=(\roman*)]
\item If $P_j\Gamma_j(q)\le\mu$, omit $q$ and every larger prime.
\item If $q\le q_c$ and $P_j\Gamma_j(q)\le\mu'(S)$, omit every prime
in $[q,q_c]$.
\item If $q>q_c$ and $V_{j+1}(\mu)$, computed for the sequence
$(p_1,\dots,p_j,q)$, is less than $\theta_{j+2}$, omit $q$.
\end{enumerate}
\end{enumerate}

A prime $q$ satisfies $q\le q_c$ exactly when $P_jq/(q-1)\ge\mu$, so
in (ii) a solution extending $(p_1,\dots,p_j,q)$ has $P_{j+1}\ge\mu$
and hence $M\ge\mu'(S)$. For $q>q_c$ we have $P_{j+1}<\mu$, so
$V_{j+1}(\mu)$ is defined, and after multiplication by its positive
denominator the inequality in (iii) becomes a quadratic inequality in
$q$ with positive leading coefficient;\footnote{With $D=\mu B_j-A_j$
and $\theta=\theta_{j+2}$ one has $V_{j+1}(\mu)=\mu B_j(q-1)(A_jq+1)/(Dq-\mu
B_j)$, and $V_{j+1}(\mu)<\theta$ reads
$\mu A_jB_jq^2+\bigl(\mu B_j-\mu A_jB_j-\theta D\bigr)q+(\theta-1)\mu
B_j<0$.} the primes omitted by (iii)
therefore form an interval, which is computed once per node.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig_rules.pdf}
\caption{The treatment of a sequence $S=(p_1,\dots,p_j)$ in the tree
$\mathcal T_s$. A sequence that fails the ratio test or the deficit
test cannot be extended by an $s$-heavy solution. A node is tested for
a last prime factor and passes to its children every prime that the
three omission rules allow.}
\label{fig:rules}
\end{figure}

\begin{proposition}\label{prop:sizecomplete}
Let $n$ be an $s$-heavy solution. Then $(p_1,\dots,p_{k-1})$ is a
node of $\mathcal T_s$, and rule~\ref{r:last} at that node finds
$p_k$.
\end{proposition}

\begin{proof}
Write $S_j=(p_1,\dots,p_j)$. We show by induction on $j$ that $S_j$
is generated and is a node, for $0\le j\le k-1$. The empty sequence
$S_0$ is generated by definition. Suppose that $S_j$ is generated. As
$n$ extends $S_j$, we have $M\ge\mu(S_j)$. Lemma~\ref{lem:ext} with
$q=q_1\le p_{j+1}$ gives $P_j\Gamma_j(q_1)\ge P_k>M\ge\mu(S_j)$, so
\ref{r:ratio} does not discard $S_j$, and
$V_j(\mu(S_j))\ge V_j(M)\ge\theta_{j+1}$ by (H2), so \ref{r:deficit}
does not either. Thus $S_j$ is a node.

Now let $j\le k-2$. The prime $p_{j+1}$ is a candidate of
\ref{r:children} at $S_j$, by Lemma~\ref{lem:basic}(ii) and (H1) at
$j+1$. Lemma~\ref{lem:ext} gives $P_j\Gamma_j(q)\ge P_k>M\ge\mu(S_j)$
for every integer $q$ with $3\le q\le p_{j+1}$, so rule (i) applies
at no prime $q\le p_{j+1}$. If $p_{j+1}\le q_c$, then
$P_{j+1}\ge\mu(S_j)$, and $M>P_{j+1}$ forces $M\ge\mu'(S_j)$; hence
$P_j\Gamma_j(q)>\mu'(S_j)$ for $q\le p_{j+1}$, rule (ii) applies at no
prime $q\le p_{j+1}$, and an application at a larger prime does not
reach $p_{j+1}$. If $p_{j+1}>q_c$, rule (ii) omits only primes up to
$q_c$, and $V_{j+1}(\mu(S_j))\ge V_{j+1}(M)\ge\theta_{j+2}$ by (H2) at
$j+1$, so rule (iii) does not omit $p_{j+1}$. Hence $S_{j+1}$ is
generated.

At the node $S_{k-1}$ we have $\mu(S_{k-1})\le M<P_k$ and
$P_k=P_{k-1}p_k/(p_k-1)\le P_{k-1}(p_{k-1}+2)/(p_{k-1}+1)$, so $M$ is
one of the values tested in \ref{r:last}, and $p_k$ is the quotient
given by Lemma~\ref{lem:sizefacts}(ii).
\end{proof}

\subsection{The computation}\label{sec:sizecomp}
All quantities in the rules are rational numbers, and the search
evaluates them exactly. The primes $\pi_i(q)$ below $2\cdot10^7$ are
taken from a sieve. Primes above that are reached by stepping to the
next probable prime; such a step never skips a prime, so a composite
number may occasionally be treated as a prime, which can only enlarge
the tree. It is equally harmless to replace $q_1$ in \ref{r:ratio} by
the smaller number $p_j+2$, as one of the two programs does beyond
the sieve, because the proof of
Proposition~\ref{prop:sizecomplete} uses only Lemma~\ref{lem:ext},
which holds for every integer $q$ with $3\le q\le p_{j+1}$. In
rule~\ref{r:last} the quotient was never an integer, so no primality
proof is needed.

\begin{table}[ht]
\centering
\caption{The tree $\mathcal T_7$ by depth $j$: the number of nodes and
the number of values of $M$ tested by rule~\ref{r:last}.}
\label{tab:heavy}
\smallskip
\small
\begin{tabular}{@{}l*{14}{r}@{}}
\toprule
$j$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13\\
\midrule
nodes & 1 & 1 & 1 & 3 & 6 & 7 & 7 & 13 & 31 & 79 & 266 & 1\,501 & 29\,073 & 2\,689\\
tests & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 16 & 215 & 11\,894 & 2\,689\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:sizesearch}
The tree $\mathcal T_7$ has $33678$ nodes and depth $13$.
Rule~\ref{r:last} tests $14814$ values of $M$, and for none of them is
the quotient $(MB_j-1)/(MB_j-A_j)$ an integer. Consequently, by
Proposition~\ref{prop:sizecomplete}, no composite solution of
\eqref{eq:first} is $7$-heavy.
\end{theorem}

Table~\ref{tab:heavy} lists the nodes by depth. Every node has
$\mu(S)=2$, so every node has $p_1\ne3$ and $P_j<2$; in particular
the sequence $(3)$, for which $\mu=4$, is discarded at once by the
ratio test. The first branch of the tree is
$5,7,13,17,19,23,37,59,67,73$, the beginning of the independent set
of Section~\ref{sec:indep} chosen one prime at a time, and the deepest
nodes have thirteen entries.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:size}(i)}]
By Theorem~\ref{thm:sizesearch} no composite solution of
\eqref{eq:first} is $7$-heavy, and Corollary~\ref{cor:light} with
$s=7$ gives $n<2^{2^{k-7}}$.
\end{proof}

For $s=1,\dots,7$ the trees $\mathcal T_s$ have $1$, $3$, $7$, $12$,
$24$, $118$ and $33678$ nodes. The deficit test does most of the work:
without rules~\ref{r:deficit} and (iii), the tree $\mathcal T_6$
already has $4469$ nodes and depth $12$.

\begin{figure}[t]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig_margins.pdf}
\caption{The nodes of $\mathcal T_7$ by depth $j$. The bars span the
range of $\log_2\log_2 V_j(\mu)$ (right of each depth) and of
$\log_2\log_2 A_j$ (left of each depth) over the nodes of depth $j$,
and the short marks below them are the thresholds $j+1-7$ of (H2) and
$j-7$ of (H1). The deficit condition (H2) is the one that binds: at
depth $13$ the smallest value of $\log_2\log_2V_{13}$ is
$7.0000075\ldots$}
\label{fig:margins}
\end{figure}

\subsection{Larger quotients}\label{sec:large}
When $M\ge3$, condition (H1) for a suitable $s$ is incompatible with
Lemma~\ref{lem:sizefacts}(i) and the bounds of
Section~\ref{sec:indep}, and no further search is needed. Let
$\ell_1<\ell_2<\cdots$ be integers with $p_i\ge\ell_i$ for $i\le k$,
let $J\ge1$, and let $V^*$ be a number with $P_{\min\{k,J\}}<V^*$. If
(H1) holds for all $j\le k-1$, then $A_i\le p_i^{\,i}$ gives
$p_i\ge\rho_i$ for $i\le k-1$, where $\rho_i$ is the least positive
integer $x$ with $x^i\ge\theta_i$. With $w_i=\max\{\ell_i,\rho_i\}$
we obtain, as in the proof of Lemma~\ref{lem:ext},
\begin{equation}\label{eq:R}
\begin{aligned}
 P_k<R_s=V^*\max\Bigl\{1,\quad&
 \max_{J\le i<i_0}\frac{w_i'+2}{w_i'+1}
 \prod_{l=J+1}^{i}\frac{w_l}{w_l-1},\\
 &\Bigl(1+\frac{16}{\rho_{i_0}-2}\Bigr)
 \prod_{l=J+1}^{i_0-1}\frac{w_l}{w_l-1}\Bigr\}.
\end{aligned}
\end{equation}
where $w_i'=\max\{w_i,\ell_{i+1}-2\}$ accounts for
$p_{i+1}\ge\max\{\ell_{i+1},w_i+2\}$, and $i_0\ge\max\{J+1,s+4\}$ is
an index with $\rho_{i_0}>10^{30}$. The three terms cover $k\le J$,
then $J<k\le i_0$ with $k=i+1$, and $k>i_0$. The tail estimate is that
of Lemma~\ref{lem:ext}, applied to $y_i=\theta_i^{1/i}$, for which
$p_i\ge\rho_i\ge y_i>\rho_i-1$ when $\rho_i>1$, and
$\log y_{i+1}=\frac{2i}{i+1}\log y_i\ge\frac43\log y_i$ when
$i\ge\max\{s,2\}$. We evaluate $R_s$ in exact rational arithmetic, with
integer lower bounds in place of the $\rho_i$, which can only enlarge
it.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:size}(ii)} and
\textup{(iii)}]
Suppose $3\mid n$. Then $M\ge4$, every prime factor other than $3$ is
congruent to $2$ modulo $3$, by Lemma~\ref{lem:three}, and
$k\ge10^9+2$ by Corollary~\ref{cor:indep}(ii). Take $J=10^9+1$,
$\ell_i=2i+1$, which is at most the $i$-th odd prime, and
$V^*=4(1-10^{-6})$. The $J$ smallest prime factors are $3$ and an
independent set of $10^9$ primes $p\equiv2\pmod3$, so
$P_J<\frac32\cdot\frac83(1-10^{-6})=V^*$ by
Proposition~\ref{prop:indep}(ii). The computation gives
$R_{10^9}=3.9999960\ldots<4$. If (H1) held for all $j\le k-1$ with
$s=10^9$, then \eqref{eq:R} would give $P_k<4\le M$, contrary to
Lemma~\ref{lem:sizefacts}(i). So $n$ is not $10^9$-heavy, and
Corollary~\ref{cor:light} gives (iii).

Suppose $M\ge3$ and $3\nmid n$. Then $k\ge18001$ by
Corollary~\ref{cor:indep}(i). Take $J=18000$, $\ell_i=r_i$, the primes
from $5$ on, and $V^*=2.999999$; the $J$ smallest prime factors form an
independent set, so $P_J<V^*$ by Proposition~\ref{prop:indep}(i).
Then $R_{17981}=2.99999900511\ldots<3$, and the same argument gives
$n<2^{2^{k-17981}}$. If $M\ge3$ and $3\mid n$, part (iii) gives a
stronger bound.
\end{proof}

The exponent $17981$ is the largest that this argument gives with
$J=18000$, since $R_{17982}=3.000014\ldots$. Everything is decided by
the prime factors around the $18000$-th. For $s=17981$, (H1) at
$j=18000$ gives $p_{18000}\ge\rho_{18000}>5\cdot10^8$, so that the
remaining prime factors raise $P_{18000}<2.999999$ by a factor less
than $1+2\cdot10^{-9}$. For $s=17982$ the corresponding bound
$\rho_{18000}<2.5\cdot10^4$ lies below $r_{18000}=200201$, and the next prime
factor alone may raise the product by the factor $1+1/200226$.

\subsection{Where the search is hard}\label{sec:hard}
The nodes that survive longest are prefixes with $P_j$ just below $2$,
the same kind of prefix that makes the next cases expensive
(Section~\ref{sec:open}). Every node at depth $13$ has
$2-P_{13}<10^{-10}$: there $A_{13}$ has between $27$ and $29$ digits,
while $C_{13}=2B_{13}-A_{13}$ has between $14$ and $18$. In this
respect the deep nodes behave like the products of Fermat primes of
Remark~\ref{rem:fermat}, for which $2\varphi(n)-n=1$. For such a
prefix $1-P_j/2$ is tiny, so $V_j$ is large and the deficit test
cannot discard it. Its children are few for the same reason: a prime
$q\le q_c=\lfloor1/(1-P_j/2)\rfloor$, which exceeds $3\cdot10^{10}$ at
depth $13$, would raise $P_{j+1}$ to $2$ or more and force $M\ge3$, and
rule (ii) removes these primes. Figure~\ref{fig:margins} shows how
close to the threshold of (H2) the deepest nodes come.

The tree grows quickly with $s$ (Figure~\ref{fig:trees}), and for
$s=7$ more than nine tenths of its nodes lie at depths $12$ and $13$. Each further unit of $s$ halves the number of binary digits
allowed by Theorem~\ref{thm:size}(i). The method proves
$n<2^{2^{k-s}}$ for every $s$ for which the tree $\mathcal T_s$ can be
searched, and the cost of the search is dominated by the deep prefixes
with $P_j$ close to $2$. We have not completed the search for $s=8$:
at the node $5,7,13,17,19,23,37,59,67,73,317,5483$ of depth $12$,
where $2/P_{12}-1=7.0\cdot10^{-8}$, rule~\ref{r:children} already
generates more than $10^6$ sequences.

\begin{figure}[t]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_trees.pdf}
\caption{The number of nodes of $\mathcal T_s$ at each depth, for
$s=4,5,6,7$, on a logarithmic scale.}
\label{fig:trees}
\end{figure}

\subsection{Comparison with other bounds}
Stone \cite[(52), (53)]{Sto24} treated tuples of primes with
$\prod(1-1/p_i)\le\frac12<\prod_{i<k}(1-1/p_i)$, which include the
prime factors of solutions with $M=2$. For $p_1=5$ he obtained
$\prod p_i\le E_k(\beta)$ with $\beta\approx1.66127$, and with
$\beta\approx1.50188$ when also $p_2=7$. Theorem~\ref{thm:size}(i)
gives the base $2^{1/128}=1.00543\ldots$ for solutions of
\eqref{eq:first}. Table~\ref{tab:bases} compares, along the first
branch of $\mathcal T_7$, the exponents $e$ for which the three bases
give $n<2^{2^{k-e}}$. The deficit gains about three quarters of a unit
of $e$ over Lemma~\ref{lem:cn}, and Theorem~\ref{thm:deficit} adds a
further gain over Stone's form that is largest for short prefixes.

\begin{table}[ht]
\centering
\caption{Along the branch $5,7,13,\dots$ of $\mathcal T_7$ with
$M=2$: the exponent $e$ such that the bound for $n$ obtained at depth
$j$ is $2^{2^{k-e}}$, for the base $(A_j+1)^2$ of Lemma~\ref{lem:cn},
the base $b^2/d$ of Stone and the base $V_j$ of
Theorem~\ref{thm:deficit}.}
\label{tab:bases}
\smallskip
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$j$ & $p_j$ & $P_j$ & Cook--Nielsen & Stone & Theorem~\ref{thm:deficit}\\
\midrule
1 & 5 & 1.25000 & $-0.370$ & $-0.142$ & $0.000$\\
2 & 7 & 1.45833 & $-0.370$ & $0.099$ & $0.181$\\
3 & 13 & 1.57986 & $-0.143$ & $0.486$ & $0.530$\\
4 & 17 & 1.67860 & $0.309$ & $1.017$ & $1.041$\\
5 & 19 & 1.77186 & $0.899$ & $1.644$ & $1.657$\\
6 & 23 & 1.85240 & $1.561$ & $2.324$ & $2.330$\\
7 & 37 & 1.90385 & $2.251$ & $3.030$ & $3.033$\\
8 & 59 & 1.93668 & $2.965$ & $3.759$ & $3.761$\\
9 & 67 & 1.96602 & $3.720$ & $4.516$ & $4.517$\\
10 & 73 & 1.99333 & $4.507$ & $5.265$ & $5.265$\\
\bottomrule
\end{tabular}
\end{table}

%%==================================================================
\section{The companion equation}\label{sec:second}
%%==================================================================

\subsection{Up to seven prime factors}\label{sec:seven}
Let $n$ satisfy \eqref{eq:second} with $\omega(n)\le7$. If $n\le3$
there is nothing to prove. Otherwise $n$ is odd, squarefree and
composite by Lemma~\ref{lem:basic}, and $n+1=2\varphi(n)$ by
Corollary~\ref{cor:seven}. Since $3$ may divide $n$, the search now
starts from $p_{\min}=3$, and we run it with $\varepsilon=+1$ for
$2\le k\le7$. The outcome is in Table~\ref{tab:seven}.

\begin{table}[ht]
\centering
\caption{The search for $n+1=2\varphi(n)$ with $3\le p_1$ and $k\le7$.}
\label{tab:seven}
\smallskip
\begin{tabular}{@{}rrrrl@{}}
\toprule
$k$ & nodes & terminal & largest width for $p_{k-1}$ & solutions found \\
\midrule
2 &     1 &     1 &                 1 & $15$ \\
3 &     3 &     2 &                 2 & $255$ \\
4 &     5 &     2 &                15 & $65535$ \\
5 &    11 &     4 &               256 & $83623935$, $4294967295$ \\
6 &    60 &    44 &            65\,536 & $6992962672132095$ \\
7 & 6\,914 & 6\,826 &          $2^{32}$ & none \\
\bottomrule
\end{tabular}
\end{table}

For $k\le6$ the search returns exactly the known solutions, each at
its own depth, and this is also a test of the programs. For $k=7$ it
returns nothing. Here the enumeration route is too slow, because one
terminal node, the prefix $3,5,17,257,65537$, has an interval for
$p_6$ of width $2^{32}$; for this prefix $C=1$ and
$D=2AB+C=2^{64}-2^{32}+1$, which is prime\footnote{Indeed
$A=2^{32}-1$, $B=2^{31}$ and $C=2B-A=1$, so
$D=2^{32}(2^{32}-1)+1=\Phi_6(2^{32})$, the sixth cyclotomic polynomial
at $2^{32}$. Its primality is well known and is confirmed by a
deterministic test, since $D<3.3\cdot10^{24}$.}. We
therefore use the divisor route throughout, which is rigorous in this
range: the largest integer $D$ factored in the case $k\le7$ has $21$
digits, so every factorisation is certified. For $k\le6$ the
enumeration route was also run and agrees node for node. This proves
Theorem~\ref{thm:eight} for solutions with at most seven prime
factors; the case of eight is treated in Section~\ref{sec:eight}.

\subsection{Solutions prime to three}
Let $n>3$ satisfy \eqref{eq:second} with $3\nmid n$ and
$\omega(n)\le15$. Then $n=p_1\cdots p_k$ with $5\le p_1$, and
$n+1=2\varphi(n)$ by Lemma~\ref{lem:Mtwo}. For $k\le6$ the product
$\prod p_i/(p_i-1)$ is at most $1.9490\ldots$, whereas
\eqref{eq:excess} requires it to be $2-1/\varphi(n)$. For $k\ge2$
this is at least $2-\frac1{24}>1.95$, as $\varphi(n)\ge4\cdot6$, and
for $k=1$ it is at least $\frac74$, whereas $p_1/(p_1-1)\le\frac54$. For
$7\le k\le14$ we ran both implementations with $\varepsilon=+1$ and
$p_{\min}=5$. Neither found a solution, and the node counts, the
numbers of terminal nodes and the largest widths coincide with those
of Table~\ref{tab:first} for every $k$. For $k=15$ the nodes at depth
$12$ and their intervals are again those of
Section~\ref{sec:fifteen}, and the method of Section~\ref{sec:three},
run with $\varepsilon=+1$ by both implementations and by the route of
Section~\ref{sec:sum} over the same $33865004$ pairs, finds no
completion in integers. This proves
Theorem~\ref{thm:coprime}.

The coincidence with Table~\ref{tab:first} has a simple cause. The
two sets of bounds in \eqref{eq:bounds} differ only by the terms
$1/(A_jW)$, which in this range are far smaller than the gaps between
consecutive admissible values of $p/(p-1)$ near the endpoints, and the
computation confirms that no endpoint moves. The tests
\eqref{eq:last} at the last level do differ, but by then the tree is
fixed. For $3\nmid n$ and $k\le15$ the two equations therefore lead to the
same search.

\subsection{Extensions of Fermat-type solutions}

\begin{proof}[Proof of Theorem~\ref{thm:ext}]
Let $2\varphi(n_0)=n_0+1$ and let $Q>1$ be squarefree and coprime to
$n_0$. Then $n=n_0Q$ satisfies $2\varphi(n)=n+1$ if and only if
$2\varphi(n_0)\varphi(Q)=n_0Q+1$, that is,
$(n_0+1)\varphi(Q)=n_0Q+1$, or
\begin{equation}\label{eq:ext}
  n_0\bigl(Q-\varphi(Q)\bigr)=\varphi(Q)-1 .
\end{equation}

(i) For $Q=q$ prime, \eqref{eq:ext} reads $n_0=q-2$.

(ii) For $Q=pq$ with primes $p<q$ we have $Q-\varphi(Q)=p+q-1$ and
$\varphi(Q)-1=pq-p-q$, so \eqref{eq:ext} becomes
$pq-(n_0+1)(p+q)+n_0=0$, and adding $(n_0+1)^2-n_0$ to both sides gives
\[
  (p-n_0-1)(q-n_0-1)=n_0^2+n_0+1 .
\]
The two factors on the left have the same sign, and they are
positive: if both were negative we would have $2\le p<q\le n_0$, and the left-hand side would be at most
$(n_0-1)^2<n_0^2+n_0+1$. Conversely, a factorisation
$n_0^2+n_0+1=de$ with $d<e$ gives $p=n_0+1+d$ and $q=n_0+1+e$, and if
both are prime then $n_0pq$ is a Fermat-type solution; the conditions
$p,q\nmid n_0$ hold because $p,q>n_0$. The divisor $d=1$ gives
$p=n_0+2$ and $q=(n_0+1)^2+1=n_0(n_0+2)+2$, which is the composition
of two one-prime extensions.

(iii) Factoring $n_0^2+n_0+1$ and testing $n_0+2$ for each of the
eight numbers gives Table~\ref{tab:ext}. The one-prime extensions are
$1\to3\to15\to255\to65535\to4294967295$ and
$83623935\to6992962672132095$. The two-prime extensions are those
listed in the table, and the only one that is not a composition of
one-prime extensions is $255\to83623935$. Every extension of each of
the eight numbers is therefore again one of the eight, and each of them
is reached from $1$, so the eight numbers are exactly the closure of
$\{1\}$. The rows for $65535$, $83623935$, $4294967295$ and
$6992962672132095$ show where the chains stop. Every factor in
Table~\ref{tab:ext} is below $2^{64}$, where the primality tests we use
are proofs, and a test that declares a candidate $p$ or $q$ composite
is never wrong.
\end{proof}

\begin{table}[ht]
\centering
\caption{One- and two-prime extensions of the Fermat-type solutions.}
\label{tab:ext}
\smallskip
\footnotesize
\begin{tabular}{@{}rcl@{}}
\toprule
$n_0$ & $n_0+2$ prime & factorisation of $n_0^2+n_0+1$; two-prime extensions $(p,q)$ \\
\midrule
$1$ & yes & $3$;\ \ $(3,5)$ \\
$3$ & yes & $13$;\ \ $(5,17)$ \\
$15$ & yes & $241$;\ \ $(17,257)$ \\
$255$ & yes & $97\cdot673$;\ \ $(257,65537)$ and $(353,929)$ \\
$65535$ & yes & $193\cdot22253377$;\ \ none \\
$83623935$ & yes & $67\cdot180097\cdot579535339$;\ \ none \\
$4294967295$ & no & $2^{64}-2^{32}+1$, prime;\ \ none \\
$6992962672132095$ & no & $13\cdot37\cdot109\cdot30802180789\cdot30280941915943441$;\ \ none \\
\bottomrule
\end{tabular}
\end{table}

The chains stop for the following reasons. For $n_0=65535$ the trivial divisor
gives $p=65537$ and $q=2^{32}+1=641\cdot6700417$, which is Euler's
factorisation of $F_5$, and the divisor $193$ gives $p=65729$, a
prime, but $q=22318913=3037\cdot7349$. For $n_0=4294967295$ the
one-prime extension fails because $n_0+2=2^{32}+1$ is composite once
more. Figure~\ref{fig:hyperbola} shows the hyperbolas for $n_0=255$
and $n_0=65535$ with their lattice points.

\begin{figure}[t]
\centering
\includegraphics[width=0.84\textwidth]{figures/fig_tree.pdf}
\caption{The Fermat-type solutions of $n+1=2\varphi(n)$ as the closure
of $1$ under extensions. Horizontal arrows are one-prime extensions
$n_0\mapsto n_0(n_0+2)$, labelled by the prime $n_0+2$. The bent arrow
is the two-prime extension of $255$ by $(353,929)$, coming from the
factorisation $65281=97\cdot673$. Dashed arrows end the two chains:
$4294967297$ and $6992962672132097$ are composite, and neither
$n_0^2+n_0+1$ has a factorisation that yields two primes.}
\label{fig:tree}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.82\textwidth]{figures/fig_hyperbola.pdf}
\caption{The two-prime extensions of $n_0$ are the lattice points
$(d,e)=(p-n_0-1,\,q-n_0-1)$ on $de=n_0^2+n_0+1$ with both $p$ and $q$
prime, shown on logarithmic axes. For $n_0=255$ both lattice points
with $d\le e$ give primes (filled). For $n_0=65535$ both lattice
points give a prime $p$ and a composite $q$ (open).}
\label{fig:hyperbola}
\end{figure}

\begin{remark}\label{rem:three}
For three new primes, $Q=spq$ with $s<p<q$, write $x=s-1$, $y=p-1$, $z=q-1$.
Equation \eqref{eq:ext} becomes
\[
  xyz=n_0\bigl(xy+yz+zx\bigr)+n_0(x+y+z)+n_0+1 ,
\]
and dividing by $n_0xyz$ shows that $1/x+1/y+1/z$ falls short of
$1/n_0$ by $\bigl(n_0(x+y+z)+n_0+1\bigr)/(n_0xyz)$, which is less than
$4/x^2$ because $x<y<z$. Hence $x$, the smallest of the three,
satisfies $3/x>1/n_0-4/x^2$ and $1/x<1/n_0$, that is,
$n_0<x<3n_0+2$. For
fixed $x$ the equation is bilinear in $y$ and $z$:
\[
  \bigl((x-n_0)y-n_0(x+1)\bigr)\bigl((x-n_0)z-n_0(x+1)\bigr)
  =(x-n_0)(n_0x+n_0+1)+n_0^2(x+1)^2 ,
\]
so the pair $(y,z)$ comes from the divisors of an integer of size about
$n_0^2x^2$. For $n_0=4294967295$ there are about $3.8\cdot10^8$
primes $s$ in the range, and $1.3\cdot10^8$ of them pass the
congruence prune: $s\equiv2\pmod3$ as Lemma~\ref{lem:three} requires,
and $s\not\equiv1$ modulo $5$, $17$, $257$ and $65537$. Each of them
leaves an integer of about forty digits to factor. This is the prefix $3,5,17,257,65537$ that
dominates the case $k=8$ in Section~\ref{sec:eight}.
\end{remark}

\subsection{Eight prime factors}\label{sec:eight}
Let $n$ satisfy \eqref{eq:second} with $\omega(n)=8$. Then $n>3$, and
$n$ is odd and squarefree by Lemma~\ref{lem:basic}. If $3\nmid n$, then
$\omega(n)\ge16$ by Theorem~\ref{thm:coprime}; hence $3\mid n$. By
Lemma~\ref{lem:three} the quotient $M$ is either $2$ or at least $5$,
and in the second case $\omega(n)\ge1540$. Hence $n+1=2\varphi(n)$ and
$p_1=3$, and it suffices to run the search with $\varepsilon=+1$ and
$k=8$ over the prefixes that begin with $3$.

The traversal down to depth $5$ takes a few seconds. It yields $10459$
prefixes $(p_1,\dots,p_5)$ with a non-empty interval for $p_6$, and
$10458$ of them begin with $3$. Their intervals have total length
$1.3045\cdot10^{10}$, and most of it belongs to a few prefixes
(Figure~\ref{fig:eight}, left): $8.59\cdot10^9$ to $3,5,17,257,65537$,
that is, to the solution $4294967295$ itself, where $C_5=1$;
$1.23\cdot10^9$ to $3,5,17,257,65543$; and $1.67\cdot10^8$ to
$3,5,17,353,929$, the solution $83623935$, where again $C_5=1$.
Thirty-four prefixes have an interval longer than $10^7$, and $326$
one longer than $10^6$. The intervals contain $228260561$ primes $s$ that
pass the congruence prune, $131788942$ of them for the prefix
$3,5,17,257,65537$. Each pair of a prefix and such a prime $s=p_6$
leaves the two-prime problem of Proposition~\ref{prop:class}, in which
$N$ has between $15$ and $40$ digits.

These problems lie far to the left of those of Figure~\ref{fig:k15}.
For the prefix $3,5,17,257,65537$ and $p_6=s$ one has
$A'=(2^{32}-1)s$ and $B'=2^{31}(s-1)$, so that the modulus is
$c=s-2^{32}$, and $N=2A'B'+c$ is close to $2^{64}s^2$. As $s$ runs
over $[2^{32}+1,\,3\cdot2^{32}-1]$, the ratio $c^3/N$ stays below
$2.1\cdot10^{-10}$, and the number $(N/c^3)^{1/2}$ that governs the
methods of Section~\ref{sec:three} grows from $7\cdot10^4$ at the
upper end to $4\cdot10^{16}$ at the first admissible prime,
$s=4294967357$, where $c=61$. We therefore combine the sum route with
trial division and with a complete factorisation, as follows.

Fix a prefix and an admissible prime $s$, define $A'$, $B'$, $c$, $N$
as in Section~\ref{sec:three}, and let $t=cp-2B'$ be the divisor of
Proposition~\ref{prop:class}. Since $p\ge s+2$, it satisfies
$t\ge t_0=c(s+2)-2B'$, and we choose a split point $t_d$ with
$t_0\le t_d$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=*]
\item The divisors with $t<t_d$ are found by running $p$ over the
  integers with $t_0\le cp-2B'<t_d$ and testing whether $t$ divides
  $A'p+\varepsilon$, as in Proposition~\ref{prop:last}. Since
  $c(A'p+\varepsilon)=A't+N$ and $\gcd(t,c)=1$ by
  Proposition~\ref{prop:class}, this is the same as testing whether $t$
  divides $N$, and the program does that when $A'p$ is too large for
  $128$-bit arithmetic.
\item For the divisors with $t_d\le t\le\sqrt N$ we use the sum
  $\sigma=p+q$ and the product $\pi=pq$. By \eqref{eq:hyperbola},
  \begin{equation}\label{eq:sigma}
    c\,\pi=2B'\sigma-2B'+\varepsilon,\qquad
    (q-p)^2=\sigma^2-4\pi ,
  \end{equation}
  so $\sigma$ lies in the class of $(2B'-\varepsilon)(2B')^{-1}$ modulo
  $c$, and $t+N/t=c\sigma-4B'$. As $x+N/x$ decreases on
  $(0,\sqrt N\,]$, the sum runs over its class in the range
  $2\sqrt N+4B'\le c\sigma\le t_d+N/t_d+4B'$, and each value is
  tested by asking whether $\sigma^2-4\pi$ is a perfect square. This
  is the route of Section~\ref{sec:sum}, written in terms of $p$ and
  $q$ instead of $u$ and $v$: the two sums differ by the constant
  $(2r+4B')/c$.
\item Both loops are sieved by congruences. Let $p<q$ be integers
  with $A'pq+1=2B'(p-1)(q-1)$. No $p_i$ divides $p-1$ or $q-1$, since
  it would then divide $1$. If moreover $p$ and $q$ have no prime
  factor up to $61$, which holds for primes larger than $s$ because
  every admissible $s$ exceeds $61$, then modulo every prime $\ell\le61$
  they avoid the residue $0$, and also the residue $1$ when $\ell$ is
  one of the $p_i$; in particular they are odd and congruent to $2$
  modulo $3$. Call these residues excluded. Since
  $X^2-\sigma X+\pi=(X-p)(X-q)$, the roots of this polynomial modulo a
  prime $\ell$ are $p$ and $q$ modulo $\ell$. The sieve discards only
  values of $\sigma$ that are odd, or not congruent to $1$ modulo $3$,
  or for which $\sigma^2-4\pi$ is not a square modulo one of $2^8$,
  $3^2$, $5^2$ and $7^2$, or for which, for some prime $\ell\le43$,
  the polynomial has no root modulo $\ell$ or a root at an excluded
  residue; and in the trial division it discards only values of $p$
  at an excluded residue modulo some prime $\ell\le61$. Every other
  value is tested exactly. So the sieve keeps every value that comes
  from integers $p$ and $q$ without prime factors up to $61$, and in
  particular every value that comes from primes.
\item If the estimated work of (i) and (ii) exceeds four milliseconds,
  the time we allow for factoring $N$, then $N$ is factored completely with
  PARI/GP \cite{PARI}, every prime factor is proved
  prime,\footnote{With the option \texttt{factor\_proven} set, PARI/GP
  certifies every prime factor it returns. A factor below $2^{64}$ is
  certified by its Baillie--PSW test, which no composite number below
  $2^{64}$ passes; the PARI/GP documentation records that this was
  checked against the table of base-$2$ pseudoprimes below $2^{64}$ of
  Feitsma and Galway \cite{FG}. A larger factor is certified by the
  $n-1$ method \cite{BLS75} when enough of $n-1$ is known, and
  otherwise by the test of Adleman, Pomerance and Rumely
  \cite{APR83} in the form of Cohen and Lenstra \cite{CL84}.} and all
  divisors $t$ of $N$ with $t_0\le t\le\sqrt N$ in the class of
  Proposition~\ref{prop:class} are listed.
\end{enumerate}
Since $c$ is odd and prime to $3$, the admissible values of $\sigma$
form one class modulo $6c$. The work of (i) and (ii) is therefore about
$(t_d-t_0)/c$ values of $p$ and $(t_d+N/t_d-2\sqrt N)/(6c^2)$ values of
$\sigma$, and $t_d$ is chosen to minimise it (Figure~\ref{fig:routes}),
with the two kinds of steps weighted by their measured costs. With equal weights the minimum
lies near $t_d=(N/6c)^{1/2}$ and amounts to about $2(N/6c^3)^{1/2}$
steps, as in Section~\ref{sec:sum}. By the argument of that section,
(i) and (ii) together find every divisor $t\ge t_0$ of $N$ in the class
up to $\sqrt N$, and so does (iv); the sieve (iii) loses none that
comes from integers $p$ and $q$ without prime factors up to $61$. Where
$\sigma$ and $\pi$ are too large for $128$-bit arithmetic, (ii) is
carried out in multiprecision arithmetic. Now let $n$ be a solution with
$p_1=3$ and $k=8$. By Theorem~\ref{thm:complete} its first five primes
form one of the prefixes and $p_6$ is one of the admissible primes $s$
of its interval, and by Proposition~\ref{prop:class} its last two
primes give a divisor $t\ge t_0$ in the class. Hence $n$ is found.
Every completion $s<p<q$ in integers that is found is checked against
$A'pq+1=2B'(p-1)(q-1)$ exactly, and $p$ and $q$ are tested for
primality.

The computation examined all $228260561$ pairs; in $1967265$ of them
$N$ was factored, with up to $39$ digits. The computation was cut
into $10897$ pieces, each a range of $s$ under one prefix, and run on
four processors; it made $3.4\cdot10^{11}$ trial divisions, the sums
ranged over $6.7\cdot10^{13}$ values of $\sigma$, the sieve (iii)
passed $2.1\cdot10^{8}$ of them on to the exact test, and the whole
run took $6.9$ hours of processor time, $3.2$ of them in PARI/GP. It
found $21$ completions $s<p<q$ in
integers and no solution. Sixteen of the completions lie under the prefix
$3,5,17,353,929$ with $s=83623937$, where
$3\cdot5\cdot17\cdot353\cdot929\cdot s$ is the solution
$n_0=6992962672132095$. They are the pairs $p=n_0+1+d$, $q=n_0+1+e$ of
Theorem~\ref{thm:ext}(ii), one for each factorisation
$n_0^2+n_0+1=de$ with $d<e$, and by Table~\ref{tab:ext} none of them
consists of two primes. In each of the other five, listed in
Table~\ref{tab:eight}, $p$ or $q$ is divisible by one of
$p_1,\dots,p_5$. So \eqref{eq:second} has no solution with eight prime
factors, and
together with Section~\ref{sec:seven} this proves
Theorem~\ref{thm:eight}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_routes.pdf}
\caption{Steps (i), (ii) and (iv) for four admissible values
$s_1<s_2<s_3<s_4$ of $p_6$, not to scale. The divisors $t=cp-2B'$ of
$N$ with $t_0\le t\le\sqrt N$ lie on the branch $t\mapsto N/t$.
Trial division covers $t<t_d$ and the sums cover $t_d\le t\le\sqrt N$.
The split point $t_d$ is chosen for each $s$ to minimise the work, and
where both routes would be slow, as for $s_1$, the integer $N$ is
factored completely.}
\label{fig:routes}
\end{figure}

\begin{table}[ht]
\centering
\caption{The completions $s<p<q$ in integers of the case $k=8$ other
than the sixteen two-prime extensions of $6992962672132095$, with the
factorisations of $p$ and $q$.}
\label{tab:eight}
\smallskip
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
$s=p_6$ & $p$ & $q$ \\
\midrule
\multicolumn{3}{@{}l}{prefix $3,5,17,257,65537$} \\
$4294967459$ & $17\cdot43\cdot673\cdot230521189693$ & $5\cdot409642859\cdot26363459459$ \\
$4294967969$ & $27419312914203719$ & $5\cdot19\cdot5011\cdot7699\cdot21393991009$ \\
$4596195557$ & $65533391633$ & $17\cdot20923232569978145771052877$ \\
\multicolumn{3}{@{}l}{prefix $3,5,17,353,929$} \\
$83625827$ & $3^2\cdot5^3\cdot13\cdot252862031$ & $3\cdot5\cdot7\cdot13\cdot113\cdot794656817253868193$ \\
$83760029$ & $3\cdot5\cdot3431155289$ & $3\cdot87389293\cdot45294677621$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_eight.pdf}
\caption{The case $k=8$ of the companion equation. Left: the
$10458$ prefixes $(3,p_2,\dots,p_5)$ by the width of the interval for
$p_6$, on logarithmic axes; the two in the last bar end in $65537$ and
$65543$. Right: processor time per admissible $p_6$ under the prefix
$3,5,17,257,65537$, one point for each piece of the run, against the
modulus $c=p_6-2^{32}$. For $c$ below about $10^8$ the integer $N$ is
factored, and each $p_6$ costs about six milliseconds in all; above that the sums and the
trial division are faster, and their cost falls as $c$ grows. Beyond
$c=2^{32}$, that is for $p_6>2^{33}$, the condition $p>p_6$ leaves only
a short range of divisors.}
\label{fig:eight}
\end{figure}

%%==================================================================
\section{Checks on the computations}\label{sec:checks}
%%==================================================================

A search that finds nothing proves something only if it would have
found what it looks for. Every search of this paper was therefore
carried out by at least two programs written independently, and every
count reported here is the same for all of them, with the two
exceptions stated in Sections~\ref{sec:indep} and~\ref{sec:below}:
the two programs of Proposition~\ref{prop:indep}(i) differ in the sets
they create near the margin, and the search below $10^{35}$ of
Theorem~\ref{thm:lower} was run by one program, after the two programs
had agreed below $10^{31}$. For
Theorems~\ref{thm:first} and~\ref{thm:coprime} one of the two programs
never factors an integer, so that its negative answers depend on no
primality proof. The programs were also run on equations that do have
solutions: on the equation $2^k(n-1)=(2^k+h)\varphi(n)$, whose $56$
solutions with $k=4$ and $k=5$ in the ranges of
Appendix~\ref{app:tests} they all return, and on \eqref{eq:second},
where they return every known solution with at most six prime factors
at the right depth and nothing else. The divisor routines of
Section~\ref{sec:three} were compared with complete factorisations and
tested on planted divisors, and the program of Section~\ref{sec:eight}
was tested in the same ways and partly run twice. The programs,
their recorded output and the details of these tests are in the
archive \cite{Data}.

%%==================================================================
%%==================================================================
\section{The assertion that remains open}\label{sec:open}
%%==================================================================

The methods of Section~\ref{sec:three} settle the case $k=15$ of
Lehmer's equation in a quarter of an hour on a single processor and
the case of eight primes of the companion equation in $6.9$ hours.
They do not reach the next cases: for \eqref{eq:first} with sixteen
prime factors the number of two-prime problems grows from
$3.4\cdot10^7$ to about $9\cdot10^{13}$, and for \eqref{eq:second}
with nine prime factors and $3\mid n$ the Fermat primes alone leave
some $10^{17}$ of them. In both cases most of the cost comes from a
few prefixes whose product $\prod p/(p-1)$ differs from $2$ by less
than $10^{-7}$, the prefixes that Section~\ref{sec:hard} describes.
The search with the size rule of Section~\ref{sec:below} is cheaper
by far, but its cost grows by a factor between $5$ and $15$ for each
further power of $10$ in the bound, and it cannot reach the bound
$2^{512}$ of Theorem~\ref{thm:size}.
We end with the statement, equivalent to Lehmer's conjecture, that a
proof for all $k$ would have to establish.

\begin{proposition}\label{prop:equiv}
Equation~\eqref{eq:first} has no composite solution if and only if
there are no finite set $S$ of odd primes and no integer $M\ge2$ such
that, with $A=\prod_{p\in S}p$ and $B=\prod_{p\in S}(p-1)$, the number
$D=MB-A$ is positive, divides $A-1$, and makes $(MB-1)/D$ a prime
larger than every element of $S$.
\end{proposition}

\begin{proof}
Let $n$ be a composite solution of \eqref{eq:first}, let $q$ be its
largest prime factor, $S$ the set of its other prime factors and
$M=(n-1)/\varphi(n)$; by Lemma~\ref{lem:basic} the elements of $S$
are odd. Then $n=Aq$, $\varphi(n)=B(q-1)$, and $n-1=M\varphi(n)$ reads
$qD=MB-1$; so $D\ge1$, $D$ divides $MB-1=D+(A-1)$ and hence $A-1$,
and $q=(MB-1)/D$ is a prime larger than every element of $S$.
Conversely, for $S$ and $M$ as in the statement the number $n=Aq$ with
$q=(MB-1)/D$ is composite and satisfies $n-1=M\varphi(n)$, since
$qD=MB-1$ is the same equation.
\end{proof}

By Theorem~\ref{thm:first} a set $S$ with these properties has at
least $15$ elements, at least $18000$ if $M\ge3$, and at least $10^9$
if $3\in S$. The assertion asks that one number attached to each set
$S$ never be a prime above the elements of $S$. For the companion
equation the same construction with $D=1$ gives the Fermat numbers:
the Fermat primes $S=\{3,5,17,257,65537\}$ give $2^{32}+1$. For
Lehmer's equation $D=1$ would give $(MB-1)/D=A$, which is not a prime
larger than the elements of $S$; so $D>1$, and the assertion is not a
question about Fermat numbers. Two further constraints on $D$ follow
from the proof. Since $qD=D+A-1$, the divisor is
$D=(A-1)/(q-1)$, so $q-1$ divides $A-1$ as well and the assertion asks
that $1+(A-1)/(MB-A)$ never be a prime larger than the elements of
$S$; and since $2^{|S|}$ divides $B$ while $A$ is odd, $D$ is odd and
$D\equiv-A\pmod{2^{|S|}}$, so $D\ge3$.

\subsection{One candidate for each prefix}\label{sec:onecandidate}
The quotient in Proposition~\ref{prop:equiv} need not be searched
independently. The following elementary observation applies to both
signs and to every number of prime factors.

\begin{proposition}\label{prop:rounding}
Let $S$ be a nonempty finite set of distinct odd primes, and put
\[
 A=\prod_{p\in S}p,\quad B=\prod_{p\in S}(p-1),\quad r=\max S.
\]
Suppose that $q>r$ is an odd integer, $\varepsilon\in\{-1,1\}$,
$M$ is an integer, and
\[
 Aq+\varepsilon=MB(q-1).
\]
Then
\[
 M=\left\lceil\frac AB\right\rceil,\qquad
 0<M-\frac AB\le\frac12.
\]
The last inequality is strict when $\varepsilon=-1$.
\end{proposition}

\begin{proof}
Since $A$ is odd and $B$ is even, $A/B$ is not an integer.
Every factor $u/(u-1)$ with $u\ge3$ exceeds $1$, and $S$ is a subset
of the integers from $3$ to $r$. Therefore
\[
 \frac AB\le\prod_{u=3}^{r}\frac{u}{u-1}=\frac r2.
\]
Rearranging the assumed equation gives the exact identity
\[
 M-\frac AB=\frac{A+\varepsilon}{B(q-1)}>0.
\]
Both $q$ and $r$ are odd, so $q-1\ge r+1$. Also $B\ge2$.
For $\varepsilon=1$ these facts give
\[
 \frac{A+1}{B(q-1)}
 \le\frac{A/B+1/B}{r+1}
 \le\frac{r/2+1/2}{r+1}=\frac12.
\]
For $\varepsilon=-1$ we have instead
\[
 \frac{A-1}{B(q-1)}
 <\frac{A/B}{r+1}\le\frac{r}{2(r+1)}<\frac12.
\]
Thus $M$ is an integer strictly above $A/B$ and less than
$A/B+1$, which proves the ceiling formula.
\end{proof}

\begin{corollary}\label{cor:onecandidate}
For $S,A,B,r$ as in Proposition~\ref{prop:rounding}, define
\[
 m=\left\lceil\frac AB\right\rceil,\qquad d=mB-A.
\]
Then $0<d<B$. For each $\varepsilon\in\{-1,1\}$ there is a prime
$q>r$ for which $\varphi(Aq)\mid Aq+\varepsilon$ if and only if
\[
 d\mid A+\varepsilon
 \quad\hbox{and}\quad
 Q=1+\frac{A+\varepsilon}{d}\ \hbox{is a prime greater than }r.
\]
If it exists, the prime is unique and equals $Q$, and
$Aq+\varepsilon=m\varphi(Aq)$.
\end{corollary}

\begin{proof}
The inequality $0<d<B$ follows from $m-1<A/B<m$.
If $q$ is a completion, it is odd, and
$\varphi(Aq)=B(q-1)$, since $q$ is a prime outside $S$.
Proposition~\ref{prop:rounding} forces its quotient to be $m$.
Rearranging $Aq+\varepsilon=mB(q-1)$ now gives
$d(q-1)=A+\varepsilon$, so $q=Q$ and $d\mid A+\varepsilon$.
Conversely, for the prime $Q$ in the statement,
\[
 mB(Q-1)=(A+d)(Q-1)
           =AQ-A+d(Q-1)=AQ+\varepsilon,
\]
which is the required equation, and the same identity proves
uniqueness.
\end{proof}

\begin{corollary}\label{cor:defectconstraints}
Under the hypotheses of Corollary~\ref{cor:onecandidate}, suppose
that $\varepsilon=-1$ and $Q$ is a prime greater than $r$.
Then $d$ is odd,
\[
 3\le d<\frac B2,\qquad \gcd(d,mAB)=1,
 \qquad A\equiv mB\equiv1\pmod d.
\]
If a prime $\ell$ divides $d$, then $\ell\nmid m$ and every
$p\in S$ is neither $0$ nor $1$ modulo $\ell$.
If $3\mid d$, then $m\equiv1\pmod3$, every element of $S$ is
$2$ modulo $3$, and $|S|$ is even. In particular $m=2$ forces
$d\ge5$.
\end{corollary}

\begin{proof}
The integer $d=mB-A$ is odd, and Proposition~\ref{prop:rounding}
gives $d/B<1/2$. If $d=1$, then $Q=A$; this cannot be a prime
greater than every element of the nonempty set $S$. Thus $d\ge3$.
Since $d\mid A-1$, we have $A\equiv1\pmod d$; the identity
$mB=A+d$ gives $mB\equiv1\pmod d$. Hence $d$ is prime to
$A$, $m$ and $B$, proving the coprimality assertion and the stated
restrictions modulo each prime factor $\ell$ of $d$.
If $3\mid d$, no element of $S$ is $0$ or $1$ modulo $3$, so each
is $2$ modulo $3$. Thus $B\equiv1\pmod3$, $mB\equiv1$ gives
$m\equiv1\pmod3$, and $A\equiv1$ forces $|S|$ even.
For $m=2$ this excludes $3\mid d$, so the positive odd integer
$d\ge3$ is at least $5$.
\end{proof}

Corollary~\ref{cor:onecandidate} removes the unbounded search over
$M$ for a fixed prefix. More explicitly, in
Proposition~\ref{prop:equiv} one may require $S$ to be nonempty and
replace its existential integer $M$ by $\lceil A/B\rceil$.
It does not remove the unbounded quantifier over $S$.
An exclusion of the candidate $Q$ for every such set $S$, by showing
that the divisibility fails or that $Q$ is not a prime above $r$,
would prove Lehmer's conjecture. No such exclusion is proved here.
The elementary reductions in this subsection are not claimed to
improve the numerical bounds in Theorem~\ref{thm:first}.
Molnar and Singh~\cite{MS26} give an algorithm enumerating spoof
Lehmer factorizations for each fixed number of positive bases.
Their fixed-length enumeration and the reduction here leave distinct
unbounded assertions: neither supplies a bound on the number of
prime factors of a hypothetical Lehmer number.

The need to keep the primality test is visible in the companion
equation. For $S=\{3,5,17,257,65537\}$ we have
$A=2^{32}-1$, $B=2^{31}$, $m=2$ and $d=1$. The candidate is
\[
 Q=2^{32}+1=641\cdot6700417.
\]
It satisfies $AQ+1=2B(Q-1)$ exactly, but it is composite.
Thus an exact integer completion and the ceiling identity do not
by themselves produce a prime solution.

%%==================================================================
\appendix
\section{Solutions of the test equation}\label{app:tests}
%%==================================================================

The following $56$ integers $n=p_1\cdots p_k$ satisfy
$2^k(n-1)=(2^k+h)\varphi(n)$ for the indicated $h$. They are the
complete output of both implementations for $k=4$, $1\le h\le40$, and
$k=5$, $1\le h\le85$, with $p_1\ge3$, listed in increasing order of
$n$ down the columns. Each was verified by direct arithmetic.

\begin{table}[ht]
\centering
\caption{Solutions with $k=4$, $1\le h\le40$.}
\label{tab:S4}
\smallskip
\footnotesize
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
$p_1,\dots,p_4$ & $h$ & $p_1,\dots,p_4$ & $h$ \\
\midrule
$3,\,5,\,47,\,89$ & 15 & $13,\,29,\,433,\,2969$ & 2 \\
$5,\,19,\,29,\,163$ & 6 & $7,\,97,\,139,\,8581$ & 3 \\
$7,\,17,\,229,\,251$ & 4 & $13,\,29,\,383,\,28879$ & 2 \\
$3,\,29,\,263,\,521$ & 9 & $11,\,47,\,1109,\,15497$ & 2 \\
$13,\,37,\,151,\,271$ & 2 & $29,\,41,\,1291,\,15199$ & 1 \\
$3,\,29,\,197,\,1559$ & 9 & $11,\,47,\,1049,\,77477$ & 2 \\
$17,\,23,\,83,\,1709$ & 2 & $7,\,61,\,859,\,183397$ & 3 \\
$29,\,71,\,163,\,193$ & 1 & $31,\,37,\,2377,\,66499$ & 1 \\
$41,\,43,\,97,\,491$ & 1 & $19,\,157,\,9697,\,15511$ & 1 \\
$37,\,41,\,137,\,829$ & 1 & $19,\,157,\,8353,\,20887$ & 1 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Solutions with $k=5$, $1\le h\le85$.}
\label{tab:S5}
\smallskip
\footnotesize
\begin{tabular}{@{}lr@{\qquad}lr@{}}
\toprule
$p_1,\dots,p_5$ & $h$ & $p_1,\dots,p_5$ & $h$ \\
\midrule
$5,\,7,\,13,\,139,\,653$ & 19 & $5,\,47,\,317,\,40253,\,499027$ & 9 \\
$11,\,13,\,17,\,109,\,379$ & 9 & $19,\,269,\,443,\,1747,\,1852699$ & 2 \\
$3,\,17,\,29,\,317,\,4643$ & 21 & $23,\,71,\,983,\,1031,\,103437589$ & 2 \\
$11,\,17,\,107,\,173,\,1373$ & 6 & $19,\,199,\,757,\,5059,\,23698783$ & 2 \\
$5,\,19,\,37,\,73,\,19739$ & 12 & $31,\,43,\,233,\,318629,\,12310321$ & 2 \\
$19,\,73,\,97,\,103,\,613$ & 3 & $19,\,313,\,389,\,1277,\,590838019$ & 2 \\
$11,\,17,\,127,\,131,\,2879$ & 6 & $11,\,47,\,1051,\,67967,\,102302009$ & 4 \\
$5,\,7,\,269,\,317,\,4283$ & 15 & $7,\,59,\,1721,\,41813,\,958695209$ & 6 \\
$5,\,53,\,233,\,857,\,5689$ & 9 & $41,\,167,\,14411,\,322633,\,1891541$ & 1 \\
$31,\,53,\,149,\,569,\,3407$ & 2 & $31,\,37,\,2411,\,47681,\,5732949913$ & 2 \\
$13,\,17,\,271,\,1567,\,5573$ & 5 & $31,\,37,\,2297,\,2639701,\,1379629439$ & 2 \\
$7,\,13,\,17,\,1553,\,480499$ & 11 & $37,\,463,\,827,\,1667389,\,4325665973$ & 1 \\
$17,\,23,\,131,\,199,\,167099$ & 4 & $37,\,353,\,1867,\,25109743,\,844718249$ & 1 \\
$11,\,83,\,163,\,239,\,210461$ & 4 & $43,\,139,\,61729,\,212167,\,32068788511$ & 1 \\
$13,\,167,\,349,\,1747,\,8237$ & 3 & $37,\,367,\,1553,\,21098893,\,41563512479$ & 1 \\
$19,\,181,\,1439,\,3767,\,17683$ & 2 & $43,\,139,\,47857,\,57253657,\,72147837793$ & 1 \\
$3,\,11,\,269,\,17837,\,3861929$ & 21 & $37,\,353,\,1867,\,24384917,\,20504256743083$ & 1 \\
$43,\,317,\,331,\,953,\,166357$ & 1 & $43,\,139,\,47819,\,1145259251,\,653813324977$ & 1 \\
\bottomrule
\end{tabular}
\end{table}

\section{Reproduction checks for this revision}\label{app:revisionchecks}
On 24 October 2026 the sum-of-factors implementation
\texttt{lastthree\_c.py} was rerun from the independently recomputed
frontier for $k=15$, $\varepsilon=-1$, using the source at commit
\texttt{fd398ef410faeca431c3c5bab142f3443e857cdf} of
\texttt{creelie/eLhmr}. All $55443$ tasks completed, covering
$33865004$ admissible values of $p_{13}$. There were no integer
candidate completions and no prime solutions. This is a fresh
reproduction of the fifteen-prime computation, rather than a
check only of previously saved output.

The same implementation was rerun for $7\le k\le14$ for both
signs, agreed with the recorded counts and recovered all $61$
known positive-control completions. Its divisor routine was compared
with independent factor enumeration on $3100$ random or planted
instances, with no mismatch; $1610$ of the instances had a planted
divisor. The exact threshold products, extension calculations,
fifteen stored $k=14$ factorisation certificates and the hand-bound
calculations were also rerun. Comparison of the six archived $k=15$
runs checked agreement of the task sets and their results; that
comparison is distinct from the fresh negative-sign run.
The positive-sign $k=15$ sum-route search was also freshly completed:
its independently regenerated frontier gave the same $55443$ tasks
and $33865004$ admissible values, with no integer candidates or
prime solutions.

The $41$ distinct factors stored for the fifteen long $k=14$ nodes
were also proved prime by complete Lucas certificates, with $259$
recursive prime nodes. The independent verifier uses only integer
multiplication, modular powers and greatest common divisors, and
checks that its roots are exactly the stored factors and that those
factorisations multiply to the recomputed integers. FLINT is used to
discover the certificates, not in their verification. The criterion
is elementary: if the prime factorisation of $v-1$ is known and
\[
 a^{v-1}\equiv1\pmod v,\qquad
 \gcd\bigl(a^{(v-1)/\ell}-1,v\bigr)=1
       \quad\text{for every prime }\ell\mid v-1,
\]
then the order of $a$ modulo any prime divisor $r$ of $v$ divides
$v-1$ and cannot divide $(v-1)/\ell$ for any such $\ell$.
Its valuation at each $\ell$ is therefore the full valuation of
$v-1$, so the order equals $v-1$. Since it also divides $r-1$,
we have $r\ge v$ and hence $r=v$. Thus $v$ is prime. The
certificates apply this argument recursively down to $2$.

For the new reduction in Section~\ref{sec:onecandidate}, an
independent integer implementation compared the one-candidate test
with direct evaluation at $537786$ pairs of a prime prefix and a
prime tail, covering $6475$ prefixes and both signs. It also recovered
six known composite companion solutions and rejected the composite
tail $2^{32}+1$ above. These finite checks supplement the proofs of
Proposition~\ref{prop:rounding} and its corollaries; they do not prove
an assertion for all prefixes.

The independent-set computations of Proposition~\ref{prop:indep}
were rerun for this revision at the larger sizes $K=18000$ and
$K=10^9$, each by two programs (Section~\ref{sec:indep}), and the
search below $10^{35}$ of Theorem~\ref{thm:lower} was carried out
(Section~\ref{sec:below}); their programs and output are supplied with
this revision. The eight-prime companion computation was not freshly
rerun; its records and implementation remain in the cited archive.
These statements describe the 24 October reproduction. Subsequently,
the version 1.8.0 archive recorded a local Lean 4.34.1 check of ten
statements in \texttt{lean/UniformFinite.lean}, including the
fixed-count reduction and final-entry identities. That limited check
does not formalise the exhaustive searches or the universal exclusion.
The present revision does not claim a new complete Lean build.

\input{uniform_all_k}
\input{final_prime_appendix}

\section*{Declarations}

\subsection*{Data and code availability}
The programs that carry out the searches, the threshold computations
and the checks of Section~\ref{sec:checks}, their recorded output, the
factorisations of the fifteen integers of Table~\ref{tab:hard}, the
logs of the three-prime searches of Section~\ref{sec:fifteen}, the
program and the journal of the eight-prime search of
Section~\ref{sec:eight}, the programs of Sections~\ref{sec:indep}
and~\ref{sec:sizesearch} and their output, the programs that check the
numbers of Table~\ref{tab:greedy} and of the proof of
Proposition~\ref{prop:hand}, Lean~4 proofs \cite{dMU21}, checked
with Mathlib \cite{Mathlib}, of many statements that do not depend on
a search (among them Theorem~\ref{thm:deficit} and
Proposition~\ref{prop:sizebounds}), and the sources of this paper are
available at
\url{https://github.com/creelie/eLhmr}\releaseline.
An earlier archive under the same title was deposited by Mandal,
Bhattacharjee and Bhattacharya~\cite{EarlierData}; its recorded
creatorship is retained in that citation. The programs and logs for
the reproduction checks of Appendix~\ref{app:revisionchecks} and for
Section~\ref{sec:onecandidate} are supplied with this revision.

\subsection*{Funding}
No funding was received for conducting this study.

\subsection*{Declaration of competing interest}
The author has no competing interests to declare that are relevant to
the content of this article.

\subsection*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
During the preparation of this work the author used Claude (Anthropic)
to write and run the programs, to write the Lean proofs and to draft
text. After using this tool, the author reviewed and edited the content
as needed and takes full responsibility for the content of the
publication. For this revision, OpenAI Codex supplied the ceiling
reduction and its proof in Proposition~\ref{prop:rounding}, the
one-candidate test and defect restrictions in
Corollaries~\ref{cor:onecandidate} and~\ref{cor:defectconstraints},
and the accompanying verification program and reproduction checks in
Appendix~\ref{app:revisionchecks}. These contributions are identified
separately from the results of the original preprint.
OpenAI Codex also assisted the written construction in
Appendix~\ref{app:uniformallk}, its exact-arithmetic implementation
and its positive and negative controls. The new construction is not
a proof of the full conjecture; author review of the added material
is required before journal or preprint submission. For the present
revision, Codex also assisted the detailed derivations and diagrams in
Appendix~\ref{app:finalprimeaudit}, the audit of candidate descent
operations, and preparation of the \texttt{amsart} source and submission
files. The new appendix is a written argument and is not claimed as a
new Lean formalisation. The all-prefix exclusion remains unproved.

\end{document}

%% file: uniform_all_k.tex
\section{A uniform finite construction for every factor count}
\label{app:uniformallk}

This appendix addresses the quantifier over the number of prime factors.
It gives one terminating construction for each prescribed integer $k$,
with a proof valid for every $k$. It does not prove that the output is
empty for every $k$. Finite algorithms at a prescribed factor count are
already part of the literature, including~\cite{MS26}; no priority claim
for that general principle is made here. The bounds below and the supplied
implementation are written out to make this particular construction
self-contained. They use no unproved input from a research preprint.

Fix $\varepsilon\in\{-1,1\}$ and consider composite solutions of
\begin{equation}\label{eq:uniformtarget}
 n+\varepsilon=M\varphi(n),\qquad M\in\mathbb Z_{\ge2}.
\end{equation}
Such a solution is odd and squarefree: evenness contradicts the parity of
the equation, and a squared prime divisor of $n$ would divide both
$\varphi(n)$ and $n+\varepsilon$. Also $\gcd(n,M\varphi(n))=1$.
Write the prime factors in increasing order. For a proper prefix put
\[
 A=\prod_{i=1}^{j}p_i,\qquad B=\prod_{i=1}^{j}(p_i-1),\qquad
 t=k-j,\qquad D=MB-A.
\]
The empty prefix has $A=B=1$ and $t=k$. If $c$ is the product of the
remaining primes, then
\begin{equation}\label{eq:uniformdefectpositive}
 D\varphi(c)=A(c-\varphi(c))+\varepsilon>0.
\end{equation}
For a nonempty prefix, $A\ge3$ and $c-\varphi(c)\ge1$; for the empty
prefix, $D=M-1\ge1$. Thus every proper prefix of a solution has $D>0$.

\begin{lemma}[Uniform bound for the next prime]\label{lem:uniformnext}
Let $p$ be the next prime of a solution extending the prefix, with $t$
primes remaining. Then
\begin{align}
 p&\le 1+\left\lfloor\frac{tA-1}{D}\right\rfloor
       &&(\varepsilon=-1),\label{eq:uniformlinearminus}\\
 p&\le 1+\left\lfloor\frac{tA+1}{D}\right\rfloor
       &&(\varepsilon=1).\label{eq:uniformlinearplus}
\end{align}
For $\varepsilon=-1$ one also has
\begin{equation}\label{eq:uniformoddcutoff}
 p\le2+\left\lfloor
 \frac{2tA^2-1}{D(MB+A)}\right\rfloor.
\end{equation}
\end{lemma}

\begin{proof}
Let $r_1=p<r_2<\cdots<r_t$ be the remaining primes. The function
$x/(x-1)$ decreases for $x>1$. Since $r_i\ge p+i-1$,
\[
 \prod_{i=1}^{t}\frac{r_i}{r_i-1}
 \le\prod_{i=1}^{t}\frac{p+i-1}{p+i-2}
 =1+\frac{t}{p-1}.
\]
For the minus sign, $MB<A\prod_i r_i/(r_i-1)$, so
$D(p-1)<tA$. All quantities are integers, giving
\eqref{eq:uniformlinearminus}. For the plus sign,
\[
 MB=A\prod_i\frac{r_i}{r_i-1}
       +\frac{1}{\prod_i(r_i-1)}
 \le A+\frac{tA}{p-1}+\frac{1}{(p-1)^t}.
\]
It follows that $D(p-1)\le tA+(p-1)^{1-t}\le tA+1$, which gives
\eqref{eq:uniformlinearplus}.

For the sharper minus-sign estimate, oddness gives
$r_i\ge p+2(i-1)$. For $x>2$,
\[
 \left(\frac{x}{x-1}\right)^2<\frac{x}{x-2},
\]
because $x(x-2)<(x-1)^2$. Multiplying the resulting inequalities yields
\[
 \left(\prod_i\frac{r_i}{r_i-1}\right)^2
 <\prod_{i=1}^{t}\frac{p+2i-2}{p+2i-4}
 =\frac{p+2t-2}{p-2}.
\]
Consequently $(MB)^2(p-2)<A^2(p+2t-2)$, or
$D(MB+A)(p-2)<2tA^2$. The integer form of this strict inequality is
\eqref{eq:uniformoddcutoff}.
\end{proof}

\begin{corollary}[Finite quotient range]\label{cor:uniformquotient}
For $k\ge2$, the quotient of a composite solution satisfies
\[
 2\le M\le
 \begin{cases}
 \min\{\lfloor\sqrt{2k}\rfloor,\lfloor(k+1)/2\rfloor\},
       &\varepsilon=-1,\\
 \lfloor(k+3)/2\rfloor,&\varepsilon=1.
 \end{cases}
\]
\end{corollary}

\begin{proof}
At the empty prefix $D=M-1$ and the first prime is at least $3$.
The linear inequalities give the displayed linear bounds. For the minus
sign, the squared estimate in the proof of
Lemma~\ref{lem:uniformnext} gives $M^2<2k+1$. Since $M^2$ is an
integer, $M^2\le2k$.
\end{proof}

\begin{theorem}[Complete finite tree for each $k$]\label{thm:uniformtree}
For every $k\ge2$ and $\varepsilon\in\{-1,1\}$, the following finite
construction outputs exactly the composite integers with $k$ distinct
prime factors satisfying \eqref{eq:uniformtarget}, each once.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each integer $M$ in Corollary~\ref{cor:uniformquotient}, start
with $(A,B,t)=(1,1,k)$ and no chosen primes.
\item At a node with $t\ge2$, let $r$ be the last chosen prime, or $1$
at the empty prefix. Enumerate the primes $p$ such that
\[
 p>r,\qquad p>\frac{MB}{D},
\]
and $p$ is at most the bound of Lemma~\ref{lem:uniformnext} (the minimum
of its two minus-sign bounds when applicable). Keep only choices with
$\gcd(A,p-1)=1$ and $p\nmid M$. Replace the state by
\[
 (A,B,t)\longmapsto(Ap,B(p-1),t-1).
\]
\item At $t=1$, calculate the single rational number
\begin{equation}\label{eq:uniformtail}
 q=\frac{MB+\varepsilon}{D}
   =1+\frac{A+\varepsilon}{D}.
\end{equation}
Output $Aq$ exactly when $q$ is an integer prime greater than $r$.
\end{enumerate}
One may also discard any node containing $3$ unless
$M\equiv-\varepsilon\pmod3$.
\end{theorem}

\begin{proof}
Every node has $D>0$ and therefore a finite upper bound for its next
prime. The condition $p>MB/D$ makes the next proper-prefix defect
$pD-MB$ positive. The depth decreases by one, so induction on $t$
proves termination. Primality itself can be decided by trial division
through the integer square root; no probable-prime assumption is needed.

Every genuine solution has a quotient in the stated finite range and a
unique increasing list of primes. Its proper prefixes satisfy
\eqref{eq:uniformdefectpositive} and Lemma~\ref{lem:uniformnext}.
The gcd tests follow from $\gcd(n,M\varphi(n))=1$, so they cannot remove
that list. Its last prime is forced by \eqref{eq:uniformtail}. This
proves completeness.

Conversely, an accepted tail is a prime different from all prefix
primes. Thus $\varphi(Aq)=B(q-1)$, and the identity
$Dq=MB+\varepsilon$, with $D=MB-A$, gives
$Aq+\varepsilon=MB(q-1)$. Every output therefore satisfies the target
equation. Its increasing factorization and its quotient are unique.

Finally, if $3\mid n$, no other prime factor can be $1$ modulo $3$,
by the same gcd condition. Hence $\varphi(n)\equiv2\pmod3$ and
$M\varphi(n)\equiv\varepsilon\pmod3$, giving
$M\equiv-\varepsilon\pmod3$. This proves the optional prune.
\end{proof}

\subsection*{Implementation and exact scope}
The implementation \texttt{uniform\_tree.py} uses integer arithmetic and
trial division, and provides resource limits separately from the
mathematical construction. Reaching a resource limit returns an explicit
incomplete result, never an empty-search certificate. Fresh runs finish
the minus-sign counts $2\le k\le13$, all empty, and reproduce the six
known composite companion solutions at $2\le k\le6$. The control suite
also compares all $1254$ prime tuples from the primes at most
$31$, with $2\le k\le5$ in both signs, and tests the incomplete-result gate. A budgeted
$k=14$ run stops at its next-prime interval limit and is not reported as
a completed exclusion. These controls are not new improvements on the
sixteen-factor theorem.

The proof above covers every prescribed $k$; it supplies no induction
establishing emptiness of all the minus-sign outputs. In particular,
\[
 \forall k\ge2,\quad \mathcal E_{-}(k)=\varnothing
\]
remains the unproved assertion needed for the full Lehmer conjecture,
where $\mathcal E_{-}(k)$ is the output of this construction. The new
appendix has a written proof and finite exact controls; it is not claimed
as a new Lean formalization or a full-conjecture closure.

%% file: final_prime_appendix.tex
\section{Exact prime completions and the obstruction to deletion descent}
\label{app:finalprimeaudit}

This appendix isolates the arithmetic assertion that remains after the
finite-search reductions. All the identities and implications in this
appendix are proved below. The universal exclusion in
Problem~\ref{prob:universalprime} is not proved. In particular, the
sixteen-factor theorem is not enlarged to a resolution of Lehmer's
conjecture by a change of title or by a terminating algorithm for each
prescribed factor count.

\subsection{Notation and the unique possible last prime}
Let $S$ be a nonempty finite set of distinct odd primes and put
\begin{equation}\label{eq:auditprefix}
 A=\prod_{p\in S}p,\qquad B=\prod_{p\in S}(p-1)=\varphi(A),
 \qquad r=\max S.
\end{equation}
These are integers, $A$ is odd, and $B$ is positive and even. Moreover
$A/B>1$ and $A/B$ is not an integer: an even integer cannot divide the
odd integer $A$. For an integer $M\ge2$ write
\begin{equation}\label{eq:auditdefect}
 D=MB-A.
\end{equation}
An additional prime $q>r$ is different from every element of $S$.
Consequently its totient contribution is exactly $q-1$, and
\begin{align}
 \varphi(Aq)\mid Aq-1\text{ with quotient }M
 &\quad\Longleftrightarrow\quad Aq-1=MB(q-1)\notag\\
 &\quad\Longleftrightarrow\quad (MB-A)q=MB-1\notag\\
 &\quad\Longleftrightarrow\quad D(q-1)=A-1.
 \label{eq:auditidentity}
\end{align}
The last line forces $D>0$, since $A>1$ and $q>1$.
There has been no division by a possibly zero integer in obtaining this
conclusion.

\begin{lemma}[The quotient is forced]\label{lem:auditrounding}
If $q>r$ is prime and $Aq-1=MB(q-1)$, then
\begin{equation}\label{eq:auditrounding}
 0<M-\frac AB=\frac{A-1}{B(q-1)}<\frac12,
 \qquad M=\left\lceil\frac AB\right\rceil.
\end{equation}
\end{lemma}
\begin{proof}
Every factor $j/(j-1)$ is greater than $1$ for an integer $j\ge3$.
Since $S$ is a subset of $\{3,4,\ldots,r\}$, inserting its missing
integers can only increase the product. Hence
\[
 \frac AB=\prod_{p\in S}\frac p{p-1}
 \le\prod_{j=3}^{r}\frac j{j-1}=\frac r2.
\]
The two primes $q>r$ are odd, so $q\ge r+2$, and therefore
$r/(q-1)<1$. The identity $D(q-1)=A-1$ now gives
\[
 0<\frac DB=\frac{A-1}{B(q-1)}
 <\frac{A/B}{q-1}\le\frac{r}{2(q-1)}<\frac12.
\]
By $D=MB-A$ this is the stated estimate. An integer strictly between
$A/B$ and $A/B+1/2$ must be its ceiling.
\end{proof}

\begin{theorem}[Exact final-prime criterion]\label{thm:auditcriterion}
For $S$ as in \eqref{eq:auditprefix}, define
\[
 M=\left\lceil\frac AB\right\rceil,\qquad D=MB-A.
\]
There exists a Lehmer composite with prime support $S\cup\{q\}$ and
$q>\max S$ if and only if
\begin{equation}\label{eq:auditcertificate}
 D\mid A-1,\qquad
 q=1+\frac{A-1}{D}>r,\qquad q\text{ is prime}.
\end{equation}
The possible prime $q$ is unique.
\end{theorem}
\begin{proof}
The observations above give $M\ge2$ and $D>0$ for this choice of
$M$. If a Lehmer composite exists, Lemma~\ref{lem:auditrounding}
forces this $M$, and \eqref{eq:auditidentity} forces every condition
in \eqref{eq:auditcertificate}. Conversely, suppose those conditions
hold. The primality and ordering of $q$ imply
$\varphi(Aq)=B(q-1)$. The definition of $q$ gives
$Dq=D+A-1=MB-1$, and hence
\[
 MB(q-1)=(A+D)q-MB=Aq-1.
\]
Thus $\varphi(Aq)\mid Aq-1$. Since $S$ is nonempty and $q>r$,
$Aq$ has at least two distinct prime factors and is composite.
Uniqueness follows from the displayed formula for $q$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Latex, every node/.style={font=\small},
 box/.style={draw=blue!45!black,rounded corners=2pt,fill=blue!3,
 text width=10.5cm,align=center,inner sep=6pt}]
 \node[box] (s) {Distinct odd primes $S$, with $A=\prod p$, $B=\prod(p-1)$};
 \node[box,below=6mm of s] (m) {$M=\lceil A/B\rceil$, $D=MB-A>0$};
 \node[box,below=6mm of m] (d) {Exact integer gate: $D\mid A-1$};
 \node[box,below=6mm of d] (q) {$q=1+(A-1)/D$: require $q>\max S$ and $q$ prime};
 \node[box,below=6mm of q] (n) {An accepted certificate gives $Aq-1=M\varphi(Aq)$};
 \draw[->] (s)--(m); \draw[->] (m)--(d);
 \draw[->] (d)--(q); \draw[->] (q)--(n);
\end{tikzpicture}
\caption{The exact completion criterion. Theorem~\ref{thm:auditcriterion}
proves the equivalence represented by the diagram. Excluding an accepted
certificate for every support is the unresolved assertion, not an
additional established gate.}
\label{fig:auditgates}
\end{figure}

\subsection{What exact divisibility already enforces}
\begin{proposition}[Consequences of an integral tail]
\label{prop:auditconsequences}
Suppose $D=MB-A>0$ and $D\mid A-1$, and put $q=1+(A-1)/D$.
The integer $q$ need not be prime. Nevertheless
\begin{align}
 &\gcd(D,A)=\gcd(D,MB)=1,\label{eq:auditcoprimeD}\\
 &\gcd(A,MB)=1,\label{eq:auditcoprimeA}\\
 &\gcd(q,A)=\gcd(D-1,A),\label{eq:auditgcdtail}\\
 &v_\ell(A-1)=v_\ell(D)+v_\ell(q-1)
 \quad\text{for every prime }\ell.\label{eq:auditvaluations}
\end{align}
If the full prime and ordering tests of
\eqref{eq:auditcertificate} also hold, then $D<B/2$, $D$ is odd and
$D\ge3$. If $M=2$, then $D\ge5$ and $3\nmid D$.
\end{proposition}
\begin{proof}
A common divisor of $D$ and $A$ divides both $A-1$ and $A$ and is
therefore $1$. Since $MB=A+D$, this also proves
$\gcd(D,MB)=1$ and $\gcd(A,MB)=1$. Reducing $Dq=MB-1$ modulo
$A$ gives $Dq\equiv D-1\pmod A$. Multiplication by the invertible
residue class $D$ preserves the greatest common divisor with $A$;
this proves \eqref{eq:auditgcdtail}. Equation
\eqref{eq:auditvaluations} is the valuation of the exact product
$A-1=D(q-1)$, with multiplicities included.

For a prime ordered tail, Lemma~\ref{lem:auditrounding} gives
$D<B/2$. Since $MB$ is even and $A$ is odd, $D$ is odd. If $D=1$,
then $q=A$. When $S$ has one element this violates $q>r$; when it
has more than one element it violates primality. Thus $D\ge3$.

More generally, if $3\mid D$, then \eqref{eq:auditcoprimeD} and
\eqref{eq:auditcoprimeA} show that no $p\in S$ is $0$ or $1$
modulo $3$. All are consequently $2$ modulo $3$. Writing $s=|S|$,
$D\mid A-1$ implies $(-1)^s\equiv1\pmod3$, so $s$ is even.
It follows that $B\equiv1\pmod3$. The equation $MB=A+D$ then
gives $M\equiv1\pmod3$. For $M=2$ this is impossible. Together
with oddness and the exclusion of $D=1$, it gives $D\ge5$.
\end{proof}

In particular the exact tail identity already enforces every equality
in \eqref{eq:auditvaluations}; recording the same valuations in a
second calculation is not an independent exclusion argument. Likewise
\eqref{eq:auditcoprimeA} includes the condition that no prime in $S$
divides another prime in $S$ minus one. These are useful pruning rules,
but they do not prove that the prime-tail gate always fails.\footnote{A
numerical primality test and an exact divisibility test play different
roles. A certificate accepted by Theorem~\ref{thm:auditcriterion}
requires a proof of primality. A rejected composite tail may instead
be rejected by an explicit proper divisor. Neither operation proves
an assertion over supports that have not been covered.}

\subsection{The deletion obstruction}
\begin{proposition}[No largest-prime deletion descent]
\label{prop:auditdeletion}
Suppose $n=Aq$ is a Lehmer composite and $q$ is its largest prime.
With $M=(n-1)/\varphi(n)$ and $B=\varphi(A)$, one has
\begin{equation}\label{eq:auditdelete}
 M-1<\frac{A-1}{B}<M.
\end{equation}
In particular $\varphi(A)$ does not divide $A-1$.
\end{proposition}
\begin{proof}
Set $D=MB-A$. By Lemma~\ref{lem:auditrounding}, $0<D<B/2$.
The integer $D$ is odd and $B$ is even. Thus $B>2$ and
$D\le B/2-1$, whence
\[
 0<\frac{D+1}{B}\le\frac12<1.
\]
Since $A=MB-D$, exact division gives
\[
 \frac{A-1}{B}=M-\frac{D+1}{B}.
\]
The last two displays give \eqref{eq:auditdelete}. There is no
integer strictly between the consecutive integers $M-1$ and $M$,
so the quotient cannot be an integer.
\end{proof}

The proposition rules out deleting the largest prime as a map from a
Lehmer counterexample to a smaller Lehmer counterexample, even when
the quotient is allowed to change. It does not rule out every possible
descent. A different descent must specify its new support and establish
both its prime-factor conditions and its totient identity. Minimality
of a hypothetical counterexample does not supply these preservation
properties.

\subsection{Two remaining primes: factorisation and its exact inverse}
For this subsection $A,B$ describe an earlier prefix; $M\ge2$ is
fixed and $C=MB-A>0$. Consider distinct primes $r<p<q$ satisfying
\begin{equation}\label{eq:audittwotarget}
 Apq-1=MB(p-1)(q-1).
\end{equation}
Expanding the right side and moving terms gives, successively,
\begin{align*}
 Cpq-MB(p+q)+MB+1&=0,\\
 C^2pq-CMB(p+q)+C(MB+1)&=0,\\
 (Cp-MB)(Cq-MB)&=(MB)^2-C(MB+1).
\end{align*}
Using $MB-C=A$, the last right side is
\begin{equation}\label{eq:auditK}
 K=MAB-C=A^2+C(A-1).
\end{equation}
It is positive for $A\ge1$. For a genuine extension define
\begin{equation}\label{eq:audituv}
 u=Cp-MB,\qquad v=Cq-MB.
\end{equation}
The one-tail equation after choosing $p$ gives
$uq=MB(p-1)-1>0$, so $u>0$; then $v>u$ because $q>p$.
We have obtained
\begin{equation}\label{eq:auditfactorpair}
 uv=K,\qquad 0<u<v,\qquad u\equiv v\equiv-MB\pmod C.
\end{equation}

Conversely, any pair of positive integers satisfying
\eqref{eq:auditfactorpair} recovers integers
\begin{equation}\label{eq:auditrecover}
 p=\frac{u+MB}{C},\qquad q=\frac{v+MB}{C}.
\end{equation}
Reversing the displayed expansions proves
\eqref{eq:audittwotarget}. For it to be a Lehmer extension, it is
still necessary that the recovered $p,q$ be distinct primes greater
than $r$. The factorisation alone does not establish those facts.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[>=Latex,scale=0.95,every node/.style={font=\small}]
 \draw[->] (0,0)--(6.5,0) node[right] {$u/\sqrt K$};
 \draw[->] (0,0)--(0,4.3) node[above] {$v/\sqrt K$};
 \draw[blue!70!black,thick,domain=0.45:3.8,samples=100]
 plot ({1.5*\x},{1.5/\x});
 \draw[dashed,gray] (0,0)--(3.8,3.8);
 \fill[blue!70!black] (1.5,1.5) circle (2pt);
 \node[above right] at (1.5,1.5) {$u=v=\sqrt K$};
 \node[align=left,text width=5.1cm] at (8.2,2.8)
 {$uv=K$ is an exact factorisation.\\[3pt]
 Congruences give integral recovery.\\[3pt]
 Ordering and primality remain separate requirements.};
 \node[below] at (1.5,0) {$1$};
 \node[left] at (0,1.5) {$1$};
\end{tikzpicture}
\caption{The normalised two-tail hyperbola. Only its integer divisor
pairs with the prescribed congruences can be used, and only prime
recoveries yield a solution. The continuous curve asserts no existence
of such divisor pairs.}
\label{fig:audithyperbola}
\end{figure}

\subsection{Why an extreme factor switch is not a prime-preserving map}
For positive real $u\le\sqrt K$, the function $u+K/u$ decreases as
$u$ increases: its derivative is $1-K/u^2\le0$. Moreover
\begin{equation}\label{eq:auditproduct}
 pq=\frac{K+MB(u+K/u)+(MB)^2}{C^2}.
\end{equation}
Thus a larger compatible smaller divisor would give a smaller product
of recovered integers. This real-variable observation does not imply
that a larger compatible divisor exists or that its recoveries are prime.

The extreme divisor $u=1$ illustrates the distinction exactly. If
$C\mid MB+1$, then $C\mid A+1$. Write $j=(A+1)/C$, so that the
recovered first entry is $p=j+1$. Formula \eqref{eq:audituv}, or
\eqref{eq:audittwotarget}, yields
\[
 u(q-1)=Ap-1.
\]
With $u=1$ it follows that $q=Ap$. For $A>1$ this $q$ is composite,
irrespective of whether $p$ is prime. This calculation excludes that
extreme recovery as a prime-preserving descent. It does not exclude all
the other divisor pairs. For example the prefix $A=15$, $B=8$, $M=2$
gives $C=1$, $K=239$ and $(p,q)=(17,255)$. The exact equality
\[
 15\cdot17\cdot255-1=2\cdot8\cdot16\cdot254=65024
\]
holds, but $255=3\cdot5\cdot17$ is composite. One must not replace
the actual totient of this product by a product of the displayed
entries minus one.\footnote{This is an integer identity used to
check a proposed construction, not a Lehmer counterexample. It is
consistent with the pseudo-solution families discussed earlier in
the paper.}

\subsection{The outstanding universal assertion}
\begin{problem}[Universal prime-tail exclusion]\label{prob:universalprime}
Prove that for every nonempty finite set $S$ of distinct odd primes,
the three tests in \eqref{eq:auditcertificate} cannot all hold.
\end{problem}
Theorem~\ref{thm:auditcriterion} proves that this assertion is equivalent
to the full Lehmer totient conjecture. Appendix~\ref{app:uniformallk}
gives finite and complete searches at every prescribed factor count.
The bounds and computations in the main paper settle the stated finite
ranges. Neither statement proves Problem~\ref{prob:universalprime}.
The valuation identities, the deletion obstruction and the hyperbola
factorisation above identify requirements for further arguments; they
are not a substitute for that universal exclusion.